\documentclass[a4paper,11pt]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\usepackage{algpseudocode,booktabs}
\DeclareMathOperator{\Pol}{Pol}
\DeclareMathOperator{\LIN}{LIN}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.markings}
\definecolor{opBlue}{HTML}{2C5B7B}
\definecolor{opBlueBG}{HTML}{B6E5FF}
\definecolor{opBlueLink}{HTML}{399AD3}
\definecolor{opTeal}{HTML}{1D6051}
\definecolor{opGreen}{HTML}{336720}
\definecolor{opGreenTitle}{HTML}{3B8B0A}
\definecolor{opGreenBG}{HTML}{CBFBAD}
\definecolor{opPinkTitle}{HTML}{B55086}
\definecolor{opPinkBG}{HTML}{FCC4E2}
\definecolor{opPurple}{HTML}{58437F}
\definecolor{opPurpleTitle}{HTML}{7654AD}
\definecolor{opPurpleBG}{HTML}{DAC4FD}
\definecolor{opOrange}{HTML}{7B5322}
\definecolor{opOrangeBG}{HTML}{FFDDA9}
\definecolor{opOrangeLink}{HTML}{E99619}
\definecolor{opRed}{HTML}{824C46}
\definecolor{opRedTitle}{HTML}{B36257}
\definecolor{opRedBG}{HTML}{FFCFC9}
\definecolor{opGray}{HTML}{4A5666}
\definecolor{opGrayBG}{HTML}{DFE2E4}
\usepackage{titlesec,needspace}
\titleformat{\section}{\normalfont\Large\bfseries\color{opBlue}}{\thesection}{1em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\color{opTeal}}{\thesubsection}{1em}{}

\tikzset{edge arrow/.style={
  draw=#1,postaction={decorate},
  decoration={markings,mark=at position .5 with {
    \fill[#1,draw=none] (-1.5mm,1.25mm)--(1.65mm,0)
      --(-1.5mm,-1.25mm)--(-.9mm,0)--cycle;
  }}}}

\usepackage[colorlinks,linkcolor=opBlue,citecolor=opTeal,urlcolor=opPurple]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{cosetsintro}{Theorem~\ref{thm:cosets}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\crefname{conjecture}{Conjecture}{Conjectures}
\newcommand{\Cover}[1]{#1\text{-\textnormal{\textsc{Cover}}}}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\F}{\mathcal F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\sat}{\textnormal{3-SAT}}
\newcommand{\pin}{^{+}}
\newcommand{\rec}{\textsc{CoverTractability}}
\newcommand{\covers}{\xrightarrow{\mathrm{cov}}}
\usetikzlibrary{positioning,backgrounds,shapes.geometric}
\tikzset{v/.style={circle,draw=#1,fill=#1BG,text=#1,inner sep=.5pt,minimum size=6mm,line width=.8pt},
 arr/.style={draw=#1,line width=1pt,-{Stealth[length=2mm]}},
 mid/.style={draw=#1,line width=1pt,postaction={decorate},
 decoration={markings,mark=at position .5 with {\pgftransformxshift{1mm}\arrow{Stealth[length=2mm]}}}}}

\title{\color{opBlue}\bfseries The Complexity of Constraint Satisfaction\\on Functional Templates with Fibers\\of Size at Most Two}
\hypersetup{pdftitle={The Complexity of Constraint Satisfaction on Functional Templates with Fibers of Size at Most Two},
 pdfauthor={Pavel Klavík, Kamila Klavíková, Jan Kratochvíl}}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}
\author{Pavel Klavík$^{1}$ \and Kamila Klavíková$^{1}$ \and Jan Kratochvíl$^{2}$}
\date{\small
  $^{1}$OrgPad\\
  \email{klavik@orgpad.info}\qquad \email{klavikova@orgpad.info}\\[.6em]
  $^{2}$Department of Applied Mathematics, Faculty of Mathematics and Physics,\\
  Charles University, Prague, Czech Republic\\
  \email{honza@kam.mff.cuni.cz}}
\begin{document}
\maketitle
\begin{abstract}
Consider equations $f(x)=y$ over finite sets. Suppose each value of $y$
has one or two preimages and that we can also use the involution
exchanging the two preimages in every double fiber. Which systems can
we solve efficiently?

For a fixed multisorted template with constants we prove a dichotomy.
If the template admits a $3$-edge polymorphism, its constraint satisfaction
problem is polynomial-time solvable. Otherwise, a single two-element
fiber supports primitive-positive definitions of negation and all signed
three-literal clauses. We give an equivalent test using retractions of
the third power and a polynomial-time algorithm that constructs a
$3$-edge polymorphism whenever one exists. On this branch we can
solve an instance in time polynomial in the combined size of the
template and the instance.

The algorithm uses a restriction on walks through the maps. If the
operation exists, then for any fixed sequence of forward
and backward steps two starting states have
identical or disjoint sets of possible endpoints. We prove this using
invariant distributions, then use it to decompose the template into
smaller sorts and reconstruct the operation in reverse order.

On the tractable branch we can either construct a majority
polymorphism or define addition modulo two on one double fiber.
We also show that, with unary predicates available, every template
on this branch is pp-equivalent to one in which each map is a
bijection or uniformly two-to-one.

Recognizing a heap polymorphism is $\NP$-complete even for connected
templates without unary predicates, with at most $16$ elements per
sort and a Maltsev polymorphism supplied as part of the input.
For a finite group $G$, the language of all cosets of subgroups of
finite powers of $G$ is pp-equivalent to a connected template with
only bijections, uniform two-to-one maps and their sibling involutions
if and only if $|G|$ is a power of two.

Applied to graph covering, our results give a polynomial-time algorithm
that determines which side of the complexity dichotomy a target graph
belongs to. This recognition problem is $\PP$-complete even for connected
simple uncolored graphs.
\end{abstract}

\medskip
\noindent\textbf{Disclosure of AI use.}
Building on our earlier work on graph covering, we suggested questions
to investigate and helped guide the research. GPT~6~Pro and
GPT~6.3~Astra generated the results, proofs, text, and illustrations.
We have not yet worked through the proofs to verify or simplify them.

\clearpage
\begingroup
\footnotesize\linespread{.9}\selectfont
\setcounter{tocdepth}{2}
\renewcommand{\addvspace}[1]{\vskip .43em}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}

A $\{1,2\}$-functional template is easy to describe. Take a finite
collection of finite nonempty sets and maps between them. Each map is either
a bijection or uniformly two-to-one. For every two-to-one map $p$,
include also the involution $\tau_p$ that exchanges the two elements
of each fiber. We call these two elements \emph{siblings}. An instance
of the associated constraint satisfaction problem (CSP) is simply a
system of equations $f(x)=y$ using the given maps. With bijections
alone we can guess one value per connected component and propagate
it throughout the component. How much can change when propagation
backwards leaves us a choice between two siblings?

\paragraph{From graph covering to CSP.}
We arrived at this class while studying $\Cover{H}$, the problem of
deciding whether an input graph admits a locally bijective
homomorphism to a fixed graph $H$. In our companion paper~\cite{cover}
we give a \emph{local hardness condition}. After reducing $H$ and
refining its vertices into classes, it suffices to find a single
vertex with three darts (edge incidences) of the same type leading
to at least two distinct neighbors. Then $\Cover{H}$ is $\NP$-complete.
We call the remaining targets \emph{residual}.
For these targets, hardness can still arise from the way several
edge types interact. Consider a triangular prism with blue triangle edges and
orange matching edges. Covering the blue cycles alone is easy, as
is covering the orange matching. Covering the colored prism is
$\NP$-complete~\cite[Section~7.2]{cover}.

The connection is exact at the level of CSP templates. For every
connected residual target $H$, the CSP encoding $\Gamma_H$ of
$\Cover{H}$ is pp-equivalent to a connected $\{1,2\}$-functional
template. Conversely, every such template arises this way, even
when we require the original graph to be simple and uncolored~\cite[Theorems~1.5
and~1.6]{cover}. Thus we can study the interaction responsible for
hardness directly through systems of equations.

\paragraph{The expressive power of two choices.}
Even the tractable part of this class contains a surprisingly wide
range of CSPs. It captures, up to pp-equivalence, all coset constraints
over every finite $2$-group, including nonabelian groups. The boundary
is sharp. Even linear equations modulo three have no such
representation. The class also contains tractable templates with
neither a majority nor a Maltsev polymorphism, two familiar sources
of tractability in CSP (\cref{prop:separation}).

\paragraph{Recognizing and solving tractable problems.}
For general finite CSPs, recognizing the algebraic condition
for the tractable branch is itself $\NP$-complete~\cite{meta}. Here a single
polynomial-time algorithm takes both the template and the instance
as input. It determines the branch and, on the tractable branch,
constructs a certificate of tractability and finds a solution or
certifies that none exists. The polynomial is independent of the
number and sizes of the sets. We prove this for a larger class,
allowing singleton and double fibers in the same map and arbitrary
unary predicates, with constants available. For the connected
templates arising from graph covering, we can dispense with constants.

\subsection{Two projections with different complexities}

Take the cyclic groups $\Z_6$ and $\Z_3$, each with its successor
permutation $j\mapsto j+1$. We add a two-to-one map between the groups
and its sibling involution. Consider the two choices
\[
 p(j)=j\bmod 3,\qquad q(j)=\lfloor j/2\rfloor,
\]
where $j$ is represented by an integer between zero and five.
In \cref{fig:projection-comparison}, the only difference between the
two systems is the placement of siblings around the six-cycle.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[font=\small,
 state/.style={circle,draw=#1,fill=#1BG,text=#1,inner sep=0pt,
   minimum size=5.5mm,line width=.8pt},
 successor/.style={draw=opGray,line width=.95pt,postaction={decorate},
   decoration={markings,mark=at position .5 with
     {\pgftransformxshift{1mm}\arrow{Stealth[length=2mm,width=1.45mm]}}}},
 projection/.style={draw=opBlueLink,line width=1.15pt,
   postaction={decorate},decoration={markings,mark=at position .76 with
     {\arrow{Stealth[length=2.5mm]}}}},
 swap/.style={draw=opOrangeLink,line width=1.15pt,
   {Stealth[length=1.65mm]}-{Stealth[length=1.65mm]}}]
\foreach \panel in {0,1}{
  \begin{scope}[xshift={7.1cm*\panel}]
    \foreach \i in {0,...,5}
      \node[state=opRed] (a\i) at (0,{2.5-\i}) {$\i$};
    \foreach \i in {0,1,2}
      \node[state=opGreen] (b\i) at (3.3,{2-2*\i}) {$\i$};
    \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5}
      \draw[successor] (a\i)--(a\j);
    \foreach \i/\j in {0/1,1/2}
      \draw[successor] (b\i)--(b\j);
    \draw[successor] (a5.215) .. controls (-2.45,-3.45) and
      (-2.45,3.45) .. (a0.145);
    \draw[successor] (b2) to[bend right=42] (b0);
    \foreach \i in {0,1,2}{
      \pgfmathtruncatemacro{\lft}{\panel==0 ? \i : 2*\i}
      \pgfmathtruncatemacro{\rgt}{\panel==0 ? \i+3 : 2*\i+1}
      \ifnum\panel=0
        \draw[swap] (a\lft) to[bend right=52] (a\rgt);
      \else
        \draw[swap] (a\lft.west) arc[start angle=90,end angle=270,radius=5mm];
      \fi
      \draw[projection] (a\lft)--(b\i);
      \draw[projection] (a\rgt)--(b\i);
    }
    \node[font=\normalsize] at (1.3,-3.3)
      {\ifnum\panel=0 $p(j)=j\bmod 3$\else $q(j)=\lfloor j/2\rfloor$\fi};
    \node[font=\normalsize\bfseries] at (1.3,-3.93)
      {\ifnum\panel=0 In P\else NP-complete\fi};
  \end{scope}
}
\end{tikzpicture}
\caption{Both templates have the same successor permutations (gray).
The blue arrows show the projections $p$ (left) and $q$ (right).
The sibling involutions $\tau_p$ and $\tau_q$ (orange) pair opposite
and consecutive vertices of the six-cycle, respectively.}
\label{fig:projection-comparison}
\end{figure}

\paragraph{Opposite siblings.}
For $p$, write each element of $\Z_6$ as the pair of its residues
modulo two and three. The successor adds one to both coordinates,
$p$ retains the second coordinate, and $\tau_p$ flips the first.
Every equation becomes a system of differences over the two groups.
We can solve the systems separately by propagation. Prescribing values
of individual variables causes no difficulty.

\paragraph{Consecutive siblings.}
For $q$, consider the relation on $\Z_3$ defined by
\[
 \exists j\in\Z_6,\quad q(j)=x\ \land\ q(j+3)=y.
\]
We can express $j+3$ using three successor equations. As $j$ runs
around the six-cycle, we obtain precisely the six ordered pairs of
distinct elements of $\Z_3$. Introducing a fresh witness for each edge
of an input graph expresses vertex three-coloring. Thus the second
system already gives an $\NP$-complete problem without constants.

\paragraph{What can equations express?}
The witness $j$ illustrates a general construction. In the hidden
variable encoding of a CSP~\cite{rossi-petrie-dhar,samaras-stergiou},
we take the allowed tuples of a nonempty relation $R$ as a new sort.
Writing $\pi_i$ for the $i$th coordinate projection, we have
\[
 R(x_1,\ldots,x_k)\quad\Longleftrightarrow\quad
 \exists t\in R,\quad \bigwedge_{i=1}^k \pi_i(t)=x_i.
\]
All equations must use the same tuple $t$. This is an example of a
\emph{primitive-positive} (pp) definition, in which we may conjoin
constraints and existentially quantify auxiliary variables.

Without restrictions on the maps, this construction gives us the
full expressive power of relational CSPs. What happens if every
projection must be onto and each value may have at most two preimages?
For the Boolean equation $x+y=z$ modulo two, each coordinate splits
the four solutions into two pairs. Its sibling exchange flips the
other two bits. For the clause $x\lor y\lor z$, the seven solutions
split into sets of sizes three and four. The direct encoding fails,
yet our dichotomy shows that every hard template in our class can
express this clause on just one pair of siblings once we allow pins.

\paragraph{From an instance to a template.}
In an individual system one can often choose a small set of variables
from which all remaining values follow. For example, the equations
$f(u)=w$ and $g(v)=w$ allow us to eliminate $w$, at the cost of the
constraint $f(u)=g(v)$. If $u$ and $v$ also occur elsewhere, eliminating
$w$ need not simplify the choices that remain. David's pivot consistency
method~\cite{david-functional} uses the directed structure of functional
constraints to extend consistent assignments from a set of roots.
Here we fix the maps and allow arbitrary networks of equations. Even
the same two maps may be used to connect as many variables as we wish.

The distinction between the two settings is already visible in
\cref{fig:projection-comparison}. Each individual equation has the
same number of solutions for $p$ as for $q$. Even the numbers of
extensions of every possible value at either end agree. The difference
appears when we require the \emph{same} choice of $j$ to satisfy two
equations, one before and one after a translation. Siblings for $p$
stay siblings after every translation. For $q$, translating the pair
$\{0,1\}$ by one gives $\{1,2\}$, which meets two different fibers.
This is the first indication that we should study compositions of
forward and backward steps.

How can we tell which other arrangements of siblings give a tractable
problem? We give three answers. The first uses identities satisfied by
an operation. The second looks at three marked vertices in a graph.
The third is an algorithm that constructs the operation.

\subsection{The dichotomy}

A template $\F$ specifies finite nonempty sets called \emph{sorts},
unary predicates and maps between sorts. Throughout the introduction,
the maps are onto, their fibers have size at most two and the maps
include the sibling involutions, fixing the elements of singleton fibers.
We write $\F\pin$ for the expansion by all singleton predicates, so
that we can prescribe values. In $\CSP(\F)$ the template is fixed and
the input is a system of its equations and unary constraints.

Schaefer's dichotomy~\cite{schaefer} identifies the tractable
Boolean constraint languages. For larger domains, the algebraic
approach of Bulatov, Jeavons and Krokhin~\cite{bjk-algebras} asks
which operations preserve the relations of the template. Such an
operation, called a \emph{polymorphism}, combines solutions of any
one instance into another solution by acting separately at each
variable. For the equation $f(x)=y$, preservation means precisely
that applying the operation before or after $f$ gives the same result.

A \emph{$3$-edge polymorphism} is a family of four-argument operations
$e$, one on each sort, preserving the unary predicates and commuting
with all maps. On every sort it satisfies
\begin{equation}\label{eq:edge}
 e(y,y,x,x)=e(y,x,y,x)=e(x,x,x,y)=x.
\end{equation}
In particular $e(x,x,x,x)=x$, so adding singleton predicates does
not affect its existence. For the first example, the operation
$e(a,b,c,d)=b-a+c$ works on both groups.

Two familiar algorithms for CSPs meet here. A majority operation
$M$ returns the repeated value whenever two inputs agree. A Maltsev
operation $m$ satisfies $m(x,y,y)=m(y,y,x)=x$. Majority allows
local consistency methods~\cite{bk-width}, while Maltsev operations
allow compact representations of solution sets~\cite{bulatov-dalmau}.
Either operation yields a $3$-edge operation, by taking
$e(a,b,c,d)=M(b,c,d)$ or $e(a,b,c,d)=m(b,a,c)$, respectively.
The theory of few subpowers~\cite{edge,few} supplies a common
algorithm and also covers templates admitting neither operation.

\begin{theorem}[Functional dichotomy]\label{thm:functional}
Exactly one of the following holds.
\begin{enumerate}
\item $\F$ admits a $3$-edge polymorphism. Then $\CSP(\F\pin)$ is
polynomial-time solvable.
\item On a single two-element fiber of one of its maps, $\F\pin$
primitive-positively defines Boolean negation and all signed
three-literal clauses. Then $\CSP(\F\pin)$ is $\NP$-complete.
\end{enumerate}
\end{theorem}

The general finite CSP dichotomy of Bulatov and Zhuk~\cite{bulatov,zhuk}
gives a complexity alternative for every finite template. Here we obtain
a specific operation in the tractable case. In the hard case, the two
truth values of the reduction from $\sat$ are siblings in one fiber
of an input map. The same pair works for every choice of signs in
a clause. The proof in \cref{sec:hard} also works for partial
maps under a local hypothesis on each double fiber.

\paragraph{A test on triples.}
There is a second way to see the distinction. Take three copies of
the system of maps and apply each map simultaneously in all three
coordinates. Can we map the triples back to individual states,
respecting all maps and unary predicates and sending $(x,x,x)$ to
$x$? A coordinate projection always does this. Now choose siblings
$a,b$ and require in addition that
\[
 (b,a,a),\qquad (a,b,a),\qquad (a,a,b)
\]
all have the same image. No coordinate projection works. We prove
that the positive branch is characterized by the existence of such
a retraction for each sibling pair (\cref{thm:cube}). We may choose
a different retraction for every pair, yet together these local
conditions guarantee a single $3$-edge polymorphism on the entire
template.

The role of constants deserves attention. A template with a connected
state graph in our setting is a core, so we can remove the constants
from the complexity statement. In \cref{sec:basic} we give the precise
argument and an example showing what can happen without connectedness.

\subsection{Recognizing tractability}

When the template itself is the input, even writing down all possible
four-argument operations on an $n$-element sort takes exponential time.
Our recognition algorithm returns a witness on the positive branch.

\begin{theorem}[Recognition on map tables]\label{thm:recognition}
Given the sorts, unary predicates and map tables of $\F$ explicitly,
one can construct a $3$-edge polymorphism of $\F$ or decide that none
exists in deterministic polynomial time.
\end{theorem}

Combining this construction with the few-subpowers algorithm gives a
uniform algorithm on the positive branch. Even when both the template
and an instance are given as input, we can find a solution or certify
unsatisfiability in polynomial time on this branch
(\cref{cor:uniform-search}).

\paragraph{Three algorithmic questions.}
First, for one fixed template, can we solve all its instances in
polynomial time? Second, if we are given both a template and an
operation certifying tractability, can we solve an instance in time
polynomial in the combined input size? Third, can we find such an
operation when only the template is given?

The few-subpowers algorithm~\cite{few} answers the first question
in the presence of a $3$-edge polymorphism. In \cref{sec:uniform}
we explain the uniform bound needed for the second question. It is
the third question that requires most of our work. The distinction
matters in the general CSP setting. Chen and Larose~\cite[Corollary~6.9]{meta}
proved that testing for a quasi-Siggers polymorphism on unrestricted
finite relational structures is $\NP$-complete. This is the general
algebraic test for the tractable branch, allowing structures that
are not cores. Here the restrictions on the maps let us test the
more specific identities of \cref{thm:functional} in polynomial time.

Carbonnel~\cite[Corollary~2]{carbonnel-conservative} proved uniform
tractability and polynomial-time recognition for languages admitting
a conservative $k$-edge polymorphism, for each fixed $k$. A
conservative operation always returns one of its arguments.
Our restriction is on the maps. In the tractable example of
\cref{thm:dihedral}, every $3$-edge polymorphism satisfies
$e(00,01,10,00)=11$ on a four-element sort. Allowing just the
unary predicate $\{00,01,10\}$ makes this CSP $\NP$-complete.

\paragraph{Finding a witness.}
For functional templates, \cref{cor:linear-identities} lets us
recognize and construct both Maltsev and majority polymorphisms
in polynomial time. In contrast, Bodirsky and
Wei{\ss}~\cite{bodirsky-weiss} prove that recognizing a Maltsev
polymorphism satisfying an additional associativity identity
(a \emph{heap}) is $\NP$-complete even for two-element unary
predicates alone.
We prove that heap recognition remains $\NP$-complete for connected
$\{1,2\}$-functional templates without unary predicates, even when
each sort has at most $16$ elements and the input includes a
Maltsev polymorphism (\cref{thm:heap}). Thus even with a certificate
of tractability in hand, it is $\NP$-complete to decide whether
\emph{some} Maltsev polymorphism satisfies the heap identity.
This gives a concrete case of a distinction raised by Bodirsky
and Wei{\ss}~\cite[Section~9]{bodirsky-weiss} for coset CSPs.
Here we can solve the instance and find a Maltsev operation
whenever a heap exists, without recovering a group law.

In a recent preprint,
Deli\'c and Syed~\cite{delic-syed} propose a polynomial-time test for
the existence of a Maltsev polymorphism on a finite relational
structure. Their approach also uses rectangularity. A Maltsev
polymorphism forces every pp-definable binary relation to be
rectangular, since applying it to $(a,b),(a',b),(a',b')$ yields
$(a,b')$. For $3$-edge polymorphisms we prove rectangularity for
words of maps and their inverses. This distinction matters even for connected templates
with no unary predicates. In \cref{prop:separation} we construct such
a template with a $3$-edge polymorphism and with neither a Maltsev
nor a majority polymorphism.

\paragraph{How the algorithm starts.}
To see the obstacle to constructing an operation, introduce an unknown for the output on every
quadruple of states of the same sort. For each map $f$ impose
\[
 f(X_{a,b,c,d})=X_{f(a),f(b),f(c),f(d)}.
\]
Use pins for the identities and unary predicates for the preservation
of unary constraints. We have written down a polynomial-size instance
whose solutions are exactly the operations we seek. But it is an
instance over the very template we are trying to classify. To use
the second algorithm we would already have to supply a polymorphism.
In \cref{sec:recognition} we break this circularity by solving a
sequence of such instances, each over a template handled earlier.

The starting point is a restriction on walks. In
\cref{fig:projection-comparison}, go backwards along $q$, take
three successor steps and apply $q$. From $0$ we reach $1,2$ and
from $1$ we reach $0,2$. The sets overlap but differ. Choose a
preimage uniformly at each backward step. In the presence of a
$3$-edge polymorphism, two starting states with even one common
endpoint give identical endpoint distributions (\cref{thm:rect}).
In particular, their sets of possible endpoints are identical or
disjoint. We prove the distributional statement by studying equality
in Witsenhausen's theorem on maximal correlation~\cite{witsenhausen}
for four independent copies, one for each argument of the operation.

Even testing every walk can miss a hard template. Requiring a walk
to return to its starting state can impose a constraint invisible
to the rectangle test (\cref{prop:walk-counterexample}). We use the
walks to find partitions into two blocks respected by every candidate
operation. We split the sorts down to singletons, where the operation
is unique. At each merge we use the operation on the finer sorts to
solve for a new one on the coarser sorts. We may even change entries
on which all four arguments already belonged to the same block.

\paragraph{The scope of affine relaxations.}
Lichter and Pago~\cite{lichter-pago} showed that several affine
integer relaxations fail even on CSPs with a Maltsev polymorphism.
Zhuk~\cite{zhuk-singleton} exhibited an obstruction to the singleton
combination of basic linear programming and affine integer programming,
$\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$, based on the
symmetries of a square. We realize this obstruction by six sorts
and maps alone. The resulting connected template admits a heap
and still defeats this algorithm (\cref{thm:dihedral}).

The level of the relaxation matters. Barto, Hadek and
Zhuk~\cite{barto-hadek-zhuk} solve the dihedral example at the
second level of the affine hierarchy. More generally, a recent
preprint of Zhuk~\cite{zhuk-universal} gives a universal algorithm
for tractable fixed templates, using a level that depends on the
domain size. In our setting the combined polynomial bound comes
from reconstructing a four-argument operation on sorts of arbitrary
size.

\subsection{Parity and functional representations}
When does local consistency suffice on the positive branch?
The bounded width theorem of Barto and Kozik~\cite{bk-width}
characterizes the finite CSPs solvable by local consistency methods.
For our pinned templates the obstruction takes a particularly
simple form. Either the template has a majority polymorphism, or
we can choose siblings $a,b$, call them zero and one, and pp-define
$x+y=z$ modulo two on this pair. We can find the operation or the
defining gadget in polynomial time (\cref{xor,poly}). Thus a single
fiber witnesses both kinds of difficulty, through parity when
local consistency fails on the positive branch and through signed
clauses on the negative branch.

\paragraph{Which group constraints can the maps express?}
We compare templates by asking whether each can be constructed
from the other using pp-definitions on finite products of sorts,
up to homomorphisms in both directions. This is
\emph{pp-equivalence}~\cite{barto-oprsal-pinsker}.
For example, among linear equation templates
over nontrivial finite abelian groups, exactly those of power-of-two
order have a pp-equivalent positive functional representation
(\cref{groups}).

The same boundary appears for nonabelian groups. For a finite group
$G$, let $\mathsf{Cos}(G)$ consist of all cosets of subgroups of
finite powers of $G$, and let $\mathsf{Sub}_*(G)$ consist of all
such subgroups together with all singleton predicates on $G$.
Each language has a finite generating set under pp-definitions.
Both give tractable CSPs for every finite group. Indeed, the
Maltsev operation $m(x,y,z)=xy^{-1}z$ preserves every coset.
Feder~\cite{feder-groups} also treats cosets specified by generators.
Our question is whether we can capture the entire language by
surjective maps with small fibers, including their sibling exchanges.
Here we return to the $\{1,2\}$-functional templates of the opening
paragraph, with no additional unary predicates.

\newcommand{\cosetTheoremStatement}{%
For each of $\mathsf{Cos}(G)$ and $\mathsf{Sub}_*(G)$, a
pp-equivalent $\{1,2\}$-functional template exists if and only if
$|G|$ is a power of two. In this case we can choose a connected
template whose sorts are finite $2$-groups and whose maps preserve
the heap $m(x,y,z)=xy^{-1}z$.}
\Needspace{6\baselineskip}
\begin{cosetsintro}[Functional representations of finite groups]
\cosetTheoremStatement
\end{cosetsintro}

The two restrictions on projections in the hidden variable encoding
now play different roles. For a $2$-group we can factor a surjective
coordinate projection into steps with two-element fibers followed
by a bijection. A coordinate whose image is a proper coset $U$
poses a different problem. Projecting onto $U$ is easy, but the
inclusion $U\hookrightarrow G$ is not onto. We express this inclusion
using a cube in which the other corners determine the missing one.
For an abelian group the fourth corner is simply $b-a+c$. Requiring
it to lie in $U$ still leaves each of $a,b,c$ free individually,
and setting all three to $x$ forces the fourth to equal $x$.
\Cref{sec:cosets} extends this construction to nonabelian $2$-groups.
Conversely, an odd prime divisor gives a subgroup of odd prime
order on which the language already expresses linear equations.

For either language over a finite $2$-group $G$,
$\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$ solves the CSP
exactly when $G$ is abelian (\cref{cor:coset-singleton}).
For every nonabelian $G$ in this family we recover the dihedral
obstruction as a quotient of a subgroup of $G^3$.

\paragraph{The role of unary predicates.}
With unary predicates available we can replace every mixed map by
uniform maps up to pp-equivalence on the positive branch (\cref{pur}).
The predicates matter. For example, signed Boolean $2$-SAT has such
a representation with one extra unary predicate and none with pins
alone, even if we allow mixed maps (\cref{nand}).
For connected templates that start without unary predicates, we
conjecture that the uniform representation can also dispense with
them (\cref{conj:uniform}). We prove this when the source of each
mixed map is used only by the map and its sibling exchange, and
suitable Boolean observations on its target distinguish its two
fiber sizes (\cref{thm:terminal-bits}). For any given bound on the
sort sizes we can decide whether such a representation exists
(\cref{thm:sort-bound}).

\subsection{The complexity of graph covering}

For a fixed connected target $H$, the problem $\Cover{H}$ asks whether
an input graph $G$ admits a locally bijective homomorphism to $H$.
Abello, Fellows and Stillwell~\cite{abello-coverings} asked for a
classification of targets by complexity. Our companion paper~\cite{cover}
reduces this question to the present setting. It settles the targets
satisfying the local hardness condition and associates a polynomial-size
functional template $\F_H$ with each residual target.

\begin{theorem}[Target recognition]\label{thm:target}
Given a connected colored multigraph $H$ without semi-edges, one can determine in
polynomial time which branch of the $\Cover{H}$ dichotomy applies.
For a residual target the positive branch is characterized by the
existence of a $3$-edge polymorphism of $\F_H$, which the algorithm
constructs. Recognizing the positive branch is $\PP$-complete under
logspace many-one reductions, even for simple uncolored undirected
connected targets.
\end{theorem}

For the lower bound we start with the $\PP$-hard problem of deciding
whether color refinement separates every pair of vertices of a
colored graph~\cite[Theorem~22]{color}. We construct a target in which
any surviving nonsingleton class triggers the local hardness condition.
The complexity of recognition for residual targets alone, or directly
on functional map tables, remains open within $\PP$.

The two branches are defined by structural conditions independently of
whether $\PP=\NP$. If $\PP\ne\NP$, recognizing the positive branch
amounts to deciding whether $\Cover{H}$ is polynomial-time solvable.
This meta-problem concerns $H$ alone. The bound does not give a
uniform polynomial-time algorithm for solving the covering instances
with a varying target.

Bok~\cite[Theorems~1.1, 4.1 and~D.1]{bok-dichotomies} gives polynomial-time
recognition algorithms for connected undirected targets with semi-edges,
both when input semi-edges are forbidden and when they are allowed.
His example separating the two cases illustrates the role of unary
predicates. Allowing input semi-edges lets him exclude $00$ from
$\mathbb Z_2^2$. The three remaining pairs encode three colors, and
the resulting predicate fails to be preserved by ternary addition
since $01+10+11=00$.

\paragraph{Organization.}
\Cref{sec:basic} develops the language of functional templates.
\Cref{sec:hard} proves the dichotomy and \cref{sec:cube} gives the
retraction criterion. \Cref{sec:rect} proves the rectangularity
property of walks. In \cref{sec:cuts,sec:recognition} we decompose the
sorts and reconstruct an operation. \Cref{sec:affine} locates parity
on a single fiber. \Cref{sec:representation,sec:unary} study
pp-equivalence and the role of unary predicates. \Cref{sec:cover}
applies the results to graph covering. \Cref{sec:conclusions}
concludes with open problems.

\section{Functional templates and polymorphisms}\label{sec:basic}

\subsection{Equations over several sorts}

A finite multisorted relational template specifies finitely many
finite nonempty sorts and relations with a prescribed sort for each
coordinate. We regard different sorts as disjoint even if their
elements have the same names. An instance has a finite set of variables,
each with a specified sort, and a conjunction of constraints obtained by
applying the relations to variables of the indicated sorts. Variables
may occur repeatedly. A solution assigns a value of the correct sort
to every variable and satisfies all constraints.

A binary relation is functional from $A$ to $B$ if every $a\in A$
has at most one partner in $B$~\cite{david-functional}. We write
$f(x)=y$ for a constraint given by the graph of such a function.
If $f$ is partial, the constraint also requires that $x$ belongs to
its domain.

\begin{definition}\label{def:template}
In this paper a \emph{functional template} $\F$ consists of unary
predicates and surjections $f\colon A\to B$ with
$1\le |f^{-1}(b)|\le 2$ for every $b\in B$. For each map with a
double fiber we require the \emph{sibling involution} $\tau_f$ among
the maps. It exchanges the two elements of every double fiber and
fixes the elements of singleton fibers.
\end{definition}

The source and target sorts may coincide. Several maps may have the
same source and target. A bijection needs no additional map since its
sibling involution is the identity. A map with both kinds of fibers
is \emph{mixed}. In the special case of the $\{1,2\}$-functional
templates of~\cite{cover}, every map is bijective or uniformly
two-to-one and there are no additional restrictions by unary predicates.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \j/\name/\list in {0/Bijection/{0,1,2,3},1/Mixed/{0,1,1,2},2/Two-to-one/{0,0,1,1}}{
 \begin{scope}[xshift={5cm*\j}]
 \pgfmathtruncatemacro{\n}{3-\j}
 \foreach \i in {0,...,3}\node[v=opRed] (a\i) at (0,1.35-.9*\i) {$\i$};
 \foreach \i in {0,...,\n}\node[v=opGreen] (b\i) at (2.35,{(\n/2-\i)*.9}) {$\i$};
 \foreach \k [count=\i from 0] in \list \draw[mid=opBlueLink] (a\i)--(b\k);
 \ifnum\j=1 \draw[opOrangeLink,thick,<->,>=Stealth] (a1.west) to[bend right=65] (a2.west);\fi
 \ifnum\j=2 \foreach \a/\b in {0/1,2/3}\draw[opOrangeLink,thick,<->,>=Stealth] (a\a.west) to[bend right=65] (a\b.west);\fi
 \node[font=\normalsize] at (1,-2.12) {\name};
 \end{scope}}
\end{tikzpicture}
\caption{Three maps on a four-element sort. Orange arrows exchange
siblings. In the middle, $\tau_f$ fixes $0$ and $3$ and exchanges
$1$ and $2$. We omit the loops at fixed points.}\label{fig:maps}
\end{figure}

For example, consider the middle map in \cref{fig:maps}. If
$f(x)=f(x')=1$, the equation $\tau_f(x)=x'$ forces $x$ and $x'$
to be different. For the common image $0$ the same equation forces
them to be equal. Neither equality nor disequality alone captures the
sibling constraint on the whole sort.

\subsection{Defining new constraints}

A \emph{primitive-positive} (pp) formula is an existentially quantified
conjunction of relation atoms and equalities. Its free variables form
the interface of a constraint gadget. The gadget realizes a tuple if
its other variables can be assigned consistently. We allow repeated
variables and unused existential variables. By a \emph{pin} we mean a
unary singleton constraint $x=a$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \name/\lab/\i in {a/x/0,b/j/1,c/{j+1}/2,d/{j+2}/3,e/{j+3}/4,f/y/5}{
 \ifnum\i=0 \def\col{opGreen}\else\ifnum\i=5 \def\col{opGreen}\else\def\col{opRed}\fi\fi
 \node[v=\col,minimum size=11mm] (\name) at (2.25*\i,0) {$\lab$};}
\draw[mid=opBlueLink] (b)--node[above=2pt]{$q$}(a);
\draw[mid=opBlueLink] (e)--node[above=2pt]{$q$}(f);
\foreach \a/\b in {b/c,c/d,d/e}\draw[mid=opGray] (\a)--node[above=2pt]{$+1$}(\b);
\end{tikzpicture}
\caption{A pp-definition of disequality. The two green variables are
free. The four red variables are existentially quantified, with labels
indicating their values for a choice of $j$.}\label{fig:pp}
\end{figure}

\Cref{fig:pp} displays the gadget from the introduction. For example,
the pair $(0,2)$ has the witness $j=1$. The ordered pair $(0,0)$
has no witness since adding three sends both preimages of $0$ outside
their fiber. When replacing constraints by gadgets, we always take
fresh existential variables for each occurrence. This gives a
linear-size reduction for a fixed finite collection of pp-definitions.

A pp-defined subset of a sort can itself serve as a domain. We add
its defining formula once per variable. In particular, if $b$ can be
pinned, then $f(x)=b$ defines the fiber over $b$. On a double fiber,
$\tau_f$ acts as Boolean negation whichever element we call zero.

\subsection{Operations and powers}

An $r$-ary operation on a multisorted template is a family
$g_A\colon A^r\to A$. It preserves a relation if applying the
appropriate operation to each column of any $r$ rows of the relation
gives another row. A \emph{polymorphism} preserves all basic relations.
For a map $f\colon A\to B$ preservation says precisely that
\[
 f\bigl(g_A(a_1,\dots,a_r)\bigr)
   =g_B\bigl(f(a_1),\dots,f(a_r)\bigr).
\]
For a partial map this condition on tuples from its domain includes
the requirement that the left side be defined. For a unary predicate
$U$ it says that $g_A(U^r)\subseteq U$. Preservation of all pins
means \emph{idempotence}, namely $g_A(a,\ldots,a)=a$.

Polymorphisms preserve every pp-defined relation. Indeed, extend the
given rows to solutions of the defining conjunction. Applying the
operations also to the columns of witnesses produces the required new
witnesses. We use the converse for nonempty relations in
\cref{sec:hard}.

The power $\F^r$ has sorts $A^r$ and applies each map coordinatewise.
A unary predicate $U$ becomes $U^r$. A homomorphism between templates
of the same signature is a sortwise map preserving every relation.
Thus the polymorphisms of arity $r$ are exactly the homomorphisms
$\F^r\to\F$. The diagonal embeds $\F$ in this power, and idempotence
means that the homomorphism retracts the power onto the diagonal.

\paragraph{Why four arguments?}
A $3$-edge operation has four arguments. The three exceptional sets of
argument positions are $\{1,2\}$, $\{1,3\}$ and $\{4\}$. In each
case the operation must ignore the common exceptional value and
return the other value. The following table compares two sources of
such operations.
\[
\begin{array}{c|ccc}
 & (y,y,x,x)&(y,x,y,x)&(x,x,x,y)\\ \hline
 b-a+c & y-y+x & x-y+y & x-x+x\\
 \operatorname{maj}(b,c,d)&\operatorname{maj}(y,x,x)&
 \operatorname{maj}(x,y,x)&\operatorname{maj}(x,x,y)
\end{array}
\]
Here the first row uses an abelian group and the second uses a ternary
operation returning a repeated value whenever one exists. In both
rows $a,b,c,d$ denote the arguments in order. Either construction
works if the resulting operation preserves all constraints. This last
qualification matters even for unary predicates. For example,
$\{0,1\}\subseteq\Z_3$ is not closed under $b-a+c$.

\subsection{When constants are harmless}\label{sec:pins}

The \emph{state graph} has all states as vertices and joins $a$ to
$f(a)$ for each map and each state in its source. We ignore directions
when discussing connectedness. An endomorphism is a homomorphism
from a template to itself. A finite template is a \emph{core} if every
endomorphism is an automorphism.

\begin{lemma}\label{lem:core}
The image of an endomorphism of a functional template is a union of
components of the state graph. In particular every connected functional
template is a core.
\end{lemma}
\begin{proof}
Write $h$ for the endomorphism. Its image is closed under the maps.
If $b=h(b')$ and $f$ has target the sort of $b$, choose $a'$ with
$f(a')=b'$. Then $f(h(a'))=b$. This accounts for one preimage of
$b$, and applying $\tau_f$ supplies the other whenever there are two.
Thus the image is closed under traversing edges in either direction.
Connectedness now gives surjectivity. On a finite template a bijective
endomorphism permutes each finite relation and is an automorphism.
\end{proof}

For a core, adding constants preserves pp-equivalence~\cite[Lemma~3.9]{barto-oprsal-pinsker}.
For the complexity conclusion there is a direct argument. Introduce
one variable $v_a$ per state and impose all the facts of the template
on these variables. Replace $x=a$ by $x=v_a$. In every solution,
$a\mapsto v_a$ is an endomorphism and hence an automorphism.
Composing the solution with its inverse restores every pin at once.
Conversely, an assignment satisfying the pins extends by $v_a=a$.

\begin{corollary}\label{cor:components}
For every functional template, its restriction to the image of a
minimum-image endomorphism is a functional core. The unpinned CSP
has the complexity of the pinned CSP of this core.
\end{corollary}
\begin{proof}
The restriction keeps entire components, so each map retains the full
fiber of each retained target state and all sibling maps restrict.
Every sort is represented. A nonsurjective endomorphism of the image
would give a smaller image by composition. The original template and
the restriction admit homomorphisms in both directions. Composing
assignments with these homomorphisms proves the claim.
\end{proof}

This extension concerns fixed templates. It does not supply a
polynomial-time procedure for finding the core. For example, add to
each sort of the hard $q$-example one new state, with every map sending
the new source state to the new target state. The new fiber of the
projection is a singleton. Without pins every instance is solved by
the new states. With pins, hardness follows by using
connected instances of three-coloring. We may connect the components
of any graph by bridges, permuting colors independently as needed. Pin one vertex to color zero
in the reduction of \cref{fig:pp}. Every variable in the connected
gadget system must then stay in the original component. The pin costs
nothing since we can permute the colors of a proper coloring.

\section{The algebraic dichotomy}\label{sec:hard}

The main difficulty is to locate two values that can represent Boolean
variables. General results on edge operations give us an obstruction
with three coordinates. Each coordinate has two parts, but those parts
may be large, and we have no predicates naming them. We follow the
equations in a definition of the obstruction until a single fiber
separates the two parts. This is where the bound on fiber size enters.

\subsection{The scope of the argument}

\begin{theorem}\label{thm:partial}
Let $\Lambda$ be a finite multisorted template with unary predicates
including all pins and graphs of possibly partial functions with
fibers of size at most two. Suppose that on each double fiber
$\{a,b\}$ the relation $\{(a,b),(b,a)\}$ is pp-definable.
Then the alternatives in \cref{thm:functional} hold for $\Lambda$.
\end{theorem}

A total sibling involution is sufficient. Indeed, pin the image of
the two elements and restrict the involution to the resulting fiber.
\Cref{thm:partial} also allows us to obtain the exchange by a different
formula on each fiber. We will need the global involution again when
we study recognition.

To apply single-sorted algebraic results we take the disjoint union of
the sorts, retain the typed relations, and add each sort as a unary
predicate. A $3$-edge operation on this union restricts to a sorted
one. Conversely, retain a sorted operation on all homogeneous tuples.
On tuples using more than one sort, return the value prescribed by
\eqref{eq:edge} whenever it applies, and the first entry otherwise.
There is no conflict since two different identity patterns can coincide
only on constant tuples. Every column used to test a basic relation
is homogeneous. The extension therefore preserves every relation.
Instances over the original sorts translate by adding sort predicates.

If the operation exists, polynomial-time solvability follows from the
few-subpowers algorithm of Idziak et al.~\cite[Corollary~4.2]{few}.
We give the uniform version needed for recognition in
\cref{sec:uniform}. The rest of the section treats the case when
there is no such operation.

\subsection{Why a three-dimensional cube appears}

Consider three pairs of values $(x_i,y_i)$, one pair for each
coordinate. Imagine the eight corners of their product. Seven corners
are available and we wish to construct the eighth,
$(x_1,x_2,x_3)$. A \emph{cube term of dimension three} does this by
applying the same seven-argument term to each column of the seven
available rows. The order of the rows is fixed once and for all.
For example, suppressing the coordinate subscripts, the following
array lists the rows in a convenient order.
\[
 \begin{array}{c|ccc}
 &1&2&3\\\hline
 1&y&y&x\\
 2&y&x&x\\
 3&x&y&x\\
 4&x&x&y\\ \hline
 5&y&x&y\\
 6&x&y&y\\
 7&y&y&y\\ \hline
 \text{required output}&x&x&x
 \end{array}
\]
Reading down the first four rows gives exactly the three input
patterns in \eqref{eq:edge}. Thus a $3$-edge term completes this
cube using just the first four rows. It gives a cube term that
ignores its last three arguments. The converse is much deeper.
Starting with a term that uses all seven rows, one can construct a
$3$-edge term by composition~\cite[Theorem~2.12]{edge}.

This picture also explains the shape of the obstruction we seek.
Suppose a relation contains the seven rows above but omits their
required output. No cube term can preserve that relation. A single
missing tuple does not yet tell us how to express a Boolean clause.
The other states in each coordinate could interact in complicated
ways. The idempotent obstruction theorem of Kazda and Zhuk~\cite{kazda}
allows us to choose a relation in which each corner is replaced by
a whole box. Every tuple in each of the seven boxes is available and
the eighth box is empty. Within a box we can therefore choose witnesses
independently in the three coordinates.

\subsection{A cube with one box removed}

\begin{definition}
For nonempty proper subsets $C_i\subsetneq D_i$, $1\le i\le3$,
the \emph{chipped cube} with these parts is
\[
 R=(D_1\times D_2\times D_3)
       \setminus\bigl((D_1\setminus C_1)\times
       (D_2\setminus C_2)\times(D_3\setminus C_3)\bigr).
\]
\end{definition}

Give the elements of $C_i$ label zero and the remaining elements of
$D_i$ label one. Membership in $R$ depends only on the labels, and
$111$ is the only excluded triple. Every pair of coordinates has full
product projection. Nevertheless, fixing two labels to one restricts
the remaining coordinate to its zero part.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \z in {0,1}{
 \begin{scope}[xshift={5.5cm*\z}]
 \foreach \x in {0,1}\foreach \y in {0,1}{
  \pgfmathtruncatemacro{\bad}{\x*\y*\z}
  \ifnum\bad=1\def\col{opRed}\else\def\col{opGreen}\fi
  \draw[fill=\col BG,draw=\col,thick] (1.55*\x,1.08*\y) rectangle ++(1.55,1.08);
  \node[text=\col] at (1.55*\x+.775,1.08*\y+.54) {$\x\y\z$};}
 \node at (.775,-.38) {$C_1$};\node at (2.325,-.38) {$D_1\setminus C_1$};
 \node[anchor=east] at (0,.54) {$C_2$};\node[anchor=east] at (0,1.62) {$D_2\setminus C_2$};
 \node at (1.55,2.65) {\ifnum\z=0 $x_3\in C_3$\else $x_3\in D_3\setminus C_3$\fi};
 \end{scope}}
\end{tikzpicture}
\caption{Two slices of a chipped cube. Each green box is a full
Cartesian product. Removing the red box leaves all three pairwise
projections unchanged.}\label{fig:chip}
\end{figure}

\begin{lemma}\label{lem:chip}
If $\Lambda$ has no $3$-edge polymorphism, it pp-defines a chipped
cube in which each $D_i$ belongs to a single sort.
\end{lemma}
\begin{proof}
We first work on the disjoint union. We use two results on finite
algebras. A $3$-edge term exists exactly when a cube term of dimension
three exists~\cite[Theorem~2.12]{edge}. For a finite idempotent algebra,
the absence of the latter is equivalent to the existence of a
compatible ternary chipped cube~\cite[Corollary~17]{kazda}. Here
compatible means preserved by every basic operation of the algebra.
A term operation is obtained by composing these operations and
projections.

We need a cube preserved by \emph{all} polymorphisms. For each of the
finitely many candidate chipped cubes on the union that fails to be
preserved, select one polymorphism witnessing failure. Form an algebra
with these operations and a projection. All are idempotent by the pins.
All term operations are polymorphisms, so there is no $3$-edge term.
The quoted results give a compatible chipped cube $R$. By our choice
of witnesses no polymorphism violates $R$.

Here is the finite power argument turning preservation into a formula.
List the $s$ rows of $R$ and consider the $s$th power of the template.
Introduce a variable for every element of the power and impose every
basic fact of the power. The three columns of our list specify the
three free variables. A solution is an $s$-ary polymorphism. Its
values on the columns form a row of $R$. Conversely the $s$ coordinate
projections realize all rows. Quantifying every other variable gives
the desired formula. This construction is used only for existence.

Finally identify variables equated in the formula. No two free
variables coincide since every pair projects onto a product with
both factors of size at least two. Each free variable must occur in
a relation atom, since an independent coordinate is impossible in
\cref{fig:chip}. Every atom constrains its variables to particular
sorts. The formula is satisfiable, so these requirements agree.
Discarding unused variables and redundant sort tests yields a typed
formula, and each $D_i$ is the projection onto its free variable.
\end{proof}

\subsection{Following a Boolean choice through equations}

Fix a pp-definition of $R$ with free variables $x_1,x_2,x_3$.
For every variable $u$ let $S_u$ consist of its values in solutions
of the entire conjunction, including witnesses. The set $S_u$ is
pp-definable by quantifying all other variables. We may impose these
sets explicitly. Every equation $f(u)=v$ now restricts to a
surjection $S_u\to S_v$, even if the original map was partial.

Write $\chi_i\colon D_i\to\bits$ for the two labels in
\cref{fig:chip}. They describe the argument. We do not assume that
the predicates $\chi_i(x)=0$ and $\chi_i(x)=1$ are available.

\begin{lemma}\label{lem:locate}
For each $i$ there is a double fiber $B_i$ of a basic map and a
pp-defined relation $Q_i\subseteq B_i\times D_i$ with two nonempty
rows, one contained in $C_i$ and one contained in $D_i\setminus C_i$.
\end{lemma}
\begin{proof}
Join variables appearing together in an equation. The component of
$x_i$ must contain another free variable $x_j$. Otherwise the
definition would factor as $D_i$ times a binary relation, contradicting
the missing box. Choose a path from $x_i$ to $x_j$.

As illustrated in \cref{fig:trace}, at a variable $u$ along the path we maintain a pp-defined relation
$Q\subseteq S_u\times D_i$. For every $a\in S_u$ the row $Q(a)$ is
nonempty and all its elements have the same $\chi_i$-label. Call this
the label of $a$. We require also that on each solution, the label
of $u$ agrees with the label of $x_i$. Initially $Q$ is equality on
$D_i$.

\paragraph{Walking backwards.}
If the next equation is $f(v)=u$, use $Q'(b,x)\iff Q(f(b),x)$ on
$S_v$. Each new row copies one old row. In formulas, a function
application here and below abbreviates an intermediate variable and
its defining equation.

\paragraph{Walking forwards.}
If the equation is $f(u)=v$, try to take the union of the rows over
each fiber,
\[
 Q'(b,x)\iff \exists a\in S_u,\quad f(a)=b\ \land\ Q(a,x).
\]
If all the labels in each supported fiber agree, this union has a
single label and is nonempty. Both successful steps preserve the
agreement on solutions.

If we reached $x_j$, its value would determine the label of $x_i$.
But every fixed value of $x_j$ occurs with every value of $x_i$.
Hence some forward step fails. At this step two states of $S_u$
with different labels map to the same $b$. They exhaust the original
fiber over $b$ since there are at most two preimages. Pin $b$ and
restrict the current $Q$ to this fiber to obtain $Q_i$.
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\name/\lab in {0/l/{$x_i$},3/m/{$u$},6/n/{$v$},9/o/{$w$}}{
 \node at (\x,1.95) {\lab};}
\foreach \i/\j/\col in {0/0/opPurple,1/1/opPurple,2/2/opOrange}{
 \node[v=\col] (l\i) at (0,1.1-1.1*\i) {\ifnum\i=2 $1$\else $0$\fi};
 \node[v=\col] (m\i) at (3,1.1-1.1*\i) {\ifnum\i=2 $1$\else $0$\fi};
 \draw[mid=opGray] (m\i)--(l\j);}
\node[v=opPurple] (n0) at (6,.8) {$0$};
\node[v=opOrange] (n1) at (6,-.8) {$1$};
\draw[mid=opGray] (m0)--(n0);\draw[mid=opGray] (m1)--(n0);\draw[mid=opGray] (m2)--(n1);
\node[v=opGreen] (o) at (9,0) {$b$};
\draw[mid=opBlueLink] (n0)--(o);\draw[mid=opBlueLink] (n1)--(o);
\draw[opBlue,dashed,thick] (6,0) ellipse (.58 and 1.36);
\node at (1.5,-1.98) {Pull back};\node at (4.5,-1.98) {Merge};\node at (7.5,-1.98) {Stop};
\end{tikzpicture}
\caption{Transporting labels in \cref{lem:locate}. The first merge
combines two rows labeled zero. At the second merge the labels differ,
so pinning $b$ exposes the desired Boolean domain. Numbers are labels
and may occur on several distinct states.}\label{fig:trace}
\end{figure}

\paragraph{Example of the first failed step.}
Let $T=\bits^3\setminus\{111\}$, $P=\bits^2$ and $B=\bits$.
Use the projections $p_{12},p_{23}\colon T\to P$ onto the indicated
pairs and $f,g\colon P\to B$ onto the first and second bit,
respectively. Include sibling exchanges and pins. Each projection
out of $T$ has three double fibers and one singleton fiber.
A ternary relation on $B$ is given by the equations
\[
 p_{12}(t)=u,\qquad p_{23}(t)=v,\qquad
 f(u)=x_1,\qquad f(v)=x_2,\qquad g(v)=x_3.
\]
It consists of all bit triples except $111$. Every state of every
variable occurs in a solution.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[font=\small]
\node[v=opPurple,minimum size=8mm] (t) at (0,0) {$t$};
\node[v=opRed] (u) at (-2.5,0) {$u$};
\node[v=opRed] (v) at (2.5,0) {$v$};
\node[v=opGreen] (x) at (-4.65,0) {$x_1$};
\node[v=opGreen] (y) at (4.65,.85) {$x_2$};
\node[v=opGreen] (z) at (4.65,-.85) {$x_3$};
\draw[mid=opGray] (t)--node[above=3pt]{$p_{12}$}(u);
\draw[mid=opBlueLink] (t)--node[above=3pt]{$p_{23}$}(v);
\draw[mid=opGray] (u)--node[above=3pt]{$f$}(x);
\draw[mid=opGray] (v)--node[above=3pt]{$f$}(y);
\draw[mid=opGray] (v)--node[below=3pt]{$g$}(z);
\node[below=4pt] at (u.south) {$ij$};
\node[below=4pt] at (t.south) {$ijk$};
\node[below=4pt] at (v.south) {$jk$};
\end{tikzpicture}
\caption{Following the first bit from $x_1$ towards $x_2$.
The backward steps to $u$ and $t$ retain it. The blue forward
step forgets it on the fiber $\{000,100\}$ over $00$.}
\label{fig:forget}
\end{figure}

Follow the path from $x_1$ to $x_2$ in \cref{fig:forget}. At $u=ij$
the label of $x_1$ is $i$, and at $t=ijk$ it is still $i$. There
is no label we can assign to $v=00$ since $t=000$ and $t=100$
both map to it. Pinning $v=00$ leaves exactly these two possibilities.
The relation $Q_1$ associates $000$ with $0$ and $100$ with $1$.
In contrast, pinning $v=11$ would leave only $011$. The proof selects
a fiber where the label is actually lost.

\subsection{One fiber suffices}

Temporarily denote the members of each $B_i$ by their two row labels.
Use $N_i$ for the pp-defined exchange on $B_i$. The formula
\[
 T(b_1,b_2,b_3)\iff
 \exists x_1,x_2,x_3,\quad R(x_1,x_2,x_3)\land
             \bigwedge_{i=1}^3 Q_i(b_i,x_i)
\]
defines all triples except $111$. Indeed, each row offers at least
one choice and every choice gives the same answer to the membership
test for $R$. This is precisely why the rows of $Q_i$ need not fill
the two parts.

The three bits still live on potentially different sorts. Pin the
remaining coordinate of $T$ to one to get a typed NAND relation
$T_{ij}$ on $B_i\times B_j$. Then
\[
 L_{ij}(b,c)\iff
 T_{ij}\bigl(b,N_j(c)\bigr)\land T_{ij}\bigl(N_i(b),c\bigr)
\]
requires equal labels. The first conjunct forbids $(1,0)$ and the
second forbids $(0,1)$. These relations copy both missing arguments
from $B_1$ to their respective fibers. We have therefore defined on
$B_1$ the clause excluding $111$. Applying the exchange to any subset
of its arguments excludes any chosen triple.

\begin{proof}[Proof of \cref{thm:partial,thm:functional}]
The positive case follows from the few-subpowers algorithm.
Otherwise \cref{lem:chip,lem:locate} and the preceding construction
give all signed clauses on one fiber. Restrict every Boolean variable
to that fiber and use fresh witnesses for each clause. This reduces
$\sat$ to the fixed-template CSP, which belongs to $\NP$.

The two structural alternatives are incompatible. The clause excluding
$000$ contains $110,100,010,001$. Applied to these rows in order,
the three identities force the output to be $000$. Thus no $3$-edge
polymorphism preserves this pp-defined clause. The hypothesis on
exchanges in \cref{thm:partial} holds for $\F\pin$ by the sibling
involutions.
\end{proof}

\section{Three marked vertices in the third power}\label{sec:cube}

The operation in \cref{thm:functional} has four arguments. There is
also a characterization using three arguments and a separate test for
each sibling pair. It is often easier to exhibit a different map for
each pair than to specify a table on all quadruples.

\subsection{Synchronized walks}

In the state graph of $\F^3$ a vertex is a triple of states in the same
sort. Each named map acts on all three coordinates at once. We call
this the \emph{synchronized cube}. We retain the names and directions
of the maps and the unary predicates $U^3$. A retraction of this cube
onto its diagonal is a family $r_A\colon A^3\to A$ commuting with
these maps, preserving the unary predicates and satisfying
$r_A(x,x,x)=x$.

\begin{theorem}\label{thm:cube}
A functional template admits a $3$-edge polymorphism if and only if
for every double fiber $\{a,b\}$ there is a retraction of the
synchronized cube onto its diagonal satisfying
\[
 r(b,a,a)=r(a,b,a)=r(a,a,b).
\]
The retraction may depend on the fiber. Its common value is $a$ or $b$.
\end{theorem}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\y/\z/\col in {0/0/0/opPurple,1/0/0/opOrange,0/1/0/opOrange,0/0/1/opOrange,1/1/0/opBlue,1/0/1/opBlue,0/1/1/opBlue,1/1/1/opPurple}
 \node[v=\col,minimum size=8.5mm] (n\x\y\z) at (3*\x+1.55*\z,2.1*\y+1.22*\z) {$\x\y\z$};
\foreach \x in {0,1}\foreach \y in {0,1}{
 \draw[opGray!50] (n0\x\y)--(n1\x\y);
 \draw[opGray!50] (n\x0\y)--(n\x1\y);
 \draw[opGray!50] (n\x\y0)--(n\x\y1);}
\draw[arr=opGray] (5.5,1.66)--node[above]{$r$}(7.05,1.66);
\node[v=opPurple] at (8,2.85) {$1$};
\node[v=opPurple] at (8,.47) {$0$};
\node[anchor=west] at (8.65,2.85) {$r(111)=1$};
\node[anchor=west] at (8.65,.47) {$r(000)=0$};
\node[opOrange] at (9.5,1.66) {$r(100)=r(010)=r(001)$};
\end{tikzpicture}
\caption{The eight triples over a sibling pair, written as $0,1$.
Purple marks the diagonal. The three orange triples must have the
same image. The gray cube frame indicates coordinates, not maps of
the template. The retraction must extend to the entire third power.}
\label{fig:marked}
\end{figure}

The map defining the fiber sends all three marked points to the same
diagonal point. Hence their images under any retraction lie in the
fiber. Commutation with the sibling involution shows that exchanging
the names $a,b$ makes no difference.

\subsection{A three-row calculation}

\begin{proof}[Proof of \cref{thm:cube}]
Write the two states as $0,1$. For every retraction record its three
outputs on the orange points of \cref{fig:marked}, in the indicated
order. Let $R\subseteq\bits^3$ be the set of records. The three
projections show that $R$ contains the three unit vectors
$u_1,u_2,u_3$. Permuting the inputs of a retraction permutes its record,
so $R$ is symmetric in the coordinates.

Suppose a $3$-edge polymorphism $e$ exists. Applying $e$ pointwise to
four retractions gives another retraction by idempotence. Thus $R$
is closed under $e$. We seek a constant record. If $R$ contains a
vector of weight two, it contains $110$, and
\[
 e(110,100,010,001)=000
\]
coordinatewise. If there is no constant record, only the three unit
vectors remain.

Let $d_i$ be the output of $e$ on the four-bit tuple having its only
one in position $i$. These are bits since the fiber is closed under
$e$. We have $d_4=0$. Now
\[
 \begin{aligned}
 e(u_1,u_1,u_2,u_3)&=(0,d_3,0),\\
 e(u_1,u_2,u_1,u_3)&=(0,d_2,0).
 \end{aligned}
\]
Both records have weight one, so $d_2=d_3=1$. But the first two
entries of $e(u_3,u_1,u_2,u_3)$ are then both one, a contradiction.

Conversely, if there is no $3$-edge polymorphism,
\cref{thm:functional} provides a double fiber on which all signed
clauses are pp-definable with pins. Conjoin the clauses excluding
the five triples other than the unit vectors. Every retraction
preserves the resulting relation, since it is an idempotent
polymorphism and hence preserves the pins. Applying a retraction to
the three unit rows produces its record. A constant record cannot
belong to this relation.
\end{proof}

\paragraph{Example.}
For $p(j)=j\bmod3$, use $r(x,y,z)=x-y+z$ on both sorts.
It commutes with the translations and the projection. For siblings
$a,b$ we have $b-a=3=-3$ in $\Z_6$. The three outputs are
$b,2a-b,b$, all equal to $b$. There are no double fibers to check
on the smaller sort. In the $q$-example the test must fail on some
fiber, as one also sees from the disequality relation. Indeed a
$3$-edge polymorphism preserving disequality on $\Z_3$ would satisfy
\[
 e(1,1,0,0)=0,\qquad e(2,1,2,1)=1,\qquad e(2,2,2,0)=2.
\]
The tuple $(0,0,1,2)$ differs from each input tuple in every
coordinate, leaving no possible output.

The synchronized cube has polynomial size, but searching for a
retraction is itself a constraint problem over the input template.
We next develop a recognition algorithm that does not assume we can
solve such problems in advance.

\section{Rectangularity of walks}\label{sec:rect}

Starting from a given state, follow a prescribed sequence of maps.
In a forward step the next state is determined. A backward step
may offer a choice of two siblings. We ask how the set of possible
endpoints depends on the initial state. This question will allow us
to find a binary partition without knowing a polymorphism.

\subsection{Words and their relations}

A \emph{word} $W$ from $A$ to $B$ is a composable sequence of maps
and their formal inverses. We read words from left to right. Thus
$f^{-1}g$ takes a preimage under $f$ and then applies $g$.
We use $W$ also for the relation of possible pairs of endpoints and
write $W(a)$ for its row at $a$. The reverse word $W^{-1}$ traverses
the steps in reverse order and direction. An empty word denotes equality.
Every row and every column is nonempty by surjectivity. Each word
relation is pp-defined by the path of its equations.

A binary relation is \emph{rectangular} if any two rows are identical
or disjoint. Equivalently, whenever $(a,b),(a',b),(a',b')$ belong
to the relation, so does $(a,b')$. Its bipartite graph is a disjoint
union of complete bipartite graphs, ignoring isolated vertices.

\begin{theorem}[Rectangularity]\label{thm:rect}
Suppose $\F$ admits a $3$-edge polymorphism. Every word relation is
rectangular. Moreover, if each backward step chooses a uniformly
random preimage independently given the current state, intersecting
rows have identical endpoint distributions.
\end{theorem}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p in {0,1}{
 \begin{scope}[xshift={7.4cm*\p}]
 \foreach \i in {0,1,2}{
  \node[v=opRed] (x\i) at (0,1.25-1.25*\i) {$\i$};
  \node[v=opGreen] (y\i) at (3.15,1.25-1.25*\i) {$\i$};}
 \ifnum\p=0
 \foreach \i/\j in {0/0,0/1,1/0,1/1,2/2}\draw[opBlueLink,thick] (x\i)--(y\j);
 \node at (1.57,-2) {Rectangular};
 \else
 \foreach \i/\j in {0/1,0/2,1/0,1/2,2/0,2/1}\draw[opGray,thick] (x\i)--(y\j);
 \foreach \i/\j in {0/2,1/2,1/0}\draw[opBlueLink,very thick] (x\i)--(y\j);
 \draw[opRedTitle,thick,dashed] (x0)--(y0);
 \node at (1.57,-2) {Missing corner};
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{On the left, states $0$ and $1$ reach the same set. On the
right, the word $q^{-1}({+}1)^3q$ gives disequality. The three
blue edges would force the dashed red edge by rectangularity.}
\label{fig:rect}
\end{figure}

A single equation has rectangular support, but composition can destroy
this property, as in \cref{fig:rect}. The difficulty is that backward
choices at different stages may depend on all preceding choices.
We first prove a statement about joint distributions that does not
involve maps.

\subsection{Invariant distributions}

Fix $3$-edge operations on the sets in question. A distribution on $A$
is \emph{invariant} if, for four independent samples of that law,
$e_A(X_1,X_2,X_3,X_4)$ has the same law. For a law on $A\times B$
we use the operation coordinatewise. We sample four independent
\emph{pairs}. The two states within each pair can be dependent.
Invariance of the joint law implies invariance of both marginals.

Point masses are invariant by idempotence. Limits of invariant laws
are invariant because the probability of each output is a polynomial
in the input probabilities. Also, the support of an invariant law is
closed under the operation.

\begin{lemma}[Independence]\label{lem:independence}
Let $(X,Y)$ have a finite invariant joint distribution. Form the
bipartite graph on the two marginal supports, joining $x$ to $y$ when
$\Pr[X=x,Y=y]>0$. If this graph is connected, then $X$ and $Y$ are
independent.
\end{lemma}

We use the \emph{maximal correlation} between real-valued functions
of $X$ and $Y$. By Witsenhausen's tensorization
theorem~\cite{witsenhausen}, taking independent copies leaves this
maximum unchanged. We give the argument for four copies because we
need the equality case. Attaining the maximum forces a sum of
single-coordinate functions, whose variance we can then compute
from the edge identities.

\begin{proof}
Assume dependence. In the space of real functions on the support of
$X$, use the inner product $\langle a,a'\rangle=\E[a(X)a'(X)]$
and similarly for $Y$. A function is centered if its mean is zero.
Consider
\[
 \rho=\max\bigl\{\E[a(X)b(Y)]:
       \E a(X)=\E b(Y)=0,\quad
       \E a(X)^2=\E b(Y)^2=1\bigr\}.
\]
The maximum exists by finite dimensionality. Some two event indicators
are correlated, so centering, scaling and choosing the sign gives
$\rho>0$. By Cauchy--Schwarz, $\rho\le1$. Equality would give
$a(X)=b(Y)$ almost surely. Such functions agree along every edge
of the support graph, so connectedness would make them constant.
Hence $0<\rho<1$.

\paragraph{Four independent copies.}
Let $a,b$ attain the maximum. For independent copies $(X_i,Y_i)$ set
\[
 F=a\bigl(e_A(X_1,X_2,X_3,X_4)\bigr),\qquad
 G=b\bigl(e_B(Y_1,Y_2,Y_3,Y_4)\bigr).
\]
By joint invariance these centered unit functions again have
$\E[FG]=\rho$. We show that this forces $F$ to be a sum of functions
of individual coordinates.

The conditional expectation operator $Th(y)=\E[h(X)\mid Y=y]$
preserves constants and sends centered functions to centered functions.
On centered functions its norm is $\rho$, since maximizing
$\langle Th,b\rangle$ over centered unit $b$ gives $\|Th\|$.
Choose an orthonormal basis of right singular vectors on this
subspace and adjoin the constant function $1$. Thus distinct basis
functions have orthogonal images and each nonconstant basis function
has image of norm at most $\rho$.

Products of four basis functions, one for each $X_i$, form an
orthonormal basis on the product space. Independence gives
\[
 \E\left[\prod_{i=1}^4 h_i(X_i)\,\middle|\,Y_1,\dots,Y_4\right]
    =\prod_{i=1}^4 (Th_i)(Y_i).
\]
The images of different basis products are orthogonal. For example, the product
$h_1(X_1)h_3(X_3)$ of two centered basis functions has conditional
expectation $(Th_1)(Y_1)(Th_3)(Y_3)$. Since $Y_1$ and $Y_3$ are
independent, its squared norm is the product of the two squared
norms, at most $\rho^4$. A product
with $j$ nonconstant factors has image of norm at most $\rho^j$.
Write $F_j$ for the part of $F$
with exactly $j$ nonconstant factors. Since $F$ is centered, $F_0=0$.
Orthogonality and Cauchy--Schwarz give
\[
 \rho^2=\E[FG]^2
 \le \bigl\|\E[F\mid Y_1,\dots,Y_4]\bigr\|^2
 \le \sum_{j=1}^4 \rho^{2j}\|F_j\|^2
 \le \rho^2\sum_{j=1}^4\|F_j\|^2=\rho^2.
\]
The last inequality is strict if any $F_j$ with $j\ge2$ is nonzero,
since $0<\rho<1$. Thus each such $F_j$ vanishes.

\paragraph{Using the identities.}
Only single-coordinate terms remain. For centered functions $h_i$
and every tuple from the marginal support we obtain
\[
 a\bigl(e_A(x_1,x_2,x_3,x_4)\bigr)
   =h_1(x_1)+h_2(x_2)+h_3(x_3)+h_4(x_4).
\]
Indeed every such tuple has positive probability. Substitute
$(y,y,x,x)$ and vary $y$ with $x$ fixed. The left side is $a(x)$,
so $h_1+h_2$ is constant and thus zero by centering. The other
two identities give $h_1+h_3=0$ and $h_4=0$. On a constant tuple
$\sum_i h_i=a$. Consequently
\[
 F=-a(X_1)+a(X_2)+a(X_3).
\]
The right side has variance three by independence and normalization.
The left side has variance one. This contradiction proves independence.
\end{proof}

\subsection{Random backward steps}

A word $W$ defines a transition matrix $K_W$ by making the uniform
choices of \cref{thm:rect}. Its positive entries are precisely the
pairs in $W$. Write $K_W(a,\cdot)$ for the output law from $a$.

\begin{lemma}\label{lem:lifts}
Fix a $3$-edge polymorphism of $\F$. From states $a_1,\ldots,a_4$
run four independent walks along $W$, with endpoints $Z_1,\ldots,Z_4$.
Then $e(Z_1,\ldots,Z_4)$ has distribution
$K_W(e(a_1,\ldots,a_4),\cdot)$. Consequently a walk started with an
invariant distribution gives an invariant joint law of its two endpoints.
\end{lemma}
\begin{proof}
For a forward step the assertion is commutation. Consider a backward
step of $f$. Conditional on $a_1,\ldots,a_4$, choose $Z_i$ uniformly
in $f^{-1}(a_i)$. Commutation puts the output in the fiber over
$e(a_1,\ldots,a_4)$. If this fiber is double, applying $\tau_f$
simultaneously to all four samples preserves their joint law (\cref{fig:lifts}) and
exchanges the two possible outputs. The probabilities must be equal.
In a singleton fiber the result is forced. Successive conditioning
proves the assertion for a word. When the four initial states are
independent with the same invariant distribution, their combined
initial state has that distribution and the stated conditional
transition gives the joint law.
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \i in {1,2,3,4,5}{
 \pgfmathsetmacro{\xx}{1.95*\i+(\i==5 ? 2 : 0)}
 \node[v=opGreen] (b\i) at (\xx,0) {\ifnum\i=5 $b$\else $a_{\i}$\fi};
 \ifnum\i=2
 \node[v=opRed] (x\i) at (\xx,1.9) {};
 \draw[mid=opBlueLink] (x\i)--(b\i);
 \else
 \node[v=opRed] (x\i) at (\xx-.47,1.9) {};
 \node[v=opRed] (y\i) at (\xx+.47,1.9) {};
 \draw[mid=opBlueLink] (x\i)--(b\i);\draw[mid=opBlueLink] (y\i)--(b\i);
 \draw[opOrangeLink,thick,<->,>=Stealth] (x\i.north) to[bend left=56] (y\i.north);
 \fi}
\foreach \yy in {0,1.9}\draw[arr=opGray] (8.85,\yy)--node[above]{$e$}(10.65,\yy);
\end{tikzpicture}
\caption{Uniform lifting through a mixed map. Here
$b=e(a_1,a_2,a_3,a_4)$. Simultaneously exchanging all siblings on the
left keeps the distribution of the samples unchanged and swaps the two
possible outputs on the right.}\label{fig:lifts}
\end{figure}

\begin{proof}[Proof of \cref{thm:rect}]
Consider a connected component of the bipartite support of $W$, with
source states $D$ and target states $E$. Walk along $W$ and then
along $W^{-1}$, using fresh choices. The resulting Markov chain on
$D$ has transition matrix $K_WK_{W^{-1}}$ restricted to $D$.
The reverse matrix has transposed support, although its probabilities
need not be transposes of those in the forward matrix. Thus source
states sharing an endpoint communicate in one round. The chain is
irreducible by connectedness and aperiodic since every state has a
positive probability of returning to itself.

Starting at a point mass, the distributions converge to the unique
stationary distribution $\mu$ on $D$, which has full support.
Every iterate is invariant under the operation by \cref{lem:lifts},
so $\mu$ is invariant too. Now start at $X\sim\mu$ and make just
the forward walk along $W$, ending at $Y$. The joint law is invariant
and has precisely the chosen component as support. By
\cref{lem:independence} it is a product law. In particular every
$x\in D$ gives the same distribution on $E$ and reaches all of $E$.
\end{proof}

\begin{corollary}\label{cor:full}
If a word from $A$ to itself realizes $A\times A$ and the template
admits a $3$-edge polymorphism, then $A$ has an invariant distribution
of full support for this operation.
\end{corollary}
\begin{proof}
Use the initial distribution $\mu$ constructed in the preceding proof.
\end{proof}

The algorithm below uses only supports. The distributions explain why
a failure of the support test is decisive.

\subsection{What rectangularity can miss}\label{sec:walk-counterexample}

A word can take a state through a sequence of maps. An equation can
also require the last state to equal the first. Even a single test
of this form can reveal a Boolean constraint that the rectangle
test misses.

\begin{proposition}\label{prop:walk-counterexample}
There is a $\{1,2\}$-functional template with a connected state graph
and no unary predicates that satisfies both conclusions of
\cref{thm:rect} but admits no $3$-edge polymorphism. Its CSP is
$\NP$-complete without pins.
\end{proposition}

\begin{proof}
Use three sorts $B=\bits$, $A=\bits^2$ and $D=\bits^3$. Write $ij$
and $ijt$ for bit strings. Take the three maps $A\to B$ given by
\[
 f(ij)=i,\qquad g(ij)=j,\qquad h(ij)=i\oplus j,
\]
and the projection $p\colon D\to A$ given by $p(ijt)=ij$.
Include all four sibling involutions. They flip the second bit of $A$,
the first bit of $A$, both bits of $A$, and the last bit of $D$,
respectively. The first two flips connect all states of $A$, and
each state of $B$ and $D$ is adjacent to a state of $A$.

So far all maps are affine over $\Z_2$, and the coordinatewise
operation $e(a,b,c,d)=a\oplus b\oplus c$ is a $3$-edge polymorphism.
Add just one permutation $\sigma$ of $D$. It exchanges $110$ and
$111$ and fixes the other six states (\cref{fig:walk-counterexample}).

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\a/\out in {0/00/001,1/01/010,2/10/100,3/11/111}{
 \begin{scope}[xshift={3.02cm*\x}]
 \draw[opPurple,fill=opPurpleBG!30,rounded corners=5mm]
    (-1.35,1.42) rectangle (1.35,3.31);
 \foreach \t in {0,1}{
  \node[v=opPurple,minimum size=8.5mm] (d\t) at (-.73+1.46*\t,2.04) {$\a\t$};
  \ifnum\x<3
   \draw[mid=opOrangeLink] (d\t.140) .. controls +(-.47,.96) and
      +(.47,.96) .. (d\t.40);
  \fi}
 \ifnum\x=3
   \draw[mid=opOrangeLink] (d0.70) .. controls +(.18,.92) and
      +(-.18,.92) .. (d1.110);
   \draw[mid=opOrangeLink] (d1.150) to[bend right=18] (d0.30);
 \fi
 \node[v=opRed,minimum size=7.6mm] (a) at (0,0) {$\a$};
 \foreach \t in {0,1}\draw[mid=opBlueLink] (d\t)--(a);
 \ifnum\x=3
   \node[opGray] (last) at (0,-.96) {$\out$};
   \draw[opRedTitle,thick] (last.south west)--(last.north east);
 \else
   \node[opGreen] at (0,-.96) {$\out$};
 \fi
 \end{scope}}
\node[anchor=east,opPurple] at (-1.6,2.04) {$D$};
\node[anchor=east,opRed] at (-1.6,0) {$A$};
\node[anchor=east] at (-1.6,-.96) {$(f,g,1-h)$};
\end{tikzpicture}
\caption{The four fibers of $p$ (blue). The permutation $\sigma$
(orange) stays within each fiber. Requiring a fixed point of $\sigma$
excludes exactly the last fiber. The remaining triples in the bottom
row have exactly one entry equal to one.}\label{fig:walk-counterexample}
\end{figure}

\paragraph{Why every word passes the test.}
Inside $D$ both $\sigma$ and $\tau_p$ permute each fiber of $p$.
Every excursion from $A$ into $D$ and back therefore has the form
$p^{-1}Wp$, where $W$ preserves each fiber. The excursion returns
to its starting state with probability one, so we may delete it.
A word entirely inside $D$ is a permutation. For a word starting
in $D$ and leaving it, the initial permutations have no effect on
the subsequent application of $p$. Similarly a final step $p^{-1}$
gives a uniform lift, and any subsequent permutations within $D$
preserve this distribution.

We have thus removed all occurrences of $\sigma$ without changing
the endpoint laws of any word that leaves or enters $D$. For the
remaining affine steps, each backward choice can be implemented
using a fresh independent fair bit. The endpoint from a state $x$
has the form $Lx+Mu+c$ over $\Z_2$, where $u$ collects the random
bits. It is uniform on the coset $Lx+c+\operatorname{im}M$ because
all nonempty fibers of $M$ have the same size. Two such cosets are
identical or disjoint.

\paragraph{What a fixed point reveals.}
The following pp-formula selects exactly $00,01,10$ in $A$:
\[
 U(x)\iff\exists z\in D,\quad p(z)=x\land\sigma(z)=z.
\]
Boolean negation is available since $f(\tau_g(x))=1-f(x)$ and
$f$ is onto. Consequently we can pp-define on $B$ the relation
\[
 \bigl\{(f(x),g(x),1-h(x)):x\in U\bigr\}
   =\{001,010,100\}.
\]
Thus we can express every equation $a+b+c=1$ over Boolean variables,
with addition in the integers. This gives a reduction from positive
one-in-three satisfiability~\cite{schaefer}, and membership in $\NP$
is immediate.

Finally, any $3$-edge polymorphism would preserve the displayed
relation. Applying it coordinatewise to the three unit vectors
with repetitions gives the contradiction in the three-row calculation
of \cref{thm:cube}. Hence no such polymorphism exists.
\end{proof}

\subsection{Neither Maltsev nor majority is necessary}\label{sec:separation}

Two familiar ternary operations give $3$-edge operations. A \emph{Maltsev}
operation $m$ satisfies $m(x,y,y)=m(y,y,x)=x$, so we may take
$e(a,b,c,d)=m(b,a,c)$. For a \emph{majority} operation $M$, which
returns the repeated value whenever two inputs agree, we may take
$e(a,b,c,d)=M(b,c,d)$. We can use both constructions in a single
connected template.

\begin{proposition}\label{prop:separation}
There is a connected $\{1,2\}$-functional template without unary
predicates that admits a $3$-edge polymorphism but admits neither
a Maltsev nor a majority polymorphism.
\end{proposition}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small,
 sort/.style={v=#1,minimum size=10mm},map/.style={arr=opBlueLink}]
\node[sort=opPurple] (D) at (0,0) {$D$};
\node[sort=opRed] (A) at (2.45,0) {$A$};
\node[sort=opGreen] (B) at (4.9,0) {$B$};
\node[sort=opGray] (S) at (7.2,0) {$S$};
\node[sort=opGreen] (Bp) at (9.5,0) {$B'$};
\node[sort=opRed] (Ap) at (12.45,0) {$A'$};
\draw[map] (D)--node[above]{$p$}(A);
\draw[arr=opGray] (D.135) .. controls +(-.5,1.05) and +(.5,1.05) ..
 node[above]{$\sigma$}(D.45);
\draw[map] (A) to[bend left=27] node[above]{$f$}(B);
\draw[map] (A) to[bend right=27] node[below]{$g$}(B);
\draw[map] (B)--(S);
\draw[map] (Bp)--(S);
\draw[map] (Ap) to[bend right=34] node[above]{$f'$}(Bp);
\draw[map] (Ap)--node[above]{$g'$}(Bp);
\draw[map] (Ap) to[bend left=34] node[below]{$h'$}(Bp);
\foreach \x/\n in {D/8,A/4,B/2,S/1,Bp/2,Ap/4}
 \node[opGray] at (\x.south) [below=2pt] {$\n$};
\node[opTeal] at (2.45,-1.47) {Majority on the last three inputs};
\node[opTeal] at (10.975,-1.47) {XOR of the first three inputs};
\end{tikzpicture}
\caption{A single $3$-edge polymorphism assembled from two operations.
Each vertex represents a sort of the indicated size. Blue arrows are
two-to-one maps. We omit their sibling involutions. The two sides
agree on the singleton $S$.}\label{fig:separation}
\end{figure}

\begin{proof}
We use two parts of the example in \cref{prop:walk-counterexample},
with separate copies of the shared sorts (\cref{fig:separation}).

\paragraph{The left side rules out Maltsev.}
Keep $D,A,B,p,\sigma,f,g$ and the sibling involutions of $p,f,g$.
The fixed points of $\sigma$ still allow us to exclude $11$ from $A$.
Consequently the formula
\[
 \exists z\in D,\quad \sigma(z)=z\ \land\ f(p(z))=x\ \land\ g(p(z))=y
\]
defines $\{00,01,10\}$ on $B$. Applying a Maltsev operation to
$10,00,01$ in that order gives $11$, a contradiction.

We construct a majority polymorphism. Use Boolean majority on $B$
and coordinatewise majority on $A$. These operations commute with
$f,g$ and the two bit flips. To combine three strings in $D$, take
the coordinatewise majority $a$ of their two-bit prefixes. At least
one input has prefix $a$, since each majority bit occurs in at least
two of the three positions. If all three prefixes agree, take the
majority of the last bits. Otherwise use the last bit of the first
input with prefix $a$.

This rule returns a repeated string whenever there is one. It commutes
with $p$ by construction. Flipping the last bit on any one fiber
flips the output bit precisely when the output belongs to that fiber.
Thus the rule commutes with both $\sigma$ and $\tau_p$.

\paragraph{The right side rules out majority.}
On fresh sorts $A'=\bits^2$ and $B'=\bits$, take copies $f',g',h'$
of the two coordinate projections and parity, with their sibling
involutions. A majority on $B'$ is forced, and $f',g'$ force it
to act coordinatewise on $A'$. The majority of $00,01,10$ is $00$,
whereas the majority of their parities is one. This contradicts
preservation of $h'$. On the other hand, ternary XOR is a Maltsev
polymorphism on these two sorts, since it commutes with every affine map.

\paragraph{Joining the two sides.}
Map $B$ and $B'$ onto a common singleton sort $S$ and include the
two sibling involutions, both Boolean complementation. In each part the two coordinate flips connect
the four states of its square, and every other state has a neighbor
in that square. The maps to $S$ therefore connect the state graph. On the left take majority of the last three arguments
and on the right take XOR of the first three. Both commute with
complementation and with the maps to $S$, where the operation is
unique. They give a $3$-edge polymorphism of the whole template.
A Maltsev or majority polymorphism would restrict to both sides,
which we have ruled out.
\end{proof}

\subsection{Which fiber symmetries suffice?}\label{sec:symmetry}

The bound of two is essential to the step in \cref{lem:locate} where
we isolate a Boolean domain. The walk argument uses a different property.
It needs enough symmetry to ensure that the combined lift is uniform.
This observation extends the walk theorem beyond double fibers.

\begin{proposition}\label{prop:transitive}
Consider a finite multisorted template with unary predicates and
surjections of arbitrary fiber size. Suppose that for each
$f\colon A\to B$ there is a group $G_f$ of permutations of $A$
whose graphs are pp-definable with pins, such that $f\circ g=f$
for every $g\in G_f$ and $G_f$ acts transitively on every fiber of $f$.
If the template admits a $3$-edge polymorphism, the conclusions of
\cref{thm:rect} hold.
\end{proposition}
\begin{proof}
Fix the input states of a backward step and draw four independent
uniform lifts $Z_1,\dots,Z_4$ as in \cref{lem:lifts}. For any
$g\in G_f$, the tuple $(g(Z_1),\dots,g(Z_4))$ has the same law.
Since the operation preserves pins and the graph of $g$, its output
on this tuple is $g(e(Z_1,\dots,Z_4))$. Hence the law of the output
is invariant under $G_f$. It is supported on the required fiber by
commutation with $f$. Transitivity on that fiber gives equal
probabilities to all its elements. This proves the lifting step.
The independence lemma and the return walk argument are unchanged.
\end{proof}

For example, one permutation cycling the elements of each fiber
suffices, even if its cycles have different lengths. With double
fibers its role is exactly that of $\tau_f$. The same permutation
must act on all four samples in the proof. Being able to exchange
two elements only on a restricted domain is a weaker requirement.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \i in {0,1,2}\node[v=opPurple] (a\i) at (0,1.15-1.15*\i) {$\i$};
\foreach \i in {0,1}{
 \node[v=opRed] (x\i) at (-2.45,.78-1.56*\i) {$\i$};
 \node[v=opGreen] (y\i) at (2.45,.78-1.56*\i) {$\i$};}
\foreach \i/\j/\k in {0/0/0,1/0/1,2/1/1}{
 \draw[mid=opBlueLink] (a\i)--(x\j);
 \draw[mid=opBlueLink] (a\i)--(y\k);}
\node at (-1.25,1.53) {$f$};\node at (1.25,1.53) {$g$};
\draw[arr=opGray] (3.4,0)--node[above]{$f^{-1}g$}(4.9,0);
\foreach \i in {0,1}{
 \node[v=opRed] (l\i) at (5.8,.78-1.56*\i) {$\i$};
 \node[v=opGreen] (r\i) at (8.25,.78-1.56*\i) {$\i$};}
\draw[opBlueLink,thick] (r0)--(l0)--(r1)--(l1);
\draw[opRedTitle,dashed,thick] (l1)--(r0);
\end{tikzpicture}
\caption{Without sibling maps two monotone projections give a
nonrectangular word even though both preserve the median.
The missing pair is $(1,0)$.}\label{fig:median}
\end{figure}

\paragraph{Dropping the symmetry.}
Let $f,g\colon\{0,1,2\}\to\bits$ be given in order by
$(0,0,1)$ and $(0,1,1)$, respectively. Take only these maps and
the pins. Both maps are monotone, so they commute with the median
of three arguments. On each sort the operation
$e(a,b,c,d)=\operatorname{median}(b,c,d)$ satisfies all the
$3$-edge identities. Yet $f^{-1}g$ gives
$\{(0,0),(0,1),(1,1)\}$, as in \cref{fig:median}. Thus even with
fibers of size at most two, the existence of an edge operation alone
does not force rectangularity when sibling maps are omitted.

The extension in \cref{prop:transitive} concerns rectangularity only.
For instance, a forward step through a triple fiber may merge three
disjoint sets at once. The next section uses the bound of two to
make the last such merger binary.

\section{Decomposing the sorts}\label{sec:cuts}

We now turn to \cref{thm:recognition}. Call a template \emph{positive}
if it admits a $3$-edge polymorphism. The algorithm has a forward
and a reverse pass. In the forward pass we treat positivity as a
hypothesis and deduce necessary conditions. If a condition fails, we
reject. Otherwise we split the sorts until every sort is a singleton.
We record enough information to undo each split in the reverse pass.

There are two reasons to split a sort. First, some states may never be
reachable from the same starting state by the same word. These states
can be separated without losing any information about positivity.
Second, among the remaining states we find a binary distinction that
every polymorphism must respect. Such a distinction can force further
splits elsewhere. The main work is to control their number and to
ensure that after splitting, the maps are still onto their new target
sorts.

\subsection{The preliminary partition}

For a partition of each sort we regard its blocks as new sorts.
For a unary predicate retain its intersections with the blocks. For
each map retain its nonempty restrictions to ordered pairs of blocks,
called \emph{slices}. For arbitrary partitions a slice might be a
partial function. We show that the preliminary partition avoids this
difficulty.

\begin{lemma}\label{lem:pre}
Let $N$ be the sum of the sizes of the sorts. In polynomial time one
can partition the sorts so that the following hold.
\begin{enumerate}
\item Every map induces a bijection on the corresponding sets of blocks.
Each source block is the full inverse image of its target block.
\item The resulting functional template is positive exactly when the
original is. Given a witness on the blocks, one can construct a
witness on the original sorts in polynomial time.
\item For every new sort $D$ one obtains a return word of length at
most $2N^4$ whose relation is $D\times D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the synchronized square, whose vertices are ordered pairs from
a common sort. For every $f\colon A\to B$ join $(a,a')$ to
$(f(a),f(a'))$. Mark every vertex reachable from any diagonal vertex
in this undirected graph. Thus the two coordinates follow the same
word, making possibly different backward choices.

\paragraph{One word for all marked pairs.}
For each marked pair $(x,y)$ of sort $A$, choose a shortest path from
a diagonal $(z,z)$ and let $W$ be its word. Both $x$ and $y$ are in
$W(z)$. Thus $W^{-1}W$ takes $x$ to $y$. This return word is reflexive
on the entire sort $A$ because all steps are total in both directions.

Concatenate one such return word per marked pair in $A$, obtaining
$L_A$. Every pair is reached in its own segment by staying at its
endpoints during the other segments. Conversely, if a reflexive
word takes $x$ to $y$, it takes $(x,x)$ to $(x,y)$ in the square.
Hence $L_A$ realizes exactly the marked pairs. This also applies to
$L_AL_A$, proving transitivity. Symmetry follows by exchanging tracks
and all diagonal pairs were marked. We have an equivalence $\theta_A$.
There are at most $N^2$ pairs and each shortest path has length
less than $N^2$.

\paragraph{Transporting blocks.}
For every map $f\colon A\to B$ the square contains an edge giving
\[
 x\mathrel{\theta_A}y
   \quad\Longleftrightarrow\quad
 f(x)\mathrel{\theta_B}f(y).
\]
Since $f$ is onto, it induces a bijection on blocks. Siblings remain
together, so the restricted sibling maps act as required. Starting
in a given block, the sequence of blocks along $L_A$ is now determined
even at inverse steps. Reading the corresponding slices gives the
desired full return word on that block.

\paragraph{Recovering an operation.}
A block is pp-definable with a pin by fixing one endpoint of $L_A$.
Consequently any $3$-edge polymorphism restricts to the blocks.
Conversely use the supplied operations on tuples contained in a block.
On a tuple meeting several blocks, inspect only its four block labels.
For the following patterns with $X\ne Y$ choose the indicated entry
of the original tuple.
\[
\begin{array}{c|ccc}
\text{block labels}&(Y,Y,X,X)&(Y,X,Y,X)&(X,X,X,Y)\\ \hline
\text{entry}&3&2&1
\end{array}
\]
On every other mixed tuple choose entry one. Maps preserve and
reflect equality of block labels, so the selector commutes with them.
It preserves each unary predicate because it returns an input. On
the three identity patterns it returns the required value.
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\name/\top in {0/a/{$A$},3/b/{$B$},6/c/{$A$}}{
 \node at (\x,2.38) {\top};
 \foreach \i/\col in {0/opRed,1/opGreen}{
  \ifnum\x=3
   \node[v=\col] (\name\i) at (\x,1.05-2.1*\i) {$\i$};
  \else
   \draw[fill=\col BG!36,draw=\col] (\x,1.05-2.1*\i) ellipse (.58 and .94);
   \foreach \j in {0,1}\node[v=\col] (\name\i\j) at (\x,1.49-2.1*\i-.88*\j) {$\i\j$};
  \fi}}
\foreach \i in {0,1}\foreach \j in {0,1}{
 \draw[mid=opGray] (a\i\j)--(b\i);
 \draw[mid=opGray] (c\i\j)--(b\i);}
\node at (1.5,2.38) {$f$};\node at (4.5,2.38) {$f^{-1}$};
\begin{scope}[shift={(8.3,1.2)}]
\foreach \i in {0,...,3}\foreach \j in {0,...,3}{
 \pgfmathtruncatemacro{\same}{int(\i/2)==int(\j/2)}
 \ifnum\same=1\ifnum\i<2\def\co{opRedBG}\else\def\co{opGreenBG}\fi\else\def\co{white}\fi
 \draw[opGray,fill=\co] (.72*\i,.72-.72*\j) rectangle ++(.72,-.72);}
\foreach \a [count=\i from 0] in {00,01,10,11}{
 \node at (-.43,.36-.72*\i) {$\a$};\node at (.36+.72*\i,1.14) {$\a$};}
\end{scope}
\end{tikzpicture}
\caption{For the map $f(ij)=i$ and its sibling exchange, the return
word $ff^{-1}$ realizes both blocks at once. The matrix shows all
marked pairs. The two copies of $A$ on the left are the start and
end of the same walk.}\label{fig:pre}
\end{figure}

\subsection{Detecting a binary cut}

If the preliminary partition leaves only singleton sorts, the forward
pass is complete. Otherwise choose any nonsingleton sort $D$
and its full return word $L$. For each prefix $P$ of $L$ compute its
relation from $D$ by successive Boolean matrix products. Reject if
two rows intersect without being identical. This is sound by
\cref{thm:rect}. Otherwise distinct rows have disjoint supports.

\begin{lemma}\label{lem:cut}
Immediately before the first prefix with only one distinct row,
there are exactly two distinct rows. Grouping the starting states
according to which of these rows they have gives a pp-definable
equivalence with two blocks on $D$.
\end{lemma}
\begin{proof}
The empty prefix has $|D|$ rows with different supports and $L$ has
only one. At a backward step, inverse images of nonempty disjoint sets
are nonempty and disjoint. At a forward step, if $r$ disjoint nonempty
sets have the same image, each member of this image has at least $r$
preimages. Hence $r\le2$. At the first merger into one row there
must have been exactly two rows before the step. For that preceding
prefix $P$, equality of rows is equivalent to
\[
 E(x,y)\iff \exists z,\quad P(x,z)\land P(y,z),
\]
since nonempty intersecting rows coincide.
\end{proof}

\subsection{How many binary distinctions can coexist?}

An \emph{observation} on $A$ is a nonconstant column
$c\colon A\to\bits$ whose kernel
$E_c(x,y)\iff c(x)=c(y)$ is pp-definable with pins in the template
at the start of this round. We store a column and its complement
only once since they give the same cut. We never need to compute
all observations. Starting with \cref{lem:cut}, we generate just
those needed to keep the maps well behaved.

\begin{lemma}\label{lem:bound}
In a positive template after the preliminary partition, the following
hold.
\begin{enumerate}
\item At most $|A|-1$ distinct observation kernels exist on $A$.
\item For every map $f\colon A\to B$, an observation on $A$ is
constant on each fiber, or it takes both values on every fiber.
In the latter case $f$ is uniformly two-to-one.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a $3$-edge polymorphism $e$. Since $E_c$ is preserved, the value
of $c(e(x_1,x_2,x_3,x_4))$ depends only on the four bits $c(x_i)$.
This defines a Boolean $3$-edge operation for each observation.

By \cref{cor:full} we can choose a full-support invariant law on $A$.
Let $X$ have this law. For two observations $c,d$, the pair
$(c(X),d(X))$ has invariant joint distribution under the two induced
operations. A disconnected bipartite graph on two plus two vertices
with no isolates is a matching. This would give $c=d$ or $c=1-d$.
For different kernels the graph is therefore connected, and
\cref{lem:independence} gives independence. Thus the functions
$c-\E[c(X)]$ for distinct kernels are nonzero and pairwise orthogonal
in the $(|A|-1)$-dimensional space of centered functions.

For the second assertion, take $U$ with a full-support invariant law
on $B$. Given $U$, draw $X,Y$ independently and uniformly in
$f^{-1}(U)$. The pair $(X,Y)$ is invariant. Indeed, condition on four
independent values of $U$. The two sets of lifts use independent
randomness. By \cref{lem:lifts} each output is uniform on the fiber
of the combined value. Their product law depends only on this value,
which has the original distribution of $U$.

If a fiber contains both colors, the support of $(c(X),c(Y))$ is the
whole Boolean square. Its distribution is invariant, so again the two
bits are independent. Write $\lambda(u)$ for the fraction of ones in
$f^{-1}(u)$. Conditional independence gives
\[
  \E[c(X)c(Y)]=\E[\lambda(U)^2],\qquad
  \E[c(X)]=\E[c(Y)]=\E[\lambda(U)].
\]
Independence without conditioning now gives $\Var(\lambda(U))=0$.
Every fiber has the same fraction of ones, which is one half in
the two-colored fiber. This proves the claim.
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p/\title in {0/Descends,1/Separates siblings,2/Impossible}{
 \begin{scope}[xshift={5cm*\p}]
 \foreach \i in {0,1}{
  \node[v=opGreen] (b\i) at (2.1,1-2*\i) {$\i$};
  \foreach \j in {0,1}{
   \pgfmathtruncatemacro{\bit}{\p==0 ? \i : (\p==1 ? \j : \i*\j)}
   \ifnum\bit=0\def\co{opPurple}\else\def\co{opOrange}\fi
   \node[v=\co] (a\i\j) at (0,1.41-2*\i-.82*\j) {$\bit$};
   \draw[mid=opBlueLink] (a\i\j)--(b\i);}}
 \node at (1,-2.16) {\title};
 \end{scope}}
\end{tikzpicture}
\caption{An observation on the source of a map. The right panel
would give conditional probabilities $0$ and $1/2$ of observing a one.
This contradicts \cref{lem:bound} on a positive template after the
preliminary partition.}\label{fig:cut}
\end{figure}

\subsection{Closing the cuts under all maps}

Maintain a list of columns on each sort, initially just the column
from \cref{lem:cut} on $D$. Omit constants and duplicates up to
complementation. Apply the following rules until nothing changes.

\paragraph{Pullback.}
For $f\colon A\to B$ and a column $d$ on $B$, add $d\circ f$ on $A$.
For a bijection transport columns in both directions.

\paragraph{Descent.}
For a column $c$ on $A$, inspect the fibers of $f$. Reject if some
are monochromatic and some are two-colored. If all are monochromatic,
add the column on $B$ whose value at $b$ is the common bit on
$f^{-1}(b)$. These are the possibilities in \cref{fig:cut}.

\paragraph{Differences.}
If $c,d$ both separate the two elements of every fiber, add
$h\colon B\to\bits$ given by
\[
 h(f(x))=c(x)\oplus d(x),
\]
where $\oplus$ is addition modulo two. Changing $x$ to its sibling
flips both bits and leaves their difference unchanged.

All three rules give observations whenever the new column is
nonconstant. For pullback, substitute the map graphs in the kernel.
For descent, choose a preimage on each side and test the old kernel.
For differences, use
\[
 E_h(a,b)\iff
 \exists x,y,\quad f(x)=a\land f(y)=b\land E_c(x,y)\land E_d(x,y).
\]
Indeed, we may choose lifts with equal $c$-bits. Then the $d$-bits
agree exactly when the differences agree. All these definitions refer
to the template before any cut of the round has been made.

\paragraph{Why take differences?}
Let $A=\bits^2$ and $f(ij)=i$. The columns $c(ij)=j$ and
$d(ij)=i\oplus j$ each separate siblings. If we partition $A$ by
both, then all four states are separated. Yet neither column descends
on its own. Their difference distinguishes the two elements of the
target, which is necessary for the four resulting maps to be onto.
\Cref{fig:xor} shows this example.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\lab in {0/{$ij$},1.7/{$c$},3/{$d$},4.6/{$c\oplus d$}} \node at (\x,2.27) {\lab};
\foreach \i/\j/\k [count=\r from 0] in {0/0/0,0/1/1,1/0/1,1/1/0}{
 \node[v=opRed] (a\r) at (0,1.35-.9*\r) {$\i\j$};
 \foreach \x/\val in {1.7/\j,3/\k,4.6/\i}{
 \ifnum\val=0\def\co{opPurple}\else\def\co{opOrange}\fi
 \node[v=\co] (d\r) at (\x,1.35-.9*\r) {$\val$};}}
\foreach \i in {0,1}\node[v=opGreen] (b\i) at (7.4,.9-1.8*\i) {$\i$};
\foreach \i/\j in {0/0,1/0,2/1,3/1}\draw[mid=opBlueLink] (d\i)--(b\j);
\node at (7.4,2.27) {$f(ij)$};
\end{tikzpicture}
\caption{The difference of two observations separating siblings
descends to the target. Each row on the left describes one state.
The blue arrows display the map $f$.}\label{fig:xor}
\end{figure}

Reject if the number of columns on any sort $A$ exceeds $|A|-1$.
Both rejection rules are justified by \cref{lem:bound}. There are
at most $N$ insertions before completion or rejection. Testing the
rules by scanning all maps and all pairs of stored columns after
each insertion takes polynomial time. We store only bit tables, so
the size of an expanded pp-definition is irrelevant.

\begin{lemma}\label{lem:saturated}
Partition each sort by equality of its entire vector of stored bits
after closure. Every nonempty map slice is a surjection between its
two cells. The resulting template is functional, and a $3$-edge
polymorphism of the old template restricts to one on the new template.
\end{lemma}
\begin{proof}
By pullback each source cell maps into one target cell. Fix $f$ and
a target cell $L$. If all source columns are constant on the fibers
of $f$, they descend. Hence $f^{-1}(L)$ is a single cell, and all
fibers and sibling exchanges over $L$ are retained.

Otherwise choose one column $c$ separating siblings everywhere.
Every other separating column equals $c$ plus a difference constant
over $L$. The remaining columns descend individually. Thus exactly
two cells lie over $L$, distinguished by $c$, and each maps
bijectively onto $L$. These bijective slices need no new sibling map.
We retain the two restrictions of the original sibling involution
as bijections exchanging the cells.
Bijections, including the sibling maps themselves, always restrict
to bijections by transport in both directions. Unary predicates are
simply intersected with the cells.

Each kernel is preserved by the old operation. Its induced operation
on bits is idempotent, so each bit class is closed. Their intersections
are closed as well. Applying the old operation within a cell therefore
preserves each relation slice.
\end{proof}

We repeat the preliminary partition and the closure procedure on
the new template. Each successful binary round increases the number
of sorts, whose sum of sizes remains $N$. After at most $N-1$ such
rounds we reach singletons or reject. The converse implication in
\cref{lem:saturated} was deliberately left open. An operation on
the cells need not tell us what to do on mixed tuples. We resolve
this issue by a sequence of searches.

\subsection{A complete forward pass}\label{sec:example-forward}

We return to the two smaller sorts of \cref{prop:walk-counterexample},
omitting $D$ and all maps involving it. We follow this template from
its map tables to singleton sorts and,
in \cref{sec:example-back}, all the way back. Take $A=\bits^2$ and
$B=\bits$. Write $ij$ for the ordered pair $(i,j)$. Use the maps
\[
 f(ij)=i,\qquad g(ij)=j,\qquad h(ij)=i\oplus j.
\]
Their sibling involutions flip the second bit, the first bit and both
bits, respectively. All three maps have the same target sort. Thus a
partition of $B$ affects them simultaneously.

\paragraph{The preliminary partition.}
The word $ff^{-1}gg^{-1}$ realizes $A\times A$. Starting from $ij$,
one can first choose the second bit arbitrarily and then the first.
Similarly $f^{-1}g$ realizes $B\times B$. These reflexive words
show that every pair is marked, so this pass leaves both sorts intact.
We can use these short full return words in place of the longer
concatenations of \cref{lem:pre}.

\paragraph{The first observation.}
Follow the prefixes of the first word. Each entry in the table gives the set of states reachable from the indicated starting state.
\[
\begin{array}{c|c|c|c|c}
\text{start}&f&ff^{-1}&ff^{-1}g&ff^{-1}gg^{-1}\\\hline
00&\{0\}&\{00,01\}&B&A\\
01&\{0\}&\{00,01\}&B&A\\
10&\{1\}&\{10,11\}&B&A\\
11&\{1\}&\{10,11\}&B&A
\end{array}
\]
Just before $g$ merges the last two distinct supports,
states agree precisely when they have the same first bit. Hence the
first observation is $c(ij)=i$.

\paragraph{Closure.}
The column $c$ descends along $f$ to the identity column on $B$.
Pulling this column back along $g$ and $h$ gives the columns
$j$ and $i\oplus j$ on $A$. All three are needed in the closure
list even though any two distinguish every pair of states. For
each projection its own column descends and the other two separate
siblings. Their difference descends to the same identity column
on $B$. Each sibling exchange preserves or complements each column.
There are therefore no more insertions. Both bounds in
\cref{lem:bound} are attained, with three kernels on $A$ and one
on $B$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p in {0,...,4}{
 \begin{scope}[xshift={3.02cm*\p}]
 \node[opGray] at (0,2.52) {$\Delta_{\p}$};
 \ifnum\p<2
  \draw[opRed,fill=opRedBG!42,rounded corners=5mm] (-1.12,-.1) rectangle (1.12,2.08);
 \else
  \ifnum\p<3
   \draw[opRed,fill=opRedBG!42,rounded corners=5mm] (-1.12,1.04) rectangle (1.12,2.08);
  \fi
  \ifnum\p<4
   \draw[opRed,fill=opRedBG!42,rounded corners=5mm] (-1.12,-.1) rectangle (1.12,.94);
  \fi
 \fi
 \ifnum\p=0
  \draw[opGreen,fill=opGreenBG!42,rounded corners=5mm] (-1.12,-1.49) rectangle (1.12,-.45);
 \fi
 \foreach \i in {0,1}{
  \foreach \j in {0,1}\node[v=opRed] at (-.54+1.08*\j,1.56-1.14*\i) {$\i\j$};
  \node[v=opGreen] at (-.54+1.08*\i,-.97) {$\i$};}
 \ifnum\p<4
  \draw[arr=opGray] (1.22,.99)--(1.8,.99);
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{Four elementary cuts, read from left to right. An outline
groups the states of one sort. Each ungrouped state forms a singleton
sort. In the reverse pass we first reconstruct the two rows of the
square, then the square, then the green sort.}\label{fig:sequence}
\end{figure}

\paragraph{Recording the cuts.}
The order in which the observations were discovered need not dictate
the order of elementary cuts. We first separate the two states of $B$.
Next separate the rows $A_0=\{00,01\}$ and $A_1=\{10,11\}$ of $A$
by the first bit. Finally split $A_0$ and then $A_1$ by the second
bit. The parity column makes no further split. We denote the five
stages by $\Delta_0,\dots,\Delta_4$ as in \cref{fig:sequence}.

Already in $\Delta_1$ the original graph of $f$ has become two
relations, $\{(00,0),(01,0)\}$ and $\{(10,1),(11,1)\}$. The first
is undefined on $10,11$ although these states still belong to $A$.
This illustrates why the reverse algorithm must handle partial
slices even for an input consisting entirely of total maps.

\section{Reconstructing a polymorphism}\label{sec:recognition}

On singleton sorts there is just one possible operation. We now undo
the partitions of \cref{sec:cuts}. A preliminary partition is easy
to undo by the coordinate selector of \cref{lem:pre}. For a partition
given by observations we undo one binary cut at a time.

Suppose we want to merge two cells back into one sort. How can we
choose the output of the operation on a tuple meeting both cells?
We first guess \emph{which cell} contains the output. There are only
constantly many guesses for the entire table if we use the observation
that created the cut. For each guess the remaining problem is a CSP
over the finer template, for which we already have an operation.
This operation lets us solve the search problem. The solution may
change even the entries on tuples contained in a single cell.

\subsection{Uniform search with a supplied operation}\label{sec:uniform}

The search problems in successive stages use different templates.
A polynomial bound for each fixed template alone would not justify
the running time. We record explicitly how to apply the few-subpowers
algorithm when the table of the operation is part of the input.

\begin{lemma}\label{lem:uniform}
Given a finite multisorted relational template with unary and binary
relations, a $3$-edge polymorphism by its tables and a CSP instance,
one can find a solution or decide that none exists in time polynomial
in the combined input size. Pins are allowed.
\end{lemma}
\begin{proof}
Pass to the disjoint union with sort predicates as in \cref{sec:hard}.
If the total size is $n$, filling the entire operation table takes
$O(n^4)$ entries. The extension is idempotent and hence preserves pins.

If a binary constraint repeats a variable, replace it by the unary
constraint consisting of the diagonal entries of the relation. This
predicate is preserved since both coordinates use the same operation.

We use the algorithm of Idziak et al.~\cite[Section~4, Corollary~4.3]{few}.
For fixed edge dimension $k$ its bound is polynomial in the
domain size, number of constraints, number of variables and maximum
size of a constraint table. Here $k=3$. For uniformity we explain how
to obtain its auxiliary term operations without expanding long terms.

Following the identities in~\cite[Lemma~2.13]{edge}, put $m=2n!$ and
define unary maps
\[
 R_{b,c}(a)=e(b,a,b,c),\qquad Q_b=R_{b,b}.
\]
Superscripts on these maps denote iteration. Set
\[
 \begin{aligned}
 s(x,y,z)&=R_{y,z}^{m}(x),\\
 d(x,y)&=Q_x^{m}(y),\\
 p(x,y,z)&=e\bigl(y,Q_y^{m-1}(z),x,x\bigr).
 \end{aligned}
\]
Every unary map on $n$ states has tails shorter than $n$ and cycle
lengths dividing $n!$. Its $m$th power retracts onto its cyclic points.
The identities of $e$ give
\[
 \begin{aligned}
 s(x,y,x)&=s(x,x,y)=x, &s(y,x,x)&=d(x,y),\\
 p(x,y,y)&=x, &p(x,x,y)&=d(x,y),\\
 d(x,d(x,y))&=d(x,y).
 \end{aligned}
\]
For example, the second argument of $p(x,x,y)$ is iterated once
more by the outer $e$, giving $Q_x^m(y)$. The same exponent is
used for all parameter values, so these are term operations and
preserve every input relation. The integer $m$ has $O(n\log(n+1))$
bits. Repeated squaring of each unary table takes $O(n\log m)$ table
operations, for $O(n^2)$ choices of parameters. This supplies all
auxiliary tables within the required bound.

Finally, after a positive decision, try the possible values of one
variable with a singleton constraint and keep a value admitting a
solution. Repeating for the remaining variables uses at most $n$
decision calls per variable.
\end{proof}

\subsection{Reversing one cut}

For each completed round, retain the observations on the sorts as
they were immediately after the preliminary partition. Process them
one by one. For each column split every current cell on which it is
nonconstant into its zero and one parts, one cell at a time.
The resulting sequence of \emph{elementary cuts} gives exactly the
same partition as all columns at once.

At every intermediate step we retain each nonempty slice of each old
relation, with its relation name and coordinate cells. A missing slice
denotes an empty relation. A map slice may be partial during these
steps. This explains the relational formulation of \cref{lem:uniform}.
We use the structural arguments of \cref{sec:cuts} only at completed
partitions.

Let $\Delta$ be the template just before one elementary cut of a
sort $D$ into $D_0,D_1$. Write $\Delta'$ for the finer template and
$c(x)=i$ for $x\in D_i$. Suppose we have a $3$-edge polymorphism of
$\Delta'$. We seek one on $\Delta$ that induces an operation $b$ on
the two cells, so that
\[
 c\bigl(e_D(x_1,x_2,x_3,x_4)\bigr)
   =b\bigl(c(x_1),c(x_2),c(x_3),c(x_4)\bigr).
\]
There are sixteen possible input strings for $b$. The identities
prescribe two constant strings and six further strings. The eight
remaining outputs are free, giving $2^8=256$ candidates.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\draw[opGray,fill=opGrayBG!24] (0,0) ellipse (1.45 and 1.48);
\foreach \i/\j/\col/\name in {-.65/.5/opPurple/a,.65/.5/opPurple/h,-.65/-.5/opOrange/c,.65/-.5/opOrange/d}
 \node[v=\col] at (\i,\j) {$\name$};
\node at (0,1.9) {$D$};
\draw[arr=opGray] (1.75,0)--node[above]{Cut}(3.2,0);
\foreach \i/\col/\u/\w/\bit in {.85/opPurple/a/h/0,-.85/opOrange/c/d/1}{
 \draw[\col,fill=\col BG!32] (4.9,\i) ellipse (1.37 and .66);
 \node[v=\col] at (4.3,\i) {$\u$};\node[v=\col] at (5.5,\i) {$\w$};
 \node[\col] at (6.72,\i) {$D_{\bit}$};}
\node[anchor=west] at (7.5,1.13) {Input $(a,c,d,h)$};
\node[anchor=west] at (7.5,.38) {Bits $(0,1,1,0)$};
\node[anchor=west] at (7.5,-.38) {Guess $b(0,1,1,0)=1$};
\node[anchor=west,opOrange] at (7.5,-1.13) {Output in $\{c,d\}$};
\end{tikzpicture}
\caption{Reversing a cut. Guessing a Boolean table fixes a sort for
each unknown entry. The finer CSP selects the actual value in that
sort.}\label{fig:reverse}
\end{figure}

\begin{lemma}\label{lem:trial}
For a fixed Boolean candidate $b$, a single CSP instance over
$\Delta'$ with pins finds a $3$-edge polymorphism of $\Delta$
inducing $b$, if one exists.
\end{lemma}
\begin{proof}
Introduce a variable $X_{A,t}$ for every sort $A$ of $\Delta$ and
every tuple $t\in A^4$. Its value is to be $e_A(t)$. For $A\ne D$
its sort stays $A$. For $A=D$ give it sort
$D_{b(c(t_1),c(t_2),c(t_3),c(t_4))}$. \Cref{fig:reverse} illustrates
one such entry.

Pin the variables on the three identity patterns to their prescribed
outputs. A conflict with the prescribed sort rejects the candidate.
For each binary relation $R\subseteq A\times B$ of $\Delta$ and
every ordered choice of four rows
$(a_1,b_1),\ldots,(a_4,b_4)$ of $R$, put the constraint
\[
 \bigl(X_{A,(a_1,a_2,a_3,a_4)},X_{B,(b_1,b_2,b_3,b_4)}\bigr)
 \in R\cap(A'\times B'),
\]
where $A',B'$ are the chosen sorts of the two variables. This slice
is a relation of $\Delta'$ unless empty, in which case reject.
Use the analogous one-column constraint for every four entries of a
unary relation.

The pins enforce the identities, the sorts enforce the Boolean table,
and the remaining constraints are exactly the preservation conditions.
Hence solutions are precisely the desired operation tables.
\end{proof}

\paragraph{Example.}
Suppose $f$ identifies $a,h$ with one state $u$ and $c,d$ with
another state $v$ in \cref{fig:reverse}. If the cut is on this source
sort alone, the chosen bit forces the variable for $(u,v,v,u)$ to
take value $v$. An incompatible choice at another entry sharing this
same image tuple is detected by the two constraints using that
variable. This is why the entries must be chosen jointly.

\paragraph{Why no backtracking is needed.}
A successful trial supplies an operation on the coarser template.
At the next merge we use this operation only to \emph{solve} the
trial instances. We never require the new table to extend the old one.
Thus even a table that cannot be extended lets us find a different
one whenever a suitable operation exists on the coarser template.
We illustrate this point in the last merge of the following example.

\subsection{A complete reverse pass}\label{sec:example-back}

Return to the example in \cref{fig:sequence}. We will deliberately
choose a valid operation at an intermediate stage that cannot remain
unchanged through the last merge. This is the reason for solving a
fresh instance in \cref{lem:trial}.

\paragraph{Reconstructing the rows.}
Start with the singleton operations in $\Delta_4$. On merging the
two states of $A_1$ and then the two states of $A_0$, use the
Boolean table
\[
  m(a,b,c,d)=\operatorname{maj}(b,c,d)
\]
on the second bits, keeping the first bit fixed within each row.
The two constant target sorts are still separate. The restrictions of
$f,g,h$ to any row and any one target bit have domain either a
singleton, the full row or the empty set. All are preserved.
The sibling maps transport rows by keeping or complementing the second
bit, and majority commutes with complementation. This also verifies
the first merge alone, when the other row still consists of singletons
and maps between the two rows have only singleton slices there.

\paragraph{Reconstructing the square.}
For the merge from $\Delta_2$ to $\Delta_1$ use $m$ on the first
bits as well. This gives coordinatewise majority of the last three
arguments on $A$. Each slice to a singleton of $B$ asks that the
input remain in a particular fiber. Every such fiber consists of two
states. Among the last three inputs from that fiber some state occurs
twice, and coordinatewise majority returns that state. All three
sibling involutions commute with this operation. Hence the merge
succeeds.

\paragraph{Why the old square table fails.}
After merging $B$, the maps $f,g$ force any operation on $A$ to
act on the two bit coordinates by the same Boolean table $b$ used
on $B$. For $h$ to commute as well, we need
\[
 b(u\oplus v)=b(u)\oplus b(v),\qquad u,v\in\bits^4,
\]
where $u$ lists the first bits of the four inputs and $v$ lists
their second bits. The majority table fails this test. For instance,
choose $u=0100$ and $v=0010$. The two outputs of $m$ are zero,
whereas $m(0110)=1$. \Cref{fig:trial} displays the resulting conflict.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p/\lab/\out/\res in {0/{$m$}/00/1,1/{$b$}/11/0}{
 \begin{scope}[xshift={7.6cm*\p}]
 \foreach \j/\a/\y in {0/00/0,1/10/1,2/01/1,3/00/0}{
  \node[v=opRed] (x\j) at (1.05*\j,1.8) {$\a$};
  \node[v=opGreen] (y\j) at (1.05*\j,0) {$\y$};
  \draw[mid=opBlueLink] (x\j)--(y\j);}
 \node[v=opRed] (z) at (5.3,1.8) {$\out$};
 \node[v=opGreen] (w) at (5.3,0) {$\res$};
 \foreach \i in {0,1.8}\draw[arr=opGray] (3.68,\i)--node[above]{\lab}(4.78,\i);
 \ifnum\p=0
  \draw[opRedTitle,thick,dashed] (z)--(w);
  \node[fill=white,inner sep=1pt,text=opRedTitle] at (5.3,.9) {$\times$};
 \else
  \draw[mid=opBlueLink] (z)--(w);
 \fi
 \node[opBlue] at (-.53,.9) {$h$};
 \node at (2.65,-.79) {\ifnum\p=0 Majority fails\else Parity commutes with $h$\fi};
 \end{scope}}
\end{tikzpicture}
\caption{The last merge in \cref{fig:sequence}. Each red input
is a pair of bits and the green state below is its parity. On the
left $h(00)=0$ differs from the computed bit $1$. On the right
$h(11)=0$ agrees with the computed bit.}\label{fig:trial}
\end{figure}

\paragraph{The successful trial.}
Additivity makes $b$ linear over $\Z_2$. If its four coefficients
are $\lambda_i$, the three edge identities and idempotence give
\[
 \lambda_1+\lambda_2=\lambda_1+\lambda_3=\lambda_4=0,\qquad
 \lambda_1+\lambda_2+\lambda_3+\lambda_4=1.
\]
The only possibility is
$b(a_1,a_2,a_3,a_4)=a_1\oplus a_2\oplus a_3$.
It commutes with complementation, so applying it coordinatewise
on $A$ preserves all sibling exchanges. The three maps are linear
and therefore commute with it. This completes the reconstruction.

In this example we solved the last instance by hand. The algorithm
only needs to try the $256$ Boolean candidates. The CSP for the
successful candidate assigns new entries even within a formerly
separate row. For instance the output on $(00,00,01,00)$ changes
from $00$ to $01$. Fixing the earlier answers would incorrectly
reject this positive template.

\subsection{Correctness and running time}

We summarize both passes in \cref{fig:recognition-algorithm}. Each
forward step replaces the current template by its slices. We compute
the entire list of observations for a round before making its first
elementary cut, so all kernels in the list refer to the same template.

\begin{figure}[!tb]
\small
\hrule
\medskip
\noindent\textbf{Constructing a $3$-edge polymorphism of $\F$}
\begin{algorithmic}[1]
\State $\Delta\gets\F$, with an empty stack of partition steps
\Statex \textcolor{opTeal}{\textbf{Forward pass}}
\While{some sort of $\Delta$ has at least two elements}
  \State Apply \cref{lem:pre} to $\Delta$ and record any nontrivial partition on the stack
  \If{all sorts are singletons} \textbf{break} \EndIf
  \State Choose a nonsingleton sort $D$ with full return word $L$
  \State Compute the prefix relations of $L$, rejecting any nonrectangular prefix
  \State Initialize the list of observations with the binary cut of \cref{lem:cut} on $D$
  \State Close the lists under pullback, descent and differences in $\Delta$
  \Statex \hspace{\algorithmicindent}\quad Reject during closure if a column splits only some fibers of a map
  \Statex \hspace{\algorithmicindent}\quad or a sort $A$ acquires more than $|A|-1$ distinct kernels
  \For{each recorded column of this round}
    \For{each current cell on which the column is nonconstant}
      \State Split the cell by the column, pushing the elementary cut onto the stack
    \EndFor
  \EndFor
\EndWhile
\Statex \textcolor{opTeal}{\textbf{Reverse pass}}
\State $e\gets$ the unique operation on the singleton sorts
\While{the stack is nonempty}
  \State Pop a step with coarser template $\Delta$ and finer template $\Delta'$
  \If{the step is a preliminary partition}
    \State Extend $e$ to $\Delta$ by the selector of \cref{lem:pre}
  \Else
    \For{each of the $256$ Boolean candidates $b$}
      \State Build the trial of \cref{lem:trial} over $\Delta'$, skipping $b$ on a pin conflict or empty slice
      \State Solve the trial using $e$ by \cref{lem:uniform}
      \If{a solution exists} replace $e$ by the resulting table on $\Delta$ and \textbf{break} \EndIf
    \EndFor
    \If{all candidates failed} \textbf{reject} \EndIf
  \EndIf
\EndWhile
\State Verify $e$ on $\F$ and return it if valid, otherwise reject
\end{algorithmic}
\medskip
\hrule
\caption{The two passes of the recognition algorithm. Each stack entry
records the templates before and after the step and the partition used.
Rejection means that $\F$ has no $3$-edge polymorphism.}
\label{fig:recognition-algorithm}
\end{figure}

\begin{proof}[Proof of \cref{thm:recognition}]
Run the forward pass of \cref{sec:cuts}. At the singleton partition
start with the unique possible operations. Process the recorded steps
backwards. Undo a preliminary partition by \cref{lem:pre}. For an
elementary cut try the Boolean candidates using
\cref{lem:trial,lem:uniform}. Keep the first successful table.
If every candidate fails, reject. At the end verify all identities and
all preservation requirements directly on the original tables.
This proves soundness.

\paragraph{Completeness.}
Suppose the input is positive. Each preliminary partition and each
completed round preserves positivity by restriction. At the start of
any one closure procedure, fix a witness $e$ for that stage, without
requiring that the algorithm know it. Every recorded observation
kernel of this round is pp-definable with pins \emph{at that stage}.
Thus this same $e$ preserves all of them simultaneously. Idempotence
makes each cell closed, even after just some of the elementary cuts.
The restrictions of $e$ therefore witness positivity at every
intermediate partition and induce a Boolean table on each next cut.

Thus on reversing each cut at least one candidate instance is
satisfiable. Since the previous operation serves only to solve these
instances, any successful trial suffices.

\paragraph{Polynomial bound.}
Write $N$ for the total number of states. At most $N-1$ nontrivial
increases of the sort count can occur. The square searches,
polynomial-length prefix computations and closure procedures all have
polynomial cost. Each original row occurs in just one current slice
of its relation. We store only nonempty slices, with their original
names, so intermediate relation tables have polynomial size.

There are at most $N-1$ elementary reversals. Each requires at most
$256$ searches with at most $\sum_A|A|^4\le N^4$ variables and
$\sum_R|R|^4$ preservation constraints in addition to the pins.
\Cref{lem:uniform} bounds these searches by a polynomial even as the
template varies. The coordinate selectors and the final verification
also take polynomial time.
\end{proof}

\begin{corollary}[Uniform search]\label{cor:uniform-search}
Given an explicit functional template $\F$ and an instance $I$ of
$\CSP(\F\pin)$, one can determine whether $\F$ admits a $3$-edge
polymorphism and, if so, find a solution of $I$ or certify that none
exists. The running time is polynomial in the combined input size.
\end{corollary}
\begin{proof}
Apply \cref{thm:recognition} to $\F$. If it returns an operation,
that operation also preserves all pins by idempotence. Apply
\cref{lem:uniform} to $I$ with this operation.
\end{proof}

\subsection{Recognizing stronger polymorphism conditions}

Once we have a $3$-edge polymorphism, we can use it to search for
other operations on the same template. An identity is \emph{linear}
if each side is a variable or a single operation applied to variables.
Variables may repeat. We require each identity to hold on every sort.

\begin{corollary}\label{cor:linear-identities}
Fix a finite system $\Sigma$ of linear identities such that every
functional template admitting polymorphisms satisfying $\Sigma$
also admits a $3$-edge polymorphism. Given a functional template
$\F$ by its tables, we can decide in polynomial time whether it
admits polymorphisms satisfying $\Sigma$ and construct them if they
exist. In particular, we can recognize and construct Maltsev
polymorphisms and majority polymorphisms separately.
\end{corollary}
\begin{proof}
Use the indicator construction of Bodirsky and
Wei{\ss}~\cite[Proposition~7]{bodirsky-weiss}. For each operation
symbol $g$ of arity $r$ in $\Sigma$, each sort $A$ and each tuple
$t\in A^r$, introduce a variable $X_{g,A,t}$ of sort $A$ for the
unknown value $g_A(t)$. For every map $f\colon A\to B$ impose
\[
 f(X_{g,A,t})=X_{g,B,f(t)},
\]
where $f$ acts coordinatewise on $t$. For each unary predicate
$U$ on $A$ and each $t\in U^r$, impose $U(X_{g,A,t})$.

Instantiate each identity on every assignment of its variables
in each sort. By linearity, each side is now a known element or
a single table entry. Identify entries required to agree, pin an
entry equated to a known element, and reject if two distinct known
elements must agree. For example, $m(x,y,y)=x$ pins
$X_{m,A,(a,b,b)}$ to $a$ for every $a,b\in A$.

The resulting instance of $\CSP(\F\pin)$ has polynomial size since
$\Sigma$ is fixed. Its solutions are precisely the required tables.
Apply \cref{cor:uniform-search}. If $\F$ has no $3$-edge polymorphism,
the hypothesis on $\Sigma$ rules out a solution. Otherwise the
algorithm solves the instance. The two particular cases follow from
the constructions at the start of \cref{sec:separation}.
\end{proof}

\subsection{Recognizing heap polymorphisms}\label{sec:heap}
What happens if we allow nested operations? A \emph{heap} is a
Maltsev operation $m$ satisfying the additional identity
\[
 m(u,x,m(v,y,w))=m(m(u,x,v),y,w).
\]
Here the output of one unknown table entry selects the input of
another. Thus the rule for equating two specified entries no longer
applies.

Bodirsky and Wei{\ss}~\cite[Lemma~10 and Theorem~13]{bodirsky-weiss}
prove that recognizing a heap polymorphism is $\NP$-complete.
Their hardness construction uses just one sort, no maps and only
two-element unary predicates, so it already lies in our class of
functional templates. Every such template admits a Maltsev
polymorphism. Indeed, take $m(x,y,z)=x$ if $y=z$ and $m(x,y,z)=z$
otherwise. This operation always returns an input and hence preserves
every unary predicate. Even on this tractable family, deciding whether
one can also satisfy the nested identity is $\NP$-complete.

We now show that maps alone suffice for hardness, even under the
restrictions arising from graph covering. Our reduction encodes a
Boolean variable by the choice between the two groups of order four.
The main step is to enforce ordinary addition of Boolean values.
A pair of projections makes addition modulo two easy to express.
To rule out $1+1=0$, we use the fact that every group element
commutes with its square.

\begin{theorem}\label{thm:heap}
Deciding whether a connected $\{1,2\}$-functional template admits a
heap polymorphism is $\NP$-complete even when every sort has at most
$16$ elements, there are no unary predicates, and a Maltsev
polymorphism is supplied as part of the input.
\end{theorem}

\begin{proof}
For membership in $\NP$, guess a ternary table on each sort and
check the two Maltsev identities, the heap identity and commutation
with each map. We reduce from positive one-in-three
satisfiability~\cite{schaefer}, written as a system of integer
equations $a+b+c=1$ over Boolean variables.

\paragraph{From heaps to groups.}
Choose an origin $0$ in each sort. For a heap $m$, the product
$uv=m(u,0,v)$ defines a group with identity $0$, inverse
$u^{-1}=m(0,u,0)$ and $m(u,v,w)=uv^{-1}w$
\cite[Lemma~10]{bodirsky-weiss}. Indeed, associativity follows by
setting $x=y=0$ in the heap identity, and the remaining formulas
follow from that identity and the Maltsev identities. Conversely,
$uv^{-1}w$ is a heap on every group.

Every map in our construction except the required sibling involutions
sends the chosen origin to the chosen origin. It therefore preserves
the heaps exactly when it is a group homomorphism. The origins are
just a choice of coordinates and require no unary predicates.
We include the sibling involution of every two-to-one map throughout.
For a two-to-one homomorphism the kernel has order two, and its
nonidentity element $K$ is central since conjugation preserves the
kernel. The sibling involution is translation by $K$, which preserves
$uv^{-1}w$. Thus it suffices to find group laws making the displayed
maps homomorphisms.

\paragraph{A Boolean variable.}
Use a common sort $\mathbb F_2$ with its unique group law fixing
$0$ as identity. For every variable $a$ take a separate copy
$A_a$ of $\mathbb F_2^2$ with the map $(x,y)\mapsto x$ to this sort.
In bit coordinates all arithmetic is over $\mathbb F_2$. Put
$U=(1,0)$ and $V=(0,1)$. Since $V$ generates the kernel, it is
central, $UV=(1,1)$ and $U^2=V^a$ for a unique bit $a$.
We use this bit as the value of the variable. Writing $(x,y)=U^xV^y$
gives precisely the two possible laws
\[
 (x,y)(x',y')=(x+x',\,y+y'+axx').
\]
They give $\Z_2\times\Z_2$ for $a=0$ and $\Z_4$ for $a=1$.

\paragraph{Addition modulo two.}
For three variable sorts $A_a,A_b,A_c$, introduce a fresh sort
$T=\mathbb F_2^3$ with the three projections in \cref{fig:heap-add}.
The first two jointly determine every element of $T$, so they force
\[
 (x,y,z)(x',y',z')=(x+x',\,y+y'+axx',\,z+z'+bxx').
\]
This is a group law for every $a,b$, since the pairs of elements of
$A_a$ and $A_b$ with equal first coordinates form a subgroup of
$A_a\times A_b$. The third map $(x,y,z)\mapsto(x,y+z)$ is a
homomorphism exactly when $c\equiv a+b\pmod 2$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small,
 sort/.style={v=#1,minimum size=8.5mm},
 lab/.style={fill=white,inner sep=1.5pt}]
\node[sort=opPurple] (W) at (0,3.8) {$W$};
\node[sort=opBlue] (T) at (0,2) {$T$};
\draw[arr=opPurpleTitle] (W.145) .. controls +(-1.35,.8) and +(-1.35,-.8) .. node[left] {$R$} (W.215);
\draw[arr=opPurpleTitle] (W.35) .. controls +(1.35,.8) and +(1.35,-.8) .. node[right] {$S$} (W.-35);
\draw[arr=opBlueLink] (W)--node[right] {$(x,y,z)$} (T);
\foreach \i/\a/\val in {-1/a/{x,y},0/b/{x,z},1/c/{x,y+z}}{
 \node[sort=opGreen] (\a) at (3.15*\i,0) {$A_{\a}$};
 \draw[arr=opBlueLink] (T)--node[lab,pos=.57] {$(\val)$} (\a);
}
\begin{scope}[shift={(6.9,0)}]
\node at (0,3.85) {Compatible group laws};
\foreach \x/\h in {-1.65/a,-.85/b,-.05/c,.95/T,2/W}
 \node at (\x,3.15) {$\h$};
\draw[opGray] (-2.05,2.88)--(2.4,2.88);
\foreach \a/\b/\c/\i in {0/0/0/0,0/1/1/1,1/0/1/2,1/1/0/3}{
 \begin{scope}[yshift={2.5cm-.66cm*\i}]
 \ifnum\i=3 \fill[opRedBG!55,rounded corners=3pt] (-2.05,-.28) rectangle (2.4,.28);\fi
 \node at (-1.65,0) {$\a$}; \node at (-.85,0) {$\b$}; \node at (-.05,0) {$\c$};
 \node[opGreen] at (.95,0) {yes};
 \ifnum\i=3 \node[opRed] at (2,0) {no};
 \else \node[opGreen] at (2,0) {yes};\fi
 \end{scope}}
\end{scope}
\end{tikzpicture}
\caption{The addition gadget. Each circle denotes a sort. The arrows
give the images of $(x,y,z,w)$ in $W$ and $(x,y,z)$ in $T$.
The three maps from $T$ allow the four rows on the right.
The involutions $R,S$ on $W$ rule out the last row, leaving exactly
the solutions of $a+b=c$ over the integers.}
\label{fig:heap-add}
\end{figure}

\paragraph{Excluding two ones.}
Introduce a fresh sort $W=\mathbb F_2^4$ with the projection onto
$T$ forgetting $w$ and two involutions
\[
 R(x,y,z,w)=(x,y+x,z,w+z),\qquad
 S(x,y,z,w)=(x,y,z+x,w).
\]
We show that this extension is possible exactly when $ab=0$.

Suppose first that a compatible group law exists. Let $X,Y,Z,K$
be the four coordinate unit vectors of $W$, in this order, and write
$1$ for the group identity. The kernel $\{1,K\}$ is central.
Projecting to $T$ gives, for some bits $t,u,v$,
\[
 X^2=Y^aZ^bK^t,\qquad R(X)=XYK^u,\qquad S(X)=XZK^v.
\]
Both automorphisms fix $Y$ and $K$. Moreover, $R(Z)=ZK$ and
$S(Z)=Z$. Applying $R$ twice to $X$ gives $X=XY^2$, and applying
$S$ twice gives $X=XZ^2$. Thus $Y^2=Z^2=1$. Now apply $R$ and $S$
to the expression for $X^2$ to obtain
\[
 (XY)^2=X^2K^b,\qquad (XZ)^2=X^2.
\]
Cancelling gives $YX=XYK^b$ and $ZX=XZ$. Moving $X$ past
$Y^aZ^bK^t$ therefore introduces the factor $K^{ab}$. Since $X$
commutes with $X^2$, we have $K^{ab}=1$, as required.

Conversely, suppose $ab=0$. Extend the product on $T$ by setting
\[
 (x,y,z,w)(x',y',z',w')
 =\bigl(x+x',\,y+y'+axx',\,z+z'+bxx',\,w+w'+byx'\bigr).
\]
For three factors the two bracketings differ only in the last
coordinate, by $abxx'x''=0$. The zero vector is an identity and
each translation is bijective, since one can solve for the unknown
factor one coordinate at a time. This gives a group. The projection
is a homomorphism by construction. Both involutions induce homomorphisms on $T$ since they add $x$ to
$y$ or $z$. For $R$, adding the third
coordinate to the last after multiplication adds $z+z'+bxx'$.
Applying $R$ before multiplication adds $z+z'$ to $w+w'$ and
changes $byx'$ to $b(y+x)x'$, giving the same result.
For $S$ only the third coordinate changes, by $x+x'$ in either
order. Hence both maps are automorphisms. Together $T$ and $W$
enforce exactly the integer equation $a+b=c$.

\paragraph{Forcing one.}
Introduce one more variable sort $A_{\mathbf 1}$ and identify its
elements $(x,y)$ with $x+2y\in\Z_4$. We force its unknown product
$\star$ to be addition modulo four. Take $P=\Z_4^2$ with the three
maps to $A_{\mathbf 1}$ given by $s$, $t$ and $s+t$ modulo four.
To implement each map by two two-to-one maps, introduce three
separate copies of $\Z_4\times\mathbb F_2$. With $\bar s=s\bmod 2$,
map $(s,t)$ to
\[
 (s,\bar t),\qquad (t,\bar s),\qquad (s+t,\bar s),
\]
respectively, and then project each pair onto its first coordinate
(\cref{fig:heap-one}). For the first two maps, the omitted coordinate has
a prescribed parity and hence two possible values. For the third,
a prescribed parity again leaves two choices for $s$, and the
prescribed sum then determines $t$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small,sort/.style={v=#1,minimum size=8.5mm},
 add/.style={draw=opBlue,fill=opBlueBG!60,rounded corners=4pt,line width=.8pt,
 minimum height=8mm,minimum width=21mm}]
\node[sort=opPurple] (P) at (0,3.6) {$P$};
\node[sort=opGreen] (one) at (0,0) {$A_{\mathbf 1}$};
\foreach \i/\pair/\val in {-1/{s,\bar t}/s,0/{t,\bar s}/t,1/{s+t,\bar s}/{s+t}}{
 \node[draw=opBlue,fill=opBlueBG!60,rounded corners=4pt,line width=.8pt,
 minimum height=8mm,minimum width=18mm] (q\i) at (2.5*\i,1.8) {$(\pair)$};
 \draw[arr=opBlueLink] (P)--(q\i);
 \draw[arr=opBlueLink] (q\i)--node[fill=white,inner sep=1pt,pos=.44] {$\val$} (one);
}
\node[above=1pt of P] {$(s,t)$};
\begin{scope}[xshift=8cm]
\foreach \x/\y/\a in {-2/4/a,0/4/b,-1/2/d,1/2/c,0/0/{\mathbf 1}}
 \node[sort=opGreen] (v\x-\y) at (\x,\y) {$A_{\a}$};
\node[add] (first) at (-1,3) {$a+b=d$};
\node[add] (second) at (0,1) {$d+c=1$};
\foreach \x in {-2,0} \draw[opGray,thick] (v\x-4)--(first);
\draw[opGray,thick] (first)--(v-1-2);
\foreach \x in {-1,1} \draw[opGray,thick] (v\x-2)--(second);
\draw[opGray,thick] (second)--(v0-0);
\end{scope}
\draw[opGreenTitle,densely dashed,thick] (one)--node[above] {same sort} (v0-0);
\end{tikzpicture}
\caption{Forcing one and encoding $a+b+c=1$. On the left each route
from $P$ to $A_{\mathbf 1}$ consists of two two-to-one maps.
The middle row shows the image of $(s,t)$ in each intermediate sort.
On the right each blue box stands for a copy of the addition gadget
in \cref{fig:heap-add}. The two copies share the auxiliary sort $A_d$.}
\label{fig:heap-one}
\end{figure}

The first two composites force coordinatewise multiplication on
$P$. Applying the third composite to $(s,0)(0,t)=(s,t)$ gives
$s\star t=s+t$ modulo four. Conversely, with this law the ordinary
direct product groups on $P$ and the three intermediate sorts make
all six maps homomorphisms. Thus $A_{\mathbf 1}$ has value one.

\paragraph{Assembling the template.}
For each equation $a+b+c=1$, introduce a fresh variable $d$ and
use two addition gadgets for $a+b=d$ and $d+c=1$, sharing the
same $A_{\mathbf 1}$ across all equations. Finally map the common
bit sort onto a singleton. Every state has a path to this singleton
in the state graph, so the template is connected.

Any heap polymorphism yields a solution by reading the square of
$U$ in each variable sort. Conversely, any solution determines the
intermediate bits $d$ and the group laws on all variable sorts.
The constructions above extend them independently to the fresh
sorts of each gadget, giving a heap polymorphism. All maps are
bijections or uniformly two-to-one, the largest sorts have $16$
elements, and the construction takes linear time.

\paragraph{Supplying a Maltsev polymorphism.}
Even if the original system has no solution, we can satisfy all
gadget equations \emph{modulo two}. Give every original variable
value $1$ and every auxiliary variable $d$ value $0$. Then
$1+1\equiv 0$ and $0+1\equiv 1$ modulo two. On all sorts except
the copies of $W$, take the heaps of the groups constructed above
for these values. They commute with all maps between these sorts,
including the sibling involutions.

Consider one addition gadget with input bits $a,b$. For
$u_i=(x_i,y_i,z_i,w_i)\in W$, put $D=(x_1+x_2)(x_2+x_3)$ and define
$m(u_1,u_2,u_3)=(x,y,z,w)$ by
\[
\begin{aligned}
 x&=x_1+x_2+x_3,\\
 y&=y_1+y_2+y_3+aD,\\
 z&=z_1+z_2+z_3+bD,\\
 w&=w_1+w_2+w_3+b(y_1+y_2)(x_2+x_3).
\end{aligned}
\]
The correction terms vanish when $u_1=u_2$ or $u_2=u_3$, giving
both Maltsev identities. The first three coordinates give precisely
the heap on $T$, as one sees by expanding $uv^{-1}w$ using the
product on $T$. Thus $m$ commutes with the projection onto $T$.
Flipping all three input bits $w_i$ flips the output bit $w$, so
$m$ also commutes with the sibling involution.

Applying $S$ to the inputs adds $x$ to $z$ and changes nothing
else. Applying $R$ adds $x$ to $y$ and changes the last coordinate by
\[
 z_1+z_2+z_3+b(x_1+x_2)(x_2+x_3)=z,
\]
as required. This works even for $a=b=1$. Since each sort has
bounded size, we can supply all these Maltsev tables in linear time.
\end{proof}

\section{Parity on a single fiber}\label{sec:affine}

On the negative branch, \cref{thm:functional} locates the obstruction
to tractability on a single double fiber. We now ask what happens on
the positive branch when local consistency does not suffice.
Again a single fiber witnesses the obstruction, this time through
linear equations modulo two. Throughout this section we include all pins.

Write $\operatorname{XOR}(x,y,z)$ for $x+y=z$ over $\mathbb F_2$.
A \emph{weak near-unanimity} (WNU) operation is idempotent and takes
the same value on all placements of one exceptional argument among
equal arguments. A majority operation returns the repeated input on triples.

\subsection{The obstruction}

\begin{theorem}\label{xor}
Let $\F$ be a positive functional template with pins. The following are equivalent.
\begin{enumerate}
\item $\F$ has no majority polymorphism.
\item $\F$ pp-defines $\operatorname{XOR}$ on some double fiber, with a choice of zero.
\item $\F$ lacks a WNU polymorphism of some arity $n\ge 3$.
\end{enumerate}
In this case the missing arities among $n\ge3$ are exactly the even ones.
Otherwise every arity $n\ge3$ occurs.
\end{theorem}
\begin{proof}
Use the disjoint union with sort predicates from \cref{sec:hard}.
Extend a sorted majority or WNU to tuples meeting several sorts
by returning the repeated argument whenever all but one arguments
agree, and the first argument otherwise. Extend the edge operation
as in \cref{sec:hard}.

\paragraph{An affine relation.}
Consider the algebra on this union with all polymorphisms of
arities at most $|A|^4$ as basic operations, where $A$ denotes the
union. We may assume $|A|\ge2$. The pins make the algebra idempotent.
It contains the extended edge operation.
Every invariant four-ary relation is preserved by all polymorphisms,
since in a violation we can identify repeated input rows.

If this algebra has WNU terms of all arities at least three, its
locally finite generated variety is congruence meet-semidistributive
by Mar\'oti and McKenzie~\cite[Theorem~1.2]{mm-wnu}. It is congruence
modular by the $3$-edge term~\cite[Theorem~4.2]{edge}. Each congruence
lattice is therefore distributive, since modularity excludes $N_5$
and meet-semidistributivity excludes $M_3$ as sublattices.
By \cite[Theorem~4.4]{edge} with $k=3$ we obtain a majority term.
Conversely a majority gives WNU operations in every arity at least
three by ignoring all but three arguments.

Suppose the algebra lacks an $n$-ary WNU term for some $n\ge3$.
Such an $n$ exists if the template has no majority, since every
term is a polymorphism. We can also take any particular arity
missing from the polymorphisms of the template. By Zhuk's
Theorem~4.13 and Lemma~4.11~\cite{zhuk-blocker}, either a subalgebra
has a nontrivial essentially unary quotient, or for some prime $p\mid n$
there is an invariant $p$-WNU-blocker. The first alternative is
impossible since the edge identities pass to the quotient and no
projection satisfies them on two distinct elements. In the second
alternative there are $S\subseteq A$, $d\ge1$ and a surjection
$\phi:S\to\mathbb F_p^d$ such that the following relation is invariant:
\[
 R=\Bigl\{(x_1,x_2,x_3,x_4)\in S^4 :
 \phi(x_1)+\phi(x_2)=\phi(x_3)+\phi(x_4)\Bigr\}.
\]
The power argument of \cref{lem:chip} gives a pp-definition.
Each pair projects onto $S^2$ and no coordinate is independent.
After identifying equal variables each free variable must occur
in a typed atom. Hence $S$ lies in one sort and the formula
can be read as a sorted formula.

\paragraph{Tracing labels.} We adapt the proof of \cref{lem:locate} with the
entire vector $\phi(x_1)$ as the label. For clarity, restrict each variable $u$
to its pp-definable support $S_u$ in the full formula. Every equation restricts
to a surjection between these supports. The component containing $x_1$ contains
another free variable, since otherwise $R$ would factor. Follow a path to such
a variable.

Maintain a pp-defined relation $Q\subseteq S_u\times S$ with nonempty rows of
constant label. In every solution the row at $u$ contains $x_1$. Start with
equality. A backward step copies rows by precomposition. A forward step takes
the union of rows over the preimages of each supported value. Stop at the first
union with distinct labels. Such a failure must occur because the terminal
variable and $x_1$ have full pair projection. The failed union has exactly two
source elements, and they exhaust a basic fiber $B$. Pin their image and
restrict the previous $Q$ to $B$.

Name the two states $0,1$. Their labels are $u_0$ and $u_0+v$ with $v\ne0$.
Substitute four fresh copies of the \emph{same} $Q$ into $R$, existentially
quantifying the four original coordinates. The result on $B$ is precisely
\[
 (b_1+b_2-b_3-b_4)v=0 .
\]
Every row is nonempty and the defining equality only sees labels. There is no
need to identify the full quotient with a two-element set.

\paragraph{The prime.} Pin $b_4=0$. If $p$ is odd, the remaining relation is exactly
$\{000,011,101\}$, since $2v\notin\{0,v\}$. This is incompatible with a
$3$-edge operation. Indeed the two inputs in positions one and two of the
Boolean sum may never both equal one. On the allowed tuples the third
coordinate equals their disjoint sum. For disjoint subsets $I,J$ of the four
argument positions, preservation therefore gives
\[
 e(\mathbf1_{I\cup J})=e(\mathbf1_I)+e(\mathbf1_J)
 \quad\text{over the integers}.
\]
Idempotence now forces exactly one singleton to have output one. The
restriction of $e$ would be a projection, violating the edge identities. Thus
$p=2$, and the pinned relation is $\operatorname{XOR}$.

Finally, every operation preserving $\operatorname{XOR}$ on $B$ is additive
there. A WNU has equal coefficients by evaluating the unit vectors, and their
sum must be one by idempotence. This excludes even arities. Majority also
fails, for instance on the three tuples $000,011,101$. The argument for a
missing arity gave $2\mid n$, so odd arities always occur.
\end{proof}

A template has \emph{bounded width} if some fixed level of local
consistency decides its CSP. By the bounded-width characterization
\cite{bk-width,mm-wnu,zhuk-blocker}, this is equivalent here to
the existence of a majority polymorphism. The proof of \cref{xor}
also works for partial maps with fibers of size at most two,
without sibling involutions. On the negative branch the signed
clauses of \cref{thm:functional} already define parity by excluding
the four forbidden triples.

\paragraph{Operations on the witnessing fiber.} For a missing even arity, the same
proof determines much more than the characteristic. On the witnessing pair the
restrictions of all idempotent polymorphisms are exactly the sums
of an odd number of arguments modulo two.
Indeed each restriction is additive, and idempotence forces an odd number of
coefficients equal to one. The edge identities force the restriction of
$e(a,b,c,d)$ to be $a+b+c$, so composition and projections realize every such
sum. In particular a $4$-ary WNU suffices to test majority within the positive
functional class.

\subsection{Finding a parity gadget}
\begin{corollary}\label{poly}
Given the positive template by its tables, one can find a majority polymorphism
or output a double fiber and a polynomial-size pp-definition of
$\operatorname{XOR}$ in deterministic polynomial time.
\end{corollary}
\begin{proof}
Find an edge operation by \cref{thm:recognition}. For each double fiber, order
its elements and list the four rows $000,011,101,110$. Introduce a variable for
every state of $\F^4$, impose the facts of this sorted power and pin each
diagonal to its entry. Expose the three variables indexed by the columns of the
list. The resulting relation consists of the coordinatewise outputs of all
idempotent four-argument polymorphisms on the rows.

Projections supply the four required tuples. All outputs lie on the fiber by
its pinned definition. Test each of the four forbidden tuples by pinning the
exposed variables and applying the uniform solver of \cref{cor:uniform-search}. If
all four tests fail, the unpinned interface gives the desired gadget. If parity
is pp-definable on this ordered fiber, preservation guarantees that these tests
all fail. Try both choices of zero. If none works, \Cref{xor} guarantees majority,
which \cref{cor:linear-identities} constructs. All powers have fixed exponent
four. This avoids computing a blocker or expanding the label-tracing argument.
\end{proof}

\section{Which templates have functional representations?}\label{sec:representation}

We now ask when a finite relational template can be represented by
equations of the form $f(x)=y$ with fibers of size at most two.
We initially allow arbitrary unary predicates. Call a map
\emph{uniform} if it is bijective or uniformly two-to-one.
We show that we can make every map uniform, then use the construction
to characterize the templates that admit such a representation.
We then turn to representations without unary predicates, first for
the dihedral group and then for two languages on arbitrary finite groups.

\subsection{Operations and pp-constructions}\label{sec:pp-constructions}
We assume nonempty basic relations. Empty constraints
can be rejected separately. For unpinned functional templates we
can first pass to a core and add pins by \cref{sec:pins}.
A template $\mathcal A$ \emph{pp-constructs} $\mathcal B$ if we can
use finite products of sorts of $\mathcal A$ with pp-defined relations
to obtain a template homomorphically equivalent to $\mathcal B$,
that is, with homomorphisms in both directions. We may restrict
products to pp-defined domains by including the domain tests in
each relation. Unused elements can then be mapped arbitrarily.
We may also use quotients by pp-defined equivalences, working on
representatives and replacing equality by the equivalence.
Mutual pp-construction is \emph{pp-equivalence}.

Write $\Pol(\mathcal A)$ for the sorted polymorphisms of a template,
with pins included only when specified. For a finite nonempty index set $I$, an $I$-indexed
operation has one argument for each $i\in I$. Given $\pi:I\to J$,
its \emph{minor} is $g^\pi((x_j)_{j\in J})=g((x_{\pi(i)})_{i\in I})$.
A \emph{minion homomorphism} preserves arities and commutes with
taking minors. Between pinned templates it sends projections to
projections, since every projection is a minor of the unique unary
operation. Thus it preserves the identities for edge, majority,
Maltsev and WNU operations.

We recall the finite pp-construction criterion of Barto, Opr\v sal
and Pinsker~\cite[Theorem~1.3]{barto-oprsal-pinsker} in sorted form.
A pp-construction of $\mathcal B$ from $\mathcal A$ gives a minion
homomorphism $\Pol(\mathcal A)\to\Pol(\mathcal B)$ by applying each
operation coordinatewise between the two homomorphisms. Their
composite on $\mathcal B$ fixes all states if $\mathcal B$ is pinned.

Conversely, given such a map $\xi$, represent each sort $D$ of
$\mathcal B$ by the full tables of $D$-indexed polymorphisms of
$\mathcal A$. The facts of $\mathcal A^D$ define these tables as in
\cref{lem:chip}. For a relation $R$ with coordinate functions
$\pi_j:R\to D_j$, take all tuples $(g^{\pi_j})_j$ from a common
$R$-indexed polymorphism $g$. This requires just the facts of
$\mathcal A^R$ and equalities between entries. Each $a\in D$ maps
to projection onto argument $a$. Conversely a table $h$ maps to
$\xi(h)_D((a)_{a\in D})$. These maps preserve the relations since
the first uses a projection onto a row of $R$ and the second applies
$\xi(g)$ to all rows of $R$. Their composite on $D$ is the identity
whenever $\xi$ sends projections to projections.

\subsection{Linear equations over finite abelian groups}
Let $\LIN(G)$ consist of the graph of addition on $G$ and all pins.
By \cref{xor}, no positive functional template can even
pp-construct $\LIN(\mathbb F_p)$ for an odd prime $p$. Indeed,
a $p$-ary WNU preserving addition would be a homomorphism
$\mathbb F_p^p\to\mathbb F_p$ with equal coefficients summing to
one, which is impossible.

\begin{theorem}\label{groups}
For a nontrivial finite abelian group $G$, $\LIN(G)$ is pp-equivalent to a
positive functional template exactly when $|G|$ is a power of two. If $|G|$ is a power of two, we can choose a connected
representative with uniform maps and no unary predicates.
\end{theorem}
\begin{proof}

Let $m$ be the exponent of $G$. By the structure theorem for finite
abelian groups, $G$ has a cyclic direct factor of order $m$.
To pp-construct $\LIN(\Z_m)$, use addition on $G$ and retain just
the pins for the embedded factor. Inclusion and projection give
the two homomorphisms. Conversely realize each cyclic factor of
order $d\mid m$ as the subgroup of $\Z_m$ defined by $dx=0$.
Their direct product gives $\LIN(G)$. If an odd prime $p$ divides
$m$, the same subgroup construction gives $\LIN(\mathbb F_p)$,
contradicting the preceding observation.

For $m=2^k$, take $C=\Z_m$ and the three maps $C^2\to C$ given by $x,y,x+y$.
Factor each map by successively quotienting its cyclic kernel by the unique
subgroups of orders $2,4,\dots,2^k$. Each step is uniformly two-to-one. Sibling
exchanges are translations by the nonzero element of each successive order-two
kernel. On representatives all these equivalences, translations and projections
are pp-definable with addition and pins.
Explicitly, for a composite map $f$ the subgroup of order $2^i$
is given by $f(u)=0$ and $2^iu=0$. Equality modulo this subgroup
tests membership of a difference. A sibling step adds a fixed
representative of the nonzero coset of the smaller subgroup in
the next one. Conversely a common lift in $C^2$
defines addition by imposing the three composite maps on the
same pair. The diagram is connected since the two projections link any
pair of states in $C$. Its pins may be removed by \cref{sec:pins}. The
operation $u-v+w$ on $C$ preserves addition and pins, so positivity transfers
to the representative.
\end{proof}

\subsection{Replacing mixed maps by uniform maps}
The difficulty with duplicating a singleton preimage is to make the
new sibling exchange commute with all the required operations.
We first arrange each sort as the leaves of a forest. At a missing
branch we use an existing double fiber to choose between the two
copies of the same leaf.

\begin{theorem}\label{pur}
Every positive pinned functional template is pp-equivalent to a
positive pinned functional template with uniform maps and unary
predicates. A connected input admits a connected representative.
The construction may increase the size exponentially.
\end{theorem}
\begin{proof}
Put $M=\Pol(\F)$.
\paragraph{Step 1. Quotient chains.} For each sort $D$ use the preliminary
equivalence $\theta_D$ from the proof of \cref{lem:pre}. That construction gives a
return word $L_D$ whose relation on $D$ is precisely $\theta_D$. Call $D/\theta_D$ the root set of $D$. Each original
map induces a bijection between the corresponding root sets. In particular these sets
need not be singletons.

For each prefix $P$ of $L_D$, identify starting states with equal endpoint
sets. By \cref{thm:rect}, distinct rows are disjoint, so the kernel $E_P$ is
pp-defined by
\[
  E_P(x,y)\ \Longleftrightarrow\ \exists z\, (P(x,z)\wedge P(y,z)).
\]
The rows partition the entire current endpoint sort because each step is onto
as a relation in both directions. The kernels coarsen from equality to
$\theta_D$. A backward step keeps them unchanged. At a forward step $f$ at most
two old rows can merge, because each point in their common image requires a
preimage from each row. Omit unchanged kernels. This gives
\[
  D=D_0\xrightarrow{q_1}D_1\longrightarrow\cdots
        \xrightarrow{q_h}D_h=D/\theta_D,\qquad h\le |D|-1.
\]
Every operation in $M$ induces operations on all these quotients. The
projections between levels commute with them.

\paragraph{Why the quotient exchanges commute.} Identify $D_i$ with the
distinct rows of its prefix. The map from the endpoint sort to the row
containing a given endpoint commutes with operations, since the prefix relation
is preserved and every endpoint belongs to exactly one row. At a merger via
$f$, its sibling permutation swaps the two rows over every double image and
preserves every unmerged row setwise. Indeed both rows hit every point of the
common image. If there is only one row above an image, any sibling is in it by
the partition property. Hence the endpoint permutation induces exactly the
sibling map of $q_{i+1}$. This proves commutation for every polymorphism,
including when a quotient map is mixed.

\paragraph{Step 2. Completing binary trees.} Keep the root set. Working down
the chain, supply exactly two children to every copy of a parent. If the
original parent has one child, both new children represent it. Otherwise they
represent the two original children. Denote the representation maps by
$\rho_i:\widehat D_i\to D_i$. The new projections are uniform, with child
exchanges. If there are no double fibers, all trees have height zero and no lifting is needed. Otherwise fix one original double fiber $B$ and identify it
with the two elements of $\mathbb F_2$. Every $g\in M$ restricts on $B$ to a self-dual Boolean operation
$g_B$ by the pins and sibling exchange. Indeed, pinning the
common image defines $B$, and exchanging siblings gives
$g_B(1-b_1,\dots,1-b_n)=1-g_B(b_1,\dots,b_n)$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \s in {0,1}{
 \begin{scope}[xshift={7.8cm*\s}]
 \node[v=opPurple] (r) at (0,2.4) {$r$};
 \foreach \x/\a in {-1/u,1/v}{
  \node[v=opBlue] (\a) at (1.45*\x,1.2) {$\a$};
  \draw[arr=opGray] (\a)--(r);}
 \foreach \x/\a in {-2.15/a,-.75/b}{
  \node[v=opGreen] (\a) at (\x,0) {$\a$};
  \draw[arr=opGray] (\a)--(u);}
 \ifnum\s=0
  \node[v=opRed] (c) at (1.45,0) {$c$};
  \draw[arr=opGray] (c)--(v);
  \node at (0,-.8) {Original quotient maps};
 \else
  \foreach \x/\i in {.75/0,2.15/1}{
   \node[v=opRed,minimum size=7mm] (c\i) at (\x,0) {$c_\i$};
   \draw[arr=opGray] (c\i)--(v);}
  \draw[opOrangeLink,thick,{Stealth[length=1.5mm]}-{Stealth[length=1.5mm]}] (c0)--(c1);
  \node at (0,-.8) {Completed tree};
 \fi
 \draw[opOrangeLink,thick,{Stealth[length=1.5mm]}-{Stealth[length=1.5mm]}] (a)--(b);
 \draw[opOrangeLink,thick,{Stealth[length=1.5mm]}-{Stealth[length=1.5mm]}] (u)--(v);
 \end{scope}}
\draw[arr=opPurpleTitle] (2.65,1.2)--(5.15,1.2) node[midway,above] {Duplicate $c$};
\end{tikzpicture}
\caption{Completing one tree in \cref{pur}. Both $c_0$ and $c_1$
represent $c$. The orange exchanges act simultaneously within each
level. When the output parent is $v$, the Boolean operation on a
fixed double fiber chooses between the two copies.}
\label{fig:complete-tree}
\end{figure}

As in \cref{fig:complete-tree}, order the two children of each parent
by bits $0,1$. Lift $g$ down each tree, starting with the induced
operation on its roots. First apply the lifted parent operation to the input
parents to obtain a parent $w$. Compute the desired original child $v$ by
applying the induced original child operation to the represented children. At level $i$ we have
$q_{i+1}(v)=\rho_{i+1}(w)$, since the original operations commute
with $q_{i+1}$. If $w$ has two distinct represented children, take the
unique child representing $v$. Otherwise use $g_B$ on the input child indices. The resulting operations
commute with the projections and represent the old operations. Simultaneously
exchanging all input children flips the output in the first case by the
quotient exchange, and in the second by self-duality. On a constant tuple this returns the input child, so pins
are preserved. Identifying or permuting arguments before this
construction has the same effect as doing so afterwards. Indeed,
the output parent and the represented child agree by induction,
and in the duplicated case restriction to $B$ commutes with minors.
The same reasoning covers unused arguments.

\paragraph{Step 3. Products over
the roots.} Suppose several trees have roots identified by compatible
bijections. Form the product of their leaf sets with those roots matched. This
new sort and all its coordinate projections can be implemented using uniform
maps. To project to one coordinate, forget the other coordinates one tree level
at a time, retaining the shared root. Each nontrivial step forgets one binary
child index. Include its sibling exchange. At the end identify the remaining
copy with the prescribed coordinate by a bijection. Use a separate chain for
each coordinate. On every intermediate sort use the componentwise lifted
operations. These commute with the maps and exchanges since a sibling step
changes just one coordinate. This also covers repeated copies of a tree.

\paragraph{Step 4. Testing the original relations.} On each pair of leaves with
the same root in a tree impose, as a unary predicate on the product, equality
of represented states. For an original map $f:D\to E$ use the product matched
by its root bijection and impose the predicate $f(\rho_0(x))=\rho_0(y)$.
Include the root bijections themselves. Use inverse images for unary
predicates. All new predicates are preserved by the lifts. Thus we have a
minion homomorphism into the new uniform template, so the original pp-constructs it.
Conversely the leaf equality tests give the quotient domains and the other
tests give the original relations on them. All copies are attached to their
roots, so connectivity is preserved.

\end{proof}

\subsection{A criterion using binary trees}
We give a criterion involving the operations and relations of the input
$\mathcal A$. It is a finite-witness characterization, with no bound here on
the size of the witness, so the criterion does not give a decision algorithm.
Let $\mathcal A$ be a pinned finite template on a single sort $A$ admitting a $3$-edge polymorphism. The same statement allows a
separate code product for each sort. Put $M=\Pol(\mathcal A)$.

\begin{theorem}\label{test}
$\mathcal A$ is pp-equivalent to a functional template with unary predicates if
and only if the following data exist.
\begin{enumerate}
\item Finitely many finite nonempty root sets $C_i$, each carrying a complete
binary tree of fixed height $h_i\ge0$ over each root. The leaf sets are
$L_i=C_i\times\{0,1\}^{h_i}$. There is an encoding $c:A\to\prod_i L_i$ and a
decoding $d:\prod_i L_i\to A$ with $dc=\mathrm{id}$.
\item Each $g\in M$ acts with its own arity on each level
$C_i\times\{0,1\}^j$, $0\le j\le h_i$.
These actions respect minors, pins, parent projections and simultaneous child
exchanges. Composition of operations need not be respected.
\item For every basic $r$-ary relation $R$ partition the positions $(j,i)$ of
$r$ codes into blocks. Within each block identify the participating root sets
by bijections commuting with the actions. All encoded rows of $R$ must have
matching roots within the block. Project those rows to the block and close
under the indicated coordinatewise actions. Write $S_K$ for the resulting set
in block $K$.
\item Recombine the $S_K$ independently. Every resulting array must decode, by
applying $d$ to each of the $r$ codes, to a tuple in $R$.
\end{enumerate}
\end{theorem}
\begin{proof}
Given the data, implement each block by the product construction in the proof
of \cref{pur} and a unary predicate $S_K$. The actions give a minion
homomorphism from $M$, so $\mathcal A$ pp-constructs this uniform template. In
the reverse direction use the full code product as a domain.
For each block quantify a product element in $S_K$ and equate its
projections with the corresponding code positions. Conjoin these
tests to define the relation. The encoding and decoding are homomorphisms by
conditions 3 and 4.

Conversely let $\F\equiv_{\mathrm{pp}}\mathcal A$ be functional, pinned and
positive. Use both minion homomorphisms. Represent $\mathcal A$ by the
canonical tables over $\F$ described in the beginning of
\cref{sec:representation}. A code has one position for each entry of a table,
of its prescribed sort. The code of $a$ is the corresponding projection. Use
the evaluation decoder there, extending it arbitrarily on nontables. Replace
each position by its tree from the first two steps in the proof of \cref{pur}, lifting the
code arbitrarily and decoding via $\rho_0$. Act by the minion map from $M$
followed by the lifts.

For each relation, partition the displayed positions by connected components of
its table formula, including table domain constraints and identifying
equalities. In a component every link induces a root bijection. Paths from one
reference position give the required root identifications on the full root
sets, even if a cycle restricts feasible roots. The original component
projection contains the projected codes before lifting and is closed under the
image operations because its defining formula is pp. Thus every generated $S_K$ decodes under $\rho_0$ into that
projection. Disjoint components have independent witnesses, proving condition
4.
\end{proof}

\paragraph{Finiteness check.} The operations in item 2 need only be tabulated
up to the largest level size $s$. For an operation of higher arity evaluated at
a tuple, identify arguments according to their input values and evaluate the
resulting minor on the list of distinct values. The finite minor identities
ensure independence of ordering, including when a further substitution
identifies some of these values. Parent maps may identify values and exchanges
permute them, so the same check proves compatibility. To verify closure of a
proposed finite $S_K$, one need only use operations of arity at most $|S_K|$ by
identifying repeated input rows. One may equivalently use any closed supersets
of the generated sets that still satisfy condition 4. The number of positions
and tree heights remain unbounded in this argument.

\subsection{The dihedral group and singleton algorithms}\label{sec:dihedral}

Before considering arbitrary finite groups, we give a small
nonabelian example that distinguishes two algorithms for tractable CSPs. The algorithm
$\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$ tries each possible
value of each variable in turn. It deletes a value if fixing it
causes the combined linear and affine relaxation to reject, and
repeats until no more values can be deleted. Zhuk~\cite[Section~4.4]{zhuk-singleton}
gave a counterexample on the dihedral group of order eight, denoted
by $D_4$. Write $\mathbf D_4^{\mathrm{idemp}}$ for his template with
all pins.

\paragraph{How the algorithm behaves under pp-constructions.}
By Zhuk's Theorem~3.6~\cite{zhuk-singleton}, the algorithm solves
a finite template exactly when it admits \emph{palette symmetric}
polymorphisms with $n$ pairs of argument blocks of lengths
$\ell+1,\ell$ for all $n,\ell\ge1$. On tuples in which each
occurring value fills both blocks of some pair, permuting arguments
within blocks must leave the output unchanged.

If $\mathcal A$ pp-constructs $\mathcal B$, such polymorphisms
transfer from $\mathcal A$ to $\mathcal B$. Indeed, apply them
coordinatewise between the two homomorphisms of
\cref{sec:pp-constructions}. In each coordinate, every occurring
value still fills both blocks of some pair. This works without pins
and for several sorts. In the disjoint union encoding with sort
predicates, we can give the operation a fixed value on all tuples
meeting several sorts.

\begin{theorem}\label{thm:dihedral}
There is a connected $\{1,2\}$-functional template $\mathcal D$
without unary predicates, with six sorts of sizes $32,16,8,8,4,2$,
pp-equivalent to $\mathbf D_4^{\mathrm{idemp}}$. It admits a heap
polymorphism, but no conservative $3$-edge polymorphism.
The algorithm $\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$
does not solve $\CSP(\mathcal D)$. Adding a single three-element
unary predicate makes the problem $\NP$-complete.
\end{theorem}

\begin{figure}[!b]
\centering
\begin{tikzpicture}[font=\small,
 sort/.style={v=#1,minimum size=10mm,font=\normalsize},
 map/.style={draw=opBlueLink,line width=1pt,-{Stealth[length=2mm]}}]
\foreach \n/\num/\x/\y/\tone in
 {W/32/0/0/opPurple,V/16/3/0/opRed,G/8/6/1.03/opGreen,
  Y/8/6/-1.03/opBlue,C/4/9/0/opOrange,B/2/12/0/opGray}{
  \node[sort=\tone] (\n) at (\x,\y) {$\n$};
  \node[below=1.5pt,text=\tone] at (\n.south) {$\num$};}
\draw[map] (W) -- node[above=2pt] {$P,Q,S$} (V);
\draw[map] (V) -- node[above=2pt] {$p,q$} (G);
\draw[map] (V) -- node[below=2pt] {$u$} (Y);
\draw[map] (G) -- node[above=2pt] {$w$} (C);
\draw[map] (Y) -- node[below=2pt] {$v$} (C);
\draw[map] (C) -- node[above=2pt] {$l,r$} (B);
\draw[opGray,thick,-{Stealth[length=1.9mm]}]
  (G.135) .. controls +(-.9,1.08) and +(.9,1.08) .. (G.45);
\node[opGray] at (6,2.52) {$\rho$};
\end{tikzpicture}
\caption{The six sorts of $\mathcal D$ and their sizes. Each blue
arrow lists the two-to-one maps between its sorts. The permutation
$\rho$ exchanges the first two bits of $G$ and corrects the third.
We omit the sibling exchanges.}\label{fig:dihedral}
\end{figure}

\begin{proof}
All coordinates are bits. Write $G=D_4$ with multiplication
\[
 (a,b,c)(a',b',c')=(a+a',b+b',c+c'+ab').
\]
Put $B=\mathbb F_2$, $C=B^2$, $Y=B^3$ with their additive group
laws, and $V=G\times B$. The subgroup $W\le G^2$ consists of
pairs $((a,b,c),(a,d,e))$ with common first bit. We abbreviate
such a pair to $(a,b,c,d,e)$. The maps in \cref{fig:dihedral} are
\[
\begin{array}{ccl}
 W\to V & P,Q,S & (a,b,c,d),\quad(a,d,e,b),\quad(a,b+d,c+e,b)\\
 V\to G & p,q & (a,b,c),\quad(a,b,c+t)\quad\text{on }(a,b,c,t)\\
 V\to Y & u & (a,b,t)\\
 Y\to C & v & (a,t)\quad\text{on }(a,b,t)\\
 G\to C & w & (a,b)\\
 C\to B & l,r & a,\quad b\quad\text{on }(a,b)\\
 G\to G & \rho & (b,a,c+ab).
\end{array}
\]
Include all ten sibling exchanges. Every state reaches $B$, and
$01\in C$ joins its two states. Each displayed map is an onto
group homomorphism. For $S$ the two cross terms add to $a(b'+d')$.
For $\rho$ use
$ab'+(a+a')(b+b')=ab+a'b'+ba'$.
The kernels have order two except for the automorphism $\rho$.
A normal subgroup of order two is central, so each sibling exchange
is translation by the nonidentity kernel element. Thus all maps
preserve the heap $m(x,y,z)=xy^{-1}z$ on the respective groups. In particular $e(a,b,c,d)=m(b,a,c)$
is a $3$-edge polymorphism.

\paragraph{Recovering Zhuk's relations.}
Work first with pins. The key is to read the third bit only on
states whose second bit is zero. Write $\alpha=l\circ w$ and
$\beta=r\circ w$. With $h\in W$ and $s\in V$ define
\begin{align*}
 \Delta(x,y,z)&\iff \exists h\quad
 p(P(h))=x\ \land\ p(Q(h))=y\ \land\ p(S(h))=z,\\
 A(z)&\iff \Delta(z,z,z),\\
 J(y,t)&\iff \exists s\quad
 A(p(s))\ \land\ q(s)=y\ \land\ r(v(u(s)))=t .
\end{align*}
For $x=(a,b,c)$ and $y=(a,d,e)$ the unique result of $\Delta$
is $z=(a,b+d,c+e)$. Different first bits give no result.
Thus $A$ selects the states $(a,0,0)$ and $J(y,t)$ holds exactly
when $y=(a,0,t)$ for some $a$.

These formulas give the seven relations of
\cite[Section~4.4]{zhuk-singleton}. In the following descriptions
all auxiliary variables are existentially quantified.
\begin{itemize}
\item For $L^1_{2,3}$ impose $\Delta(x_1,x_2,z)$ and
$\Delta(x_3,x_4,z)$. The first bits agree and the second and
third bits each sum to zero. For $L^2_{1,3}$ apply the same test
to $\rho(x_i)$. When the second bits agree and the first bits
sum to zero, the four correction terms sum to zero.
\item For $L^{1,2}_3$ impose $\Delta(x_1,x_2,z)$,
$\Delta(x_3,x_4,z')$, $J(z,t)$ and $J(z',t)$. The first two bits
agree within each pair, and all four third bits sum to zero.
\item $E_{1-2}(x,y)$ is $\alpha(x)=\beta(y)$ and $R(x,y)$ is
$y=\rho(x)$. For $E^0_{1-3}(x,y)$ impose $\beta(x)=0$ and
$J(y,\alpha(x))$. For $E^0_{2-3}$ apply this last test to
$\rho(x),\rho(y)$. The first bits of $x,y$ must then be zero,
so both corrections vanish.
\end{itemize}

\paragraph{The reverse construction.}
By Zhuk's Corollary~4.2~\cite{zhuk-singleton}, the polymorphisms
of $\mathbf D_4^{\mathrm{idemp}}$ are exactly the idempotent group
words on $G$. Represent $B$ by the central subgroup
$\{(0,0,t):t\in B\}$, then form $C,Y,V,W$ as above. The domains
and the graphs of the displayed homomorphisms are subgroups of
powers of $G$, so every group word preserves them. For a central
translation by $z$, an idempotent word $t$ satisfies
$t(x_1z,\ldots,x_nz)=t(x_1,\ldots,x_n)z$, by collecting the
central factors. This handles the sibling graphs as well. The
finite power argument in the proof of \cref{lem:chip} now gives
pp-definitions of all these relations. Connectedness lets us remove
the pins from $\mathcal D$ by \cref{sec:pins}.

Since $\mathcal D$ pp-constructs $\mathbf D_4^{\mathrm{idemp}}$,
success of the singleton algorithm on $\mathcal D$ would imply
success on $\mathbf D_4^{\mathrm{idemp}}$, contradicting
Zhuk's Corollary~4.5~\cite{zhuk-singleton}.

\paragraph{One additional predicate.}
Every $3$-edge polymorphism restricts on $G$ to an idempotent group
word. The surjection $w$ forces the same word on $C$. Here it is
linear, and the edge identities force coefficients $(1,1,1,0)$.
In particular
\[
 e_C(00,01,10,00)=11.
\]
Thus no such operation is conservative, and adding
$\{00,01,10\}$ on $C$ destroys every $3$-edge polymorphism.
Apply \cref{thm:functional,lem:core} to obtain $\NP$-completeness.
\end{proof}

\subsection{Cosets and subgroups of finite groups}\label{sec:cosets}

The group of symmetries of a square has order eight. Which other
finite groups admit a representation of this kind? The answer
depends on the relations we ask the maps to express. For a finite
group $G$ we consider two languages.
\begin{itemize}
\item $\mathsf{Cos}(G)$ contains every left coset of every subgroup
of $G^r$, for all $r\ge1$.
\item $\mathsf{Sub}_*(G)$ contains every subgroup of every $G^r$
and all pins on $G$.
\end{itemize}
Both languages contain all pins. For a nonabelian group the graph
of multiplication is not a subgroup of $G^3$, as one sees by
multiplying $(1,y,y)$ by $(x,1,x)$ for noncommuting $x,y$.

\begin{theorem}[Functional representations of finite groups]\label{thm:cosets}
\cosetTheoremStatement
\end{theorem}

\paragraph{Finite presentations.}
We use a finite generating list of relations for each language.
To see why such lists exist, recall that a nonempty subset of a
group is closed under $m(x,y,z)=xy^{-1}z$ precisely when it is a
coset. Indeed, translate one element to the identity and use the
heap to take products and inverses. Thus the polymorphisms of
$\mathsf{Cos}(G)$ are exactly the operations given by terms in $m$.
For arity $n$, close the $n$ projection tables under $m$ in
$G^{G^n}$. This coset must be preserved, so applying any polymorphism
to the projections puts its table in the closure. The converse follows
from closure under $m$.

For $\mathsf{Sub}_*(G)$ take the subgroup generated by the projection
tables instead. This gives all group words, and the pins select
precisely the idempotent ones. Thus the pinned dihedral
template in \cref{thm:dihedral} generates $\mathsf{Sub}_*(D_4)$
by Zhuk's Corollary~4.2~\cite{zhuk-singleton}.

Both clones contain a Maltsev operation and hence are finitely related
by Aichinger, Mayr and McKenzie~\cite{aichinger-mayr-mckenzie}.
We can take the finite list from the original language. Indeed, for
each nonempty relation of a finite basis with $s$ rows, keep one
original relation excluding each $s$-ary operation that fails to
preserve the basis relation. Only finitely many tables occur. The
power argument of \cref{lem:chip} then pp-defines the basis relation
from this list. We include all pins explicitly.

\paragraph{The obstruction.}
Suppose a functional representative exists. Pass to its core and
add pins by \cref{sec:pins}. The heap gives a $3$-edge operation
$m(b,a,c)$ on the group, so the pinned representative is positive
by \cref{sec:pp-constructions}. If an odd prime $p$ divides $|G|$,
choose a subgroup of order $p$. Its domain and the graph of its
addition are subgroups of $G$ and $G^3$, respectively. Both languages
therefore pp-construct $\LIN(\mathbb F_p)$, contradicting
\cref{xor} as in the proof of \cref{groups}.

\paragraph{The difficulty with projections.}
For the converse, a natural idea is to turn each relation $R$ into a
sort and use its coordinate maps. We can then test membership in $R$
by asking for a common preimage. However, the $i$th coordinate may
range over a proper coset $U_i\subsetneq G$. We can use $U_i$ as a
sort, but how can we express its inclusion into $G$ using only
surjections? The next lemma lets us do this for every $U_i$ with
the same auxiliary relation.

\begin{lemma}\label{lem:coset-corner}
Let $G$ be nilpotent of class at most $c$, where $c\ge1$, and put
$d=c+1$. There is a subgroup $Q\le G^{2^d}$ with coordinates indexed
by $S\subseteq[d]$ such that
\begin{enumerate}
\item $Q$ contains every constant tuple,
\item each coordinate $S\ne[d]$ ranges over $G$ even when the
coordinate $[d]$ is fixed to an arbitrary value, and
\item the coordinates $S\ne[d]$ uniquely determine the coordinate $[d]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the face description of cubes in a filtered group
\cite[Section~2.2]{candela-nilspaces}. Write $[g]_T$ for the tuple
whose entry at $S$ is $g$ if $T\subseteq S$ and the identity otherwise.
Let $Q$ be generated by $[g]_\emptyset$ and $[g]_{\{i\}}$ for
$g\in G$ and $i\in[d]$. For $i\notin S$ the tuple
$[x]_\emptyset[x^{-1}u]_{\{i\}}$ takes the value $x$ at $S$ and
$u$ at $[d]$. This proves the first two assertions.

For uniqueness, let $\gamma_1=G$ and $\gamma_{j+1}=[\gamma_j,G]$
be the lower central series. Order the subsets by nondecreasing size,
breaking ties arbitrarily. Every tuple in $Q$ has a factorization
\[
  \prod_{T\subseteq[d]}[g_T]_T,\qquad
  g_T\in\gamma_{\max(1,|T|)} .
\]
Indeed, the commutator of two face elements on $T,T'$ is the face
element on $T\cup T'$ with their commutator as value. By
$[\gamma_i,\gamma_j]\le\gamma_{i+j}$ it belongs to the prescribed
subgroup for $T\cup T'$. This subgroup occurs at or after both
factors. Thus each factor normalizes the product of those following
it, by induction from the right, and the ordered product is a
subgroup containing the generators.

The entry at $S$ is the product of the $g_T$ with $T\subseteq S$,
ending in $g_S$. Hence we can recover all $g_S$ for proper subsets
in order. The remaining factor $g_{[d]}$ is trivial since
$\gamma_d=1$.
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small,
 link/.style={draw=opBlueLink,line width=1pt,-{Stealth[length=1.8mm]}},
 box/.style={v=#1,minimum size=10mm,font=\normalsize}]
\foreach \i/\x/\y in {0/0/0,1/2.2/0,2/0/2.05,3/2.2/2.05,
                      4/.93/.76,5/3.13/.76,6/.93/2.81,7/3.13/2.81}{
  \ifnum\i=7
    \node[v=opOrange,minimum size=7.3mm] (q\i) at (\x,\y) {$u$};
  \else
    \node[v=opGreen,minimum size=7.3mm] (q\i) at (\x,\y) {$x$};
  \fi}
\foreach \i/\j in {0/1,1/3,3/2,2/0,4/5,5/7,7/6,6/4,0/4,1/5,2/6,3/7}
 \draw[opGray,thick] (q\i)--(q\j);
\node[box=opPurple] (R) at (5.23,1.4) {$R$};
\node[box=opOrange] (U) at (7.5,1.4) {$U_i$};
\node[box=opBlue] (Q) at (10.02,1.4) {$Q_{U_i}$};
\node[box=opGreen] (G) at (13.47,1.4) {$G$};
\draw[link] (R) -- node[above=3pt] {$i$} (U);
\draw[link] (Q) -- node[above=3pt] {$[3]$} (U);
\foreach \angle in {-57,-38,-19,0,19,38,57}
 \draw[link] (Q.\angle) to[out=\angle,in=180-\angle,looseness=1.06] (G.{180-\angle});
\node[opBlue] at (11.745,3) {$S\subsetneq[3]$};
\node[opOrange] at (7.5,.57) {$u$};
\node[opGreen] at (13.47,.57) {$x$};
\end{tikzpicture}
\caption{Recovering the $i$th coordinate of $R$ when its image
$U_i$ is a proper subset of $G$. For $d=3$ we require all seven
green entries of the cube to equal $x$. This forces the orange
entry $u$ to equal $x$ as well. On the right each arrow is an
onto coordinate map, later factored into maps with fibers of size
one or two.}\label{fig:coset-corner}
\end{figure}

For example, for an abelian group written additively we can take
$d=2$. In the order $\emptyset,\{1\},\{2\},\{1,2\}$ the tuples of
$Q$ are exactly $(a,b,c,b-a+c)$. The last entry is forced even
though prescribing it leaves each of the first three entries free
individually.

\begin{proof}[Proof of sufficiency in \cref{thm:cosets}]
Every finite $2$-group is nilpotent. Take $Q$ from
\cref{lem:coset-corner}, using $c=1$ also for the trivial group.
Work with pins until the end.

\paragraph{Expressing inclusion.}
For each relation $R$ of the finite list other than pins, introduce
a sort $R$ and project it onto the sorts $U_i$ of its coordinate
images. For each such image $U$ add the sort
\[
 Q_U=\bigl\{z\in Q:z_{[d]}\in U\bigr\}.
\]
It is a coset, since it is the nonempty intersection of a subgroup
and a coset. In the subgroup language it is a subgroup.
Project $Q_U$ onto $U$ at $[d]$ and onto $G$ at every other
coordinate. All these projections are onto. For $u\in U$ and $x\in G$,
\[
 u=x\quad\Longleftrightarrow\quad
 \exists z\in Q_U,\quad z_{[d]}=u\ \land\
 \bigwedge_{S\subsetneq[d]} z_S=x .
\]
Indeed, compare $z$ with the constant tuple $x$. This defines the
inclusion and recovers $R$ by a common lift as in
\cref{fig:coset-corner}. Also include $G^2$ with its two projections
onto $G$. These join every pair of states of $G$, and every other
state has a path to $G$.

\paragraph{Factoring each projection.}
Write each coset as $vD$ and identify $vz$ with $z\in D$.
A coordinate map now has the form $z\mapsto a\pi(z)$, where
$\pi\colon D\to H$ is the surjective coordinate projection, $D\le G^r$,
$H\le G$ and $a\in H$. For subgroups take all translations trivial.
Write $N=\ker\pi$. We use a chain
\[
 1=N_0\ \le\ N_1\ \le\ \cdots\ \le\ N_s=N,\qquad
 N_j\trianglelefteq D,\qquad |N_{j+1}:N_j|=2.
\]
To obtain it, fix a descending normal series of $G$ with factors of
order two, all terms normal in $G$. Such a series exists by successively
factoring out central involutions. Starting with $N$, force each
remaining coordinate in turn down this series to the identity.
Keep the earlier coordinates fixed at the identity. Each restriction
is normal in $D$, and every strict drop has index two by projection
onto the corresponding factor. Discard repetitions and reverse the list.

Replace the coordinate map by
\[
 D\longrightarrow D/N_1\longrightarrow\cdots\longrightarrow
 D/N_s\xrightarrow{\ \cong\ } H,
\]
where the last bijection is induced by $a\pi$. Use separate intermediate
sorts for each coordinate. Every quotient step has a central kernel
of order two, so its sibling exchange is translation by the unique
nonidentity kernel element. Homomorphisms and translations preserve
the heap. Each original map is recovered by composition, and the new
sorts retain connectedness.

\paragraph{Interpreting the maps back in the group.}
Represent $D/N_j$ by elements of $D$ modulo $N_j$. Equality on
representatives is a subgroup of $D^2$. Quotient maps and final
homomorphisms also have subgroup graphs on representatives. In the
coset language, translated graphs, sibling graphs and fibers defining
pins are all cosets, so they too are available.

In the subgroup language, every idempotent group word acts on the
quotients and fixes every pinned value there. For a central element
$b$ of a quotient and any such word $w$,
\[
 w(x_1b,\ldots,x_nb)=w(x_1,\ldots,x_n)w(b,\ldots,b)
                   =w(x_1,\ldots,x_n)b .
\]
Thus the sibling graphs on representatives are preserved as well.
The power argument of \cref{lem:chip} gives their pp-definitions.
Finally, connectedness lets us remove the pins by \cref{sec:pins}.
All sorts have size a power of two. The construction gives no
polynomial bound on their sizes.
\end{proof}

How can we find the dihedral obstruction of \cref{sec:dihedral}
in other $2$-groups? The quaternion group $Q_8$, for instance,
has the same order as $D_4$ and is not isomorphic to it, so no
subgroup of $Q_8$ has quotient $D_4$. The key is to pass to the
third power.

\begin{corollary}\label{cor:coset-singleton}
Let $G$ be a finite $2$-group and let $\mathcal A$ be a finite
generating set for either $\mathsf{Cos}(G)$ or $\mathsf{Sub}_*(G)$
under pp-definitions. Then
$\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$ solves
$\CSP(\mathcal A)$ if and only if $G$ is abelian.
\end{corollary}
\begin{proof}
Suppose first that $G$ is abelian. For any $n,\ell\ge1$, use just
the first of the $n$ pairs of blocks from \cref{sec:dihedral}.
On this pair take
\[
  \sum_{i=1}^{\ell+1} x_i - \sum_{i=1}^{\ell} y_i .
\]
This operation is symmetric within each block. On inputs from a
coset $u+H$ the copies of $u$ cancel except for one, and the
remaining sum belongs to $H$. Thus the operation preserves all
cosets, including subgroups and pins. Zhuk's criterion applies.

Now suppose that $G$ is nonabelian. We first realize $D_4$ as a
quotient of a subgroup of $G^3$. Write $Z=Z(G)$. The nontrivial
$2$-group $G/Z$ has a central element $aZ$ of order two. Choose
$b\in G$ that does not commute with $a$. Then $z=[a,b]$ is central
and nontrivial, and $z^2=[a^2,b]=1$ since $a^2\in Z$.

We want to make $a$ and $b$ involutions while keeping their
commutator nontrivial. To do so, put
\[
 X=(a,a,1),\qquad Y=(b,1,b),\qquad
 K=\langle X,Y\rangle,\qquad N=\langle X^2,Y^2\rangle .
\]
Since $[X,Y]=(z,1,1)$ is a central involution, both squares are
central in $K$. Every element of $N$ has the form
$(a^{2i}b^{2j},a^{2i},b^{2j})$. The last two coordinates show that
$[X,Y]\notin N$. Hence $K/N$ is generated by two involutions whose
product has order four, since its square is $[X,Y]N$. This is the
dihedral group $D_4$ of order eight.

Both languages pp-interpret $\mathsf{Sub}_*(D_4)$ on $K/N$.
Indeed, for the quotient map $\pi\colon K\to D_4$, the inverse
image of any subgroup of $D_4^r$ under $\pi^r$ is a subgroup of
$G^{3r}$. This includes equality on representatives. To pin a
quotient element, pin the three coordinates of one representative
and impose equality modulo $N$ with it. Thus $\mathcal A$
pp-constructs $\mathbf D_4^{\mathrm{idemp}}$, so the singleton
algorithm fails by \cref{sec:dihedral}.
\end{proof}

\paragraph{Which cosets are needed?}
A reduct may keep only some of the cosets as basic relations.
The order of the group alone no longer decides representability.
For example, the successor permutation on $\Z_3$ is itself a
$\{1,2\}$-functional template, whereas addition with pins on
the same group fails by \cref{groups}.

\begin{corollary}\label{cor:coset-reduct}
Let $c\ge1$ and let $G$ be a finite $2$-group of class at most $c$.
A finite language of cosets on $G$ has a connected
$\{1,2\}$-functional representative up to pp-equivalence if it
pp-defines all binary cosets and the single subgroup $Q$ of
\cref{lem:coset-corner}. In particular it suffices to pp-define
all cosets of arity at most $2^{c+1}$.
\end{corollary}
\begin{proof}
Repeat the construction on the given basic relations. The images $U_i$
are pp-defined by projection and $Q_{U_i}$ by restriction. Binary
cosets give pins and all left and right translations, so we can
translate each sort into its subgroup. It remains to check that the
quotient chains and sibling exchanges can be defined without assuming
access to arbitrary cosets of higher arity.

By the choice of the chain, equivalence modulo $N_j$ on $D$ is a
conjunction of coordinate tests $x_i^{-1}y_i\in K_i$, where each
$K_i$ is normal in $G$. These tests are binary subgroups of $G^2$.
They define quotient maps, pins and, with translations, the final
bijections. For a sibling exchange choose $b\in N_{j+1}\setminus N_j$.
Its graph is $y\equiv xb\bmod N_j$, using coordinatewise right
translations and the same tests.
\end{proof}

Whether every finite coset reduct on a $2$-group has such a
representative remains open.

\section{The role of unary predicates}\label{sec:unary}

The product construction uses unary predicates to test equality of
represented states and the graphs of the original maps. Could we
dispense with all unary predicates except pins? We first give an
obstruction, then classify the Boolean case and examine one way of
replacing predicates by maps.

\subsection{Symmetric majority forces Maltsev operations}
A symmetric majority is invariant under all permutations of its three inputs,
including on triples of distinct values. A Maltsev operation satisfies
$p(x,x,y)=p(y,x,x)=y$.

\begin{theorem}\label{sym}
If a functional template has no unary predicates other than pins
and admits a symmetric majority polymorphism, then it also admits
a Maltsev polymorphism.
\end{theorem}
\begin{proof}
Let $m$ be the symmetric majority. If a map $f$ has a pair $a,a'$ of siblings
and a singleton preimage $b$, then $m(a,a',b)$ must lie over $f(a)$ and be
fixed by the sibling involution. This is impossible. All maps are therefore
uniform. More generally, if a permutation $h$ commuting with $m$ exchanges a
sibling pair and fixes any point, the same computation is a contradiction.

We induct lexicographically on the numbers of sorts of each size,
starting with the largest size. The empty template is immediate. Identify sorts
connected by bijections by transporting along chosen paths. Retain all induced
permutations. At a sort $D$ of largest size, the only nonbijective incident
maps go out of $D$. Close the outgoing list under precomposition by the
group $G$ generated by the retained permutations on $D$ and include the corresponding conjugate exchanges.
All these maps still commute with $m$, and a solution for the expanded diagram
suffices. For maps with the same kernel include the bijections $f(x)\mapsto g(x)$
between their targets. They commute with $m$ by surjectivity.

\paragraph{Local squares.} For two outgoing maps $f,g$, the relation
$\{(f(x),g(x)):x\in D\}$ is rectangular by \cref{thm:rect} applied to the word
$f^{-1}g$. Indeed $m$ gives a $3$-edge operation by ignoring the first
argument. Counting each $x$ once, every vertex on either side has degree two
with multiplicity. A rectangular component is a doubled edge or a simple
square. In a square the exchanges for $f$ and $g$ act in the two different
directions. In a doubled edge they coincide. Thus the exchanges commute on $D$.

Let $B_f$ be the image sort of $f$. Map $B_f$ and $B_g$ to the set $J_{fg}$ of
these components. The majority descends since applying $m$ to three edges
produces an edge, and one can change one endpoint at a time along a path. On
$B_f$ the sibling map of the component projection is induced by the exchange of
$g$ on $D$, and conversely. Indeed, this exchange induces the
identity on a doubled edge and swaps the two $B_f$-vertices of a
square. It commutes with the majority on $B_f$ by surjectivity of
$f$. Hence a mixture of component types is impossible by
the first paragraph. For distinct kernels all components are squares and the
two new projections are uniformly two-to-one.

\paragraph{What the induction must preserve.} An operation on a smaller sort
prescribes one output value for each projection of an input triple. The task is
to lift these values to one state, equivariantly under all the retained
permutations. Two distinct kernels give uniqueness. With only one kernel a
choice remains, and compatibility with stabilizers is the relevant condition.

\paragraph{At least two kernels.} Delete $D$ and insert the smaller component
sorts and projections with their sibling exchanges for every pair of distinct
kernels. Apply induction. Lift the resulting Maltsev operation to $D$ by
prescribing its $f$- and $g$-coordinates for any two distinct kernels. The
prescribed values agree in $J_{fg}$ and determine a unique state by the square
property.

For a third distinct kernel $h$, the two maps from $B_h$ to $J_{hf}$ and
$J_{hg}$ separate its states. Otherwise the two maps identify the same pair of
$h$-fibers. Their union has four states, and $f,g,h$ induce the three different
matchings there. On a triple of distinct states of these four, the three
majority constraints force the output into each of the three different pairs
contained in the triple. Their intersection is empty
(\cref{fig:three-matchings}). This proves separation.
The lifted operation must therefore have its prescribed $h$-coordinate, by
agreement in both component sorts. Equal kernels are handled by the inserted
bijections. The Maltsev identities follow from uniqueness. For $\pi\in G$,
comparing the coordinates $f\pi,g\pi$ shows that the lift commutes with $\pi$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \offset/\col/\name/\pairs/\forced in
 {0/opBlueLink/f/{a/b,c/d}/{a,b},4.75/opGreenTitle/g/{a/c,b/d}/{a,c},9.5/opPurpleTitle/h/{a/d,b/c}/{b,c}}{
  \begin{scope}[xshift={\offset cm}]
  \foreach \x/\y/\a in {0/1.65/a,2.1/1.65/b,0/0/c}
    \node[v=opRed] (\a) at (\x,\y) {$\a$};
  \node[v=opGray] (d) at (2.1,0) {$d$};
  \foreach \u/\w in \pairs \draw[\col,line width=1.15pt] (\u)--(\w);
  \node at (1.05,2.35) {Fibers of $\name$};
  \node at (1.05,-.72) {$m(a,b,c)\in\{\forced\}$};
  \end{scope}}
\end{tikzpicture}
\caption{Three different matchings on the same four states.
Each map forces the majority of the three red states into the
unique fiber containing two of them. No state satisfies all three
requirements.}\label{fig:three-matchings}
\end{figure}

\paragraph{One kernel.} In this case $G$ preserves the common kernel, so insert
its induced permutations on $B_f$, delete $D$ and apply induction. For a triple
in $D$ the operation on $B_f$ prescribes its output fiber. If a group element
stabilizes the ordered input triple, it fixes this fiber setwise and fixes at
least one point of $D$. It cannot swap the fiber by the first paragraph. Choose
the output on one representative of each orbit of triples, respecting the
Maltsev identities where they apply, and transport by $G$. This is well-defined
and satisfies every required map.

\paragraph{No kernel.} If only permutations remain at $D$, take $p(x,y,z)=z$
for $x=y$ and $x$ otherwise. This completes the induction. Every lift preserves
singleton predicates by idempotence.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}\label{nand}
The pinned Boolean language with negation and $\mathrm{NAND}=\{00,01,10\}$ has
a connected functional representative with uniform maps and one extra
unary predicate. No functional template with pins alone is pp-equivalent to it.
\end{corollary}
\begin{proof}
Use a Boolean sort with negation and a four-element square with both
projections and their sibling flips. Mark the three NAND states by one unary
predicate. The square is a pp product and recovers NAND by projection. Boolean
majority acts coordinatewise and is symmetric. No Maltsev operation preserves
NAND, since applied to $10,00,01$ it gives $11$. Both conditions transfer under
pp-equivalence by the minor identities, contradicting \cref{sym} for any
proposed representative without extra predicates.
\end{proof}

NAND forbids the pair $11$. Negating either argument gives all
signed binary clauses, and conversely two such clauses define
negation. Thus the language is pp-equivalent to signed Boolean
$2$-SAT. In
particular, Theorems 1.5 and 1.6 of \cite{cover} exclude that pp-class for
residual graph-covering templates. The exclusion concerns pp-equivalence. It uses symmetry on
triples of distinct values, which the ordinary majority identities
leave unrestricted.

\subsection{Boolean templates}
\begin{theorem}\label{thm:boolean-representation}
For a pinned Boolean template with a $3$-edge polymorphism, the table
below specifies exactly when a pp-equivalent functional template
exists. We allow disconnected representatives. In each positive
entry one can choose uniform maps.
\begin{center}
\small\normalfont\begin{tabular}{@{}lcc@{}}
\toprule
Polymorphisms & With unary predicates & With pins only\\
\midrule
No majority & Yes & Yes\\
Majority and Maltsev & Yes & Yes\\
Majority, no Maltsev, no commutative binary & Yes & No\\
Majority, no Maltsev, commutative binary & No & No\\
\bottomrule
\end{tabular}
\end{center}

\end{theorem}
\begin{proof}
For the first row the algebraic part of \cref{xor} applies to any pinned
$3$-edge language. On two states the blocker must itself be the Boolean
parallelogram. Pinning gives parity. The edge operation preserving it is
necessarily $e(a,b,c,d)=a+b+c$ modulo two, by additivity and the three
identities. Hence ternary XOR preserves every basic relation. Each nonempty
relation is an affine coset and can be defined by linear equations. Apply \cref{groups}.

With majority, every relation is determined by its unary and binary
projections. To see this, induct on arity, lifting the three projections that
omit respectively the first, second and third coordinate, then combining the
witnesses by majority. With Maltsev, the binary projections are rectangular by
the three-corner argument. On two states these are products, equality or
disequality on their supports, giving a bijective presentation with pins.

It remains to consider majority without a Maltsev polymorphism.
If a commutative binary polymorphism $s$ exists, a double fiber is impossible in any
equivalent pinned functional template. Indeed $s(a,b)$ would be a fixed point
of the swap on the pair. Bijections alone admit the equality-pattern Maltsev
operation even with arbitrary unary predicates. If no commutative binary
polymorphism exists, all idempotent Boolean operations in the clone are self-dual.
A violation on a complementary pair of bit strings would give a binary minor
taking equal values on $01,10$. Thus negation is pp-definable by preservation.
Any basic relation can now be marked on a Boolean power by a unary predicate,
with coordinate projections factored by dropping bits and sibling flips
implemented by negation. \Cref{sym} settles the last column because Boolean
majority is symmetric.

\end{proof}

\subsection{Replacing a predicate by a conditional flip}
Theorem~\ref{pur} uses unary predicates even when the input has
none. Can we avoid introducing them in the first place?

\begin{conjecture}\label{conj:uniform}
Every connected functional template without unary predicates
that admits a $3$-edge polymorphism is pp-equivalent to a connected
$\{1,2\}$-functional template without unary predicates.
\end{conjecture}

By Theorem~1.6 of~\cite{cover}, this would realize every such
pp-equivalence class by a residual graph-covering template.
\Cref{nand} rules out removing arbitrary unary predicates, but its
example cannot refute the conjecture. The symmetric majority in
that example already precludes a mixed map by the proof of
\cref{sym}. In~\cite[Lemma~8.5]{cover} we eliminated mixed maps
arising from the phases of cycles. Here we study a more general
case where the source of each mixed map is used only by that map
and its sibling exchange.

\paragraph{A test for removing unary predicates.} There is a finite criterion
for one natural replacement. Let $M$ be the idempotent polymorphisms of a pinned template
and suppose a minor-preserving action by idempotent operations on a sort $D$ has been fixed. Write
$\xi(g)$ for this action. Given $U\subseteq D$ preserved by it, let $c$ be zero
on $U$ and one outside. Add the uniform projection $E=D\times\mathbb F_2\to D$,
the sibling flip and the permutation $(x,t)\mapsto(x,t+c(x))$. Existence of a
fixed lift under the latter defines $U$. The question is whether the specified
action extends through this gadget.

\begin{lemma}\label{lem:conditional-flip}
Let $H=\mathbb F_2^2$ act on $E$ by $\pi_{a,b}(x,t)=(x,t+a+b c(x))$. For each
$E$-indexed $h\in M$ put
\[
 u(h)=\xi(h)\big((x)_{(x,t)\in E}\big).
\]
The action extends by a minion homomorphism to the gadget above exactly when
\[
 h^{\pi_{a,b}}=h\quad\Longrightarrow\quad a+b c(u(h))=0
\]
for every $h$ and every $(a,b)\in H$. Here the superscript denotes substitution
of variables according to the given permutation.
\end{lemma}
\begin{proof}
Evaluate the proposed lift of $h$ on the list of all elements of $E$. The first
coordinate must be $u(h)$. Its output bit $\beta(h)$ must satisfy
\[
 \beta(h^{\pi_{a,b}})=\beta(h)+a+b c(u(h)).
\]
This proves necessity. Conversely $u$ is constant along each orbit. Choose a
bit for one representative per orbit and transport it by this equation. The
condition makes transport well-defined. On projection operations take the bit
of the projected element, which already satisfies the equation.
These projections are distinct whenever some sort has at least two
elements. If all sorts are singletons, the sole $E$-indexed operation
is fixed by the global flip, so the stated condition already fails. For arbitrary
$g$ and input tuple $\mathbf z$ of elements of $E$, use the $E$-indexed minor
$h=g^{\mathbf z}$ obtained by replacing argument $i$ by the variable indexed by
$z_i$. Return $(u(h),\beta(h))$. Composition of substitutions gives minor
compatibility. The orbit equation gives commutation with both flips, and the
projection choice gives idempotence.
\end{proof}
Thus a list of predicates can be eliminated by separate copies of the gadget if each passes
this test on the same action. For example, suppose there is a minor-preserving
assignment of additive Boolean operations $b_g$ with $b_g(1,\dots,1)=1$
and $c(\xi(g)(\mathbf x))=b_g(c(x_1),\dots,c(x_n))$. On the added
bit simply use $b_g$, since $b_g(\mathbf t+\mathbf c)=b_g(\mathbf
t)+b_g(\mathbf c)$. The criterion concerns this gadget and this lift only.
Failure leaves other constructions possible.

\subsection{Terminal mixed maps}\label{sec:terminal}

Start with a uniform base without unary predicates. Add a fresh
sort $X$, a mixed map $f\colon X\to D$ to a base sort, and $\tau_f$.
We call $f$ \emph{terminal} since these are the only maps using $X$.
Its singleton images form the set
\[
 S=\bigl\{d\in D:|f^{-1}(d)|=1\bigr\}.
\]
They are precisely the images of the fixed points of $\tau_f$.
We might try to replace $f$ by the conditional flip from
\cref{lem:conditional-flip} with $U=S$. There is a difficulty.
Composing the conditional flip with the sibling flip gives a
permutation whose fixed points project to $D\setminus S$.
The new gadget therefore tests both sides of the partition.

\paragraph{The extra condition on a lift.}
Let $M$ be the polymorphisms of a pinned functional template with
a double fiber, and fix a minion homomorphism $\xi$ from $M$ to
the polymorphisms of the pinned base. Say that $U\subseteq D$
\emph{passes the test} if for every $I$-indexed $h\in M$, every
involution $\pi$ of $I$ and every tuple $d\in D^I$,
\begin{equation}\label{eq:terminal-test}
 h^\pi=h,\qquad d_{\pi(i)}=d_i,\qquad
 d_i\in U\ \text{when }\pi(i)=i
 \quad\Longrightarrow\quad \xi(h)_D(d)\in U.
\end{equation}
For $\pi=\mathrm{id}$ this is ordinary preservation of $U$. On
a transposed pair the common input can lie anywhere in $D$.

\begin{lemma}\label{lem:terminal-test}
The action $\xi$ extends over $f$ and $\tau_f$ exactly when $S$
passes the test. It extends over the uniform gadget for $U$ exactly
when both $U$ and $D\setminus U$ pass.
\end{lemma}
\begin{proof}
For necessity lift the tuple $d$ to $x$ with
$x_{\pi(i)}=\tau_f(x_i)$. At fixed positions this uses the singleton
fibers. By minor compatibility the output is fixed by $\tau_f$,
so its image lies in $S$. Use the conditional flip and its product
with the sibling flip in the same argument for the uniform gadget.

Conversely, for each $X$-indexed $h$ choose a lift $v(h)$ of
$\xi(h)_D((f(x))_{x\in X})$ with
$v(h^{\tau_f})=\tau_f(v(h))$. The prescribed image is the same
on each orbit. On a two-element orbit choose one lift and transport
it. On a singleton orbit apply \eqref{eq:terminal-test} with
$\pi=\tau_f$ to obtain a singleton fiber. On projections take the
indexed element. As in \cref{lem:conditional-flip}, the value on
an arbitrary tuple $x$ is $v(h^x)$.

For the uniform gadget the two tests give the stabilizer conditions
of \cref{lem:conditional-flip} for the conditional flip and its
product with the sibling flip. The sibling flip alone cannot fix
an operation under substitution. Otherwise feed two siblings from
one double fiber of the source template into each transposed pair.
The output must lie in that fiber by idempotence on its image,
yet be fixed by its sibling exchange.
\end{proof}

\paragraph{An example.}
Take $D=\mathbb F_2^2$ with both coordinate projections to a
complemented bit sort and their sibling exchanges. Let $S=\{00\}$.
Ternary XOR on the base lifts to a Maltsev polymorphism on $X$.
Return the prescribed input whenever a Maltsev identity applies.
Otherwise take the unique lift over $00$, and over any other
output copy the bit of the first input in a double fiber, using
a fixed labeling of each double fiber. Such an input exists, and
the rule commutes with the sibling exchange.

A single uniform test on $S$ would make $D\setminus S$ pp-definable.
But the two projections force every Maltsev operation to satisfy
$m_D(01,11,10)=00$. Thus this replacement loses pp-equivalence.
Instead test the two coordinates separately. Their zero sets
intersect in $S$, and their one sets are sibling translates.
\Cref{fig:terminal-tests} illustrates the two choices.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \i/\name in {0/{One test on $S$},1/{First bit zero},2/{Second bit zero}}{
 \begin{scope}[xshift={5cm*\i}]
 \foreach \a/\b in {0/0,0/1,1/0,1/1}{
  \pgfmathtruncatemacro{\bad}{\i==0?max(\a,\b):(\i==1?\a:\b)}
  \ifnum\bad=1\def\shade{opRed}\else\def\shade{opGreen}\fi
  \node[v=\shade,minimum size=8mm] (v\a\b) at (1.7*\a,1.35*\b) {$\a\b$};}
 \draw[opGray,thick] (v00)--(v01)--(v11)--(v10)--(v00);
 \node at (.85,-.91) {\name};
 \end{scope}}
\end{tikzpicture}
\caption{Each conditional flip tests both the green and the red
set. On the left a Maltsev operation would send three red states
to the green state. The two green sets on the right intersect in
$S=\{00\}$, and their complements can be tested separately.}
\label{fig:terminal-tests}
\end{figure}

\paragraph{Distinguishing the two fiber sizes.}
As in \cref{sec:cuts}, an observation on $D$ is a surjection
$c\colon D\to\bits$ whose kernel is pp-definable with pins in the
original template. The
induced operation $h_c$ satisfies $c(h_D(d))=h_c(c(d))$, applying
$c$ coordinatewise on the right. Self-duality means that complementing
every input complements the output. This holds, for example, for
a projection onto a bit sort with complementation. It also holds
whenever the observation separates two endpoints reachable from
one state by the same word. To see this, transport the bit back
along that word, using only the states reachable by each prefix.
These sets are pp-definable with a pin at the start. Across a
forward step pull the bit back. Across a backward step it descends
if constant on each available fiber. Each transport retains the
same induced operations. Since the initial set is a singleton,
some descent must fail. On the witnessing double fiber the two bits
are opposite, and every pinned polymorphism preserves that fiber
and commutes with its exchange. This gives self-duality.
In particular, every observation on a sort with a full return
word is self-dual.

\begin{theorem}\label{thm:terminal-bits}
Let $\F$ be a connected positive functional template without unary
predicates in which all mixed maps are terminal. Suppose that for
each such map $f\colon X\to D$ a family of Boolean observations on
$D$ separates every singleton image from every double image.
Assume each observation induces a self-dual Boolean operation for
every polymorphism of $\F\pin$. Then \cref{conj:uniform} holds
for $\F$.
\end{theorem}

\begin{proof}
Work with pins. Restrict $M=\Pol(\F\pin)$ to the uniform base.
By \cref{lem:terminal-test}, it suffices to write each $S$ as an
intersection of sets $U$ for which both sides pass the test.
Indeed, we can then lift the restriction simultaneously to the
uniform gadgets for all these sets. Conversely the new action on
the base passes the test for each intersection and so lifts to
all original terminal sorts. These two minion homomorphisms give
pp-equivalence by \cref{sec:representation}.

Fix $d\notin S$. Choose a minimal list of observations whose joint
value at $d$ occurs nowhere in $S$. Complement individual bits so
that this value is zero. For the resulting map $c\colon D\to\bits^k$
put
\[
 L=c(D),\qquad R=c(S),\qquad U=c^{-1}(R).
\]
We have $S\subseteq U$, $d\notin U$, and every unit vector $u_i$
belongs to $R$ by minimality. The set $U$ passes the test. In
\eqref{eq:terminal-test} replace each fixed input by a member of
$S$ with the same bits. The output bits do not change and the new
output lies in $S$.

\paragraph{The possible relations.}
For $k\le2$, either $L\setminus R=\{0\}$ or $L$ is the full cube
and $R$ is disequality. For $k\ge3$ we show that $L$ is the full
cube and $R$ consists of its odd-weight vectors. Fix a $3$-edge
polymorphism and write $e_i$ for its induced operation on bit $i$.
For distinct $i,j,l$, apply these operations to
$(u_j,u_j,u_i,u_l)$ and $(u_j,u_i,u_j,u_l)$. All coordinates except
$i$ vanish by the edge identities. Since zero is forbidden,
\[
 e_i(0,0,1,0)=e_i(0,1,0,0)=1.
\]
Put $t_i(x,y,z)=e_i(x,y,z,x)$. No $u_j+u_l$ belongs to $R$,
since applying $t$ to $(u_j+u_l,u_j,u_l)$ would give zero by
self-duality. Applying $t$ to $(u_i,u_j,u_l)$ therefore forces
$t_i(1,0,0)=1$. By idempotence and self-duality each $t_i$ is
ternary XOR. Thus $R$ contains all odd-weight vectors. An even
vector $v\in R$ would give zero by combining $v,u_i,v+u_i$.
Since $L$ also contains zero, closure under ternary XOR gives
the full cube.

\paragraph{The complementary test.}
If $L\setminus R=\{0\}$, suppose a test on $D\setminus U$ gives
output bit $i$ equal to one. Replace each input vector by $0$ or
$u_i$, complementing bit $i$ and setting every other bit to zero.
Choose equal lifts within each transposed pair. The fixed positions
now project to $u_i$, yet the output projects to zero, contradicting
the test for $U$. In the full cube with odd parity, complement one
coordinate of every input, again taking equal lifts on pairs.
Self-duality flips the same output coordinate. This exchanges the
two tests and proves the complementary one.

Intersecting over $d\notin S$ gives $S$. The terminal sorts cannot
connect distinct base components and every new state projects to
the base. Thus connectedness is preserved and we can drop the pins
by \cref{sec:pins}.
\end{proof}

\subsection{Testing a bound on the sort sizes}\label{sec:sort-bound}

Suppose we want to replace the mixed maps in \cref{conj:uniform}
and are willing to change the representation of every sort.
Can we at least test whether sorts of size at most $b$ suffice?
We impose no bound on the number of sorts or maps in the
representation. We show that for each $b$ a single finite template
contains all the candidates we need.

\begin{theorem}\label{thm:sort-bound}
Given a finite relational template $\mathcal A$ with nonempty basic
relations and an integer $b\ge1$, one can decide whether $\mathcal A$
is pp-equivalent to a $\{1,2\}$-functional template with every sort
of size at most $b$. One can also require the representative to be
connected. In either case a successful test gives a representative.
\end{theorem}

\begin{proof}
We allow $\mathcal A$ to have several sorts and to omit pins.
Write $T_I$ for its $I$-indexed polymorphisms and $p_i$ for the
projection onto argument $i$. We use the notation for minors
from \cref{sec:pp-constructions}.

\paragraph{The candidate template $\mathcal U_b$.}
For $D=[j]$ with $1\le j\le b$, take a separate copy of $D$ for
each labeling
\[
  \lambda\colon T_D\to D,\qquad \lambda(p_i)=i\quad (i\in D).
\]
The label records the value of the proposed operation on the list
of all elements of $D$. This one value per operation determines all
other values by taking minors.
Between sorts $(D,\lambda)$ and $(E,\mu)$ include every bijection
or uniformly two-to-one map $f\colon D\to E$ satisfying
\[
 \mu(t^f)=f(\lambda(t))\qquad (t\in T_D).
\]
For a two-to-one map require also that $\tau_f$ passes the same
test on $(D,\lambda)$. All such exchanges are already included
among the bijections. Add no unary predicates.

The template $\mathcal A$ always pp-constructs $\mathcal U_b$.
Indeed, for $t\in T_I$ and a tuple $a\colon I\to D$, put
\[
 \xi(t)_{(D,\lambda)}(a)=\lambda(t^a).
\]
This respects minors by composition. The test on $f$ applied to
$t^a$ says exactly that the operations commute with $f$. Thus
$\xi$ is a minion homomorphism.

\paragraph{Why one candidate suffices.}
Suppose $\F$ is a representative within the bound. By
\cref{cor:components} we can pass to its core, retaining all fibers
over the remaining states. A minion homomorphism
$\eta\colon\Pol(\mathcal A)\to\Pol(\F)$ sends the unary identity
to an automorphism of $\F$. Postcompose all images with its inverse,
so $\eta$ sends projections to projections.

Relabel each sort of $\F$ as $D=[j]$ and set
$\lambda(t)=\eta(t)_D((i)_{i\in D})$. Every map of $\F$ passes
the test by commutation with $\eta(t)$ and compatibility with
minors. Thus every sort and map of $\F$ occurs in $\mathcal U_b$.
If two sorts receive the same labeling, copy the operation on
that sort of $\mathcal U_b$ to both. This restricts polymorphisms
of $\mathcal U_b$ to polymorphisms of $\F$ and respects minors.
Consequently $\mathcal U_b$ pp-constructs $\F$ and hence
$\mathcal A$. It suffices to test this last pp-construction.

\paragraph{Connected representatives.}
Form the undirected graph on the sorts of $\mathcal U_b$ joining
sorts linked by a map. Test each component separately, keeping all
its sorts in full and requiring its state graph to be connected.
If $\F$ is connected, its image lies in one state component and
contains a whole sort. Along any incident map, in either direction,
the component then contains the entire neighboring sort by
surjectivity. Hence this component of sorts passes the connectivity
test. The two minion maps above work with this component alone.

\paragraph{The finite test.}
For a candidate $\mathcal U$, write $M_I$ for its $I$-indexed
polymorphisms. For every sort $A$ of $\mathcal A$ and $s\in M_A$
introduce a variable $z_{A,s}$ of sort $A$. For each basic relation
$R\subseteq A_1\times\cdots\times A_r$ with coordinate projections
$\pi_j\colon R\to A_j$, impose
\[
  \bigl(z_{A_1,t^{\pi_1}},\ldots,z_{A_r,t^{\pi_r}}\bigr)\in R
       \qquad (t\in M_R).
\]
This finite instance is precisely the test from
\cref{sec:pp-constructions}. A solution sends $s\in M_I$ to the
operation with value $z_{A,s^a}$ on $a\colon I\to A$. For a list of
rows $h\colon I\to R$ the constraint for $t=s^h$ gives preservation
of $R$. Conversely, evaluate a minion image of $s\in M_A$ on the
list of elements of $A$ to obtain the labels $z_{A,s}$.
\end{proof}

Trying $b=1,2,\ldots$ gives the smallest possible maximum sort size
whenever a representative exists. This applies in particular to
arbitrary coset reducts in \cref{sec:cosets}. The test gives no
stopping rule when there is no representative.

\section{Applications to graph covering}\label{sec:cover}

For graph covering, we can use the algebraic criterion in two ways.
It gives a complete algorithm for deciding which branch a target
belongs to. It also gives necessary conditions that can be read
directly from the graph. In particular we can sometimes certify
hardness by drawing two short walks with a common endpoint.

\subsection{From a graph to a functional template}

A covering projection $G\covers H$ is a homomorphism inducing a
bijection of the incident darts at each vertex with those at its
image. A dart is one incidence of an edge, so a loop contributes two.
We allow parallel edges, loops, vertex and edge colors and both
directed and undirected edges. A projection preserves colors,
directions and the pairing of the two darts of each edge. We exclude
semi-edges and assume that $H$ is connected. We recall the results from~\cite{cover} that
we use.

\paragraph{Reduction.}
The $2$-core is the maximal subgraph of minimum degree at least two.
If it is empty or a cycle, the target lies on the positive branch.
Otherwise encode each attached rooted tree by a vertex color and
suppress maximal paths through degree-two vertices. Their words of
colors and directions give new edge colors, with an orientation when
the two readings differ. This gives an equivalent colored target
of minimum degree at least three. In the rest of the section $H$
denotes this reduced target unless specified otherwise.

\paragraph{Refinement.}
Start with the vertex colors and repeatedly separate vertices according
to their numbers of incidences of each color and direction into each
current class. In the stable partition write $V_A$ for the vertices
in class $A$. A dart type $\alpha$ specifies the starting class $A$,
the ending class $B$, the edge color and direction at departure.
Reversing the dart gives type $\bar\alpha$. The corresponding edge
type has multiplicities $k,\ell$, the respective numbers of these
darts at a vertex of $A$ and $B$. Order them so that $k\ge\ell$.
When the two types coincide these numbers are the same.

\paragraph{Local hardness.}
If some vertex has three darts of the same type leading to at least
two distinct neighbors, then $\Cover{H}$ is $\NP$-complete
by Theorem~1.3 of~\cite{cover}.
The other targets are \emph{residual}. The remaining possibilities
are bijections of vertex sets, possibly repeated in parallel,
two-to-one projections with their reverse relations, and types of
multiplicity two at both ends.

\paragraph{The algebraic input.}
In~\cite{cover} every template includes an empty unary relation
$U_\emptyset$ to encode immediate rejection. We keep this convention
for reductions between decision problems. When comparing templates
up to pp-equivalence, we omit empty relations on both sides as in
\cref{sec:pp-constructions}. This distinction matters even for a
singleton sort with just the identity map, where every conjunction
of equations is satisfiable.

Theorems~1.2 and~1.5 of~\cite{cover} give, for every residual $H$,
a polynomial-size $\{1,2\}$-functional template $\F_H$ with connected
state graph such that
\[
  \Cover{H}\ \equiv_{\mathrm m}^{\mathrm p}\
  \CSP(\Gamma_H)\ \equiv_{\mathrm m}^{\mathrm p}\ \CSP(\F_H\pin).
\]
Here $\Gamma_H$ is the CSP encoding of covering projections and the
second equivalence follows from the pp-constructions in that paper.
The template $\F_H$ can be computed in polynomial time in $H$.
Its vertex sorts store possible images of vertices. Auxiliary phase
sorts record how a cycle is traversed, with maps evaluating its vertex
at successive offsets. We recall the relevant details below.

\begin{corollary}\label{cor:cover}
For a residual target $H$, if $\F_H$ admits a $3$-edge polymorphism
then $\Cover{H}$ is polynomial-time solvable. Otherwise it is
$\NP$-complete. The branch and, in the positive case, an operation
can be computed in polynomial time in the size of $H$.
\end{corollary}
\begin{proof}
Apply \cref{thm:functional,thm:recognition} to the explicit template
above. The reductions transfer solvability and hardness for fixed $H$.
To recognize the branch we need only construct the template, without
executing either reduction on a covering instance.
\end{proof}

\paragraph{Realizing group constraints by graph covering.}
For every finite $2$-group $G$, each of $\mathsf{Cos}(G)$ and
$\mathsf{Sub}_*(G)$ is pp-equivalent to $\Gamma_H$ for some
connected simple uncolored graph $H$ with residual reduction.
Apply the graph realization theorem~\cite[Theorem~1.6]{cover} to
the connected templates of \cref{thm:cosets}.

All these covering problems are tractable. By
\cref{cor:coset-singleton} and the transfer of palette symmetries
in \cref{sec:dihedral}, $\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$
solves $\CSP(\Gamma_H)$ exactly when $G$ is abelian. In particular,
for $\mathsf{Sub}_*(D_4)$ we recover the example of
\cref{thm:dihedral} up to pp-equivalence. For nonabelian $G$ it
remains open whether a failing instance can be obtained directly
by encoding an input graph.

\subsection{Rectangles in the target graph}\label{sec:walks}

For a sequence of compatible dart types
$w=\alpha_1\cdots\alpha_t$ write $N_w(x)$ for the set of endpoints
of walks from $x$ following those types in order. At each step we may
use any dart of the specified type, including a return along the last
edge if its paired dart has the required type. These are sets of
vertices, so several walks to the same vertex give just one element.
Write $m_w(x,y)$ for the number of such walks to $y$, counting dart
choices separately.

\begin{corollary}[Walk rectangles]\label{cor:walks}
Let $H$ be a reduced target on the positive branch. For every word
$w$ of dart types and every two starting vertices $x,x'$ of its
initial class, either $N_w(x)$ and $N_w(x')$ are disjoint or
\[
 N_w(x)=N_w(x')\qquad\text{and}\qquad
 m_w(x,y)=m_w(x',y)\quad\text{for every }y.
\]
Thus three reachable corners and one missing corner certify
$\NP$-completeness of $\Cover{H}$.
\end{corollary}

\begin{proof}
We explain why a uniform dart step is realized by a word of the maps
in the particular construction of $\F_H$ in Sections~7 and~8
of~\cite{cover}. Abstract complexity equivalence alone would not
identify these walks.

First consider the vertex sorts in the normalized graph of that
construction. Outside the selected cycle systems, a type leading to
one neighbor in both directions gives a bijection. Repeating an edge
in parallel does not change the distribution of its endpoint.
An explicit projection gives a map in one direction and a uniform
choice of one of its two preimages in the other.

For a cycle system, a phase $z$ records a traversal from a dart of a
fixed starting type. Write $e_i(z)$ for the vertex at offset $i$.
The shift by one period of the dart-type pattern is a permutation,
so each $e_i$ is a composition of shifts and one of the stored
evaluations. A step at offset $i$ first chooses a phase backwards
under $e_i$ and then evaluates $e_{i+1}$. A step in the other
direction uses $e_{i-1}$ instead.

For example, on an undirected cycle of length $n\ge3$ label
a phase by $(v,\varepsilon)$ with $\varepsilon\in\{+1,-1\}$.
Then $e_0(v,\varepsilon)=v$ and
$e_1(v,\varepsilon)=v+\varepsilon$ modulo $n$. The word
$e_0^{-1}e_1$ reaches the two neighbors with probability one half
each. Concatenating this word with itself makes a \emph{new}
choice of direction at the middle vertex. In particular it allows
an immediate return. Using $e_0^{-1}e_2$ instead would keep the
same traversal for two steps and would represent a different walk.

In general, before compression each dart of the given
departure type at the starting vertex specifies exactly one such
phase, by following the traversal backwards to the anchor. When the
two incidences of the cycle have different types, the chosen offset
and direction select the required one. When the departure type is
the same, there are two choices. Compression identifies phases only
if their entire vertex sequences agree. If the two choices coalesce,
both lead to the same neighbor, and the endpoint law is unchanged.
Restoring the original phases on mixed providers also keeps this law.
This accounts for types used in a cycle system, including the case
where the incoming and outgoing copies of a directed type are split.

Finally, matching contraction identifies each old class bijectively
with the contracted class. A contracted matching is the identity in
these labels. All remaining types remember their original ends.
Splitting a class introduces copies joined by bijective matchings.
Fix one copy for each original class, and use the matching paths
to enter and leave the copy used by each step. These extra bijections
make consecutive steps composable without affecting the choices.

Thus the random walk for $w$ is a word walk of $\F_H$ between the
chosen vertex sorts. Its probability of reaching $y$ from $x$ is
\[
 \Pr_x[Y=y]=\frac{m_w(x,y)}{k_1\cdots k_t},
\]
where $k_i$ is the number of darts of type $\alpha_i$ at each vertex
of its starting class. The denominator is independent of $x$.
\Cref{thm:rect} proves both assertions. Failure excludes the positive
branch, and the other branch gives $\NP$-completeness.
\end{proof}

\begin{corollary}[Simple graphs]\label{cor:simple}
Let $H$ be a connected simple uncolored graph of minimum degree at
least three on the positive branch. Between any two distinct degree
refinement classes the edges form a disjoint union of complete
bipartite graphs, apart from isolated vertices. Inside each class
every nontrivial connected component is also complete bipartite.
In particular, an induced four-vertex path inside one class, or in
the bipartite graph between two classes, certifies $\NP$-completeness.
\end{corollary}
\begin{proof}
For distinct classes use the one-step relation in \cref{cor:walks}.
Within a class, group nonisolated vertices by their open neighborhoods.
Vertices sharing a neighbor have equal neighborhoods. Hence every
even walk has endpoints with the same neighborhood. Adjacent vertices
cannot have equal open neighborhoods in a loopless graph. There is
therefore no odd cycle, and all vertices on each side of a connected
component have the same neighborhood. The component is complete
bipartite. An induced path of length three supplies the three corners
and the missing fourth (\cref{fig:one}).
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p in {0,1,2}{
 \begin{scope}[xshift={5cm*\p}]
 \foreach \i/\j/\name/\lab in {0/1/a/x,0/0/b/{x'},1/1/c/y,1/0/d/{y'}}{
 \ifnum\p=2\def\co{opPurple}\else\ifnum\i=0\def\co{opRed}\else\def\co{opGreen}\fi\fi
 \node[v=\co] (\name) at (2.4*\i,1.8*\j) {$\lab$};}
 \draw[opBlueLink,thick] (a)--(c)--(b)--(d);
 \ifnum\p=0 \draw[opBlueLink,thick] (a)--(d);
 \else\draw[opRedTitle,dashed,thick] (a)--(d);\fi
 \node at (1.2,-.8) {\ifcase\p Complete rectangle\or Two classes\or One class\fi};
 \end{scope}}
\end{tikzpicture}
\caption{A one-step obstruction. In the middle and on the right the
two starts share $y$, but only $x'$ can reach $y'$. The dashed edge
is absent. Vertex colors indicate refinement classes.}\label{fig:one}
\end{figure}

For a residual simple graph, the one-step test further limits the
possibilities. A nontrivial component with degree two on both sides
must be a four-cycle. A component with degrees two and one is a
two-edge star. The other possibility is a single edge. Longer words
can detect incompatible arrangements of these components.

\begin{corollary}\label{cor:powers}
Under the hypotheses of \cref{cor:walks}, a uniform walk of prescribed
dart types from a fixed starting vertex is uniform on its endpoint set.
The size of this set is a power of two.
\end{corollary}
\begin{proof}
In a nonempty rectangle of reachable pairs, \cref{cor:walks} gives
identical rows of counts. Reversing the word and pairing every dart
with its reverse gives identical columns as well. Hence all entries
in the rectangle are equal. Each step on a residual target has either
a forced endpoint or a choice between two equally likely endpoints.
Thus every endpoint probability is a dyadic rational. Since the common
nonzero probability is the reciprocal of the number of endpoints,
this number is a power of two.
\end{proof}

\subsection{Two squares and a matching}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \i/\x/\y in {1/.94/2.1,2/.94/.6,3/-.94/.6,4/-.94/2.1,
                         5/.94/-.6,6/.94/-2.1,7/-.94/-2.1,8/-.94/-.6}
 \node[v=opGray] (v\i) at (\x,\y) {$\i$};
\draw[opBlueLink,very thick] (v1)--(v2)--(v3)--(v4)--(v1)
                     (v5)--(v6)--(v7)--(v8)--(v5);
\draw[opRedTitle,very thick] (v1) to[bend right=48] (v4)
 (v5)--(v7) (v2) to[out=-32,in=32] (v6) (v3)--(v8);
\begin{scope}[xshift=3.25cm]
\foreach \i in {0,1,2,3}{
 \node at (2.4*\i,1.95) {\ifcase\i Start\or Blue\or Red\or Blue\fi};}
\foreach \y/\a/\b/\c/\d in {1/1/{2,4}/{6,1}/{5,7,2,4},
 -1/2/{1,3}/{4,8}/{3,1,7,5}}{
 \node[v=opGray] (a) at (0,\y) {$\a$};
 \node[fill=opBlueBG!60,draw=opBlue,ellipse] (b) at (2.4,\y) {$\{\b\}$};
 \node[fill=opRedBG!65,draw=opRed,ellipse] (c) at (4.8,\y) {$\{\c\}$};
 \node[fill=opBlueBG!60,draw=opBlue,ellipse] (d) at (7.2,\y) {$\{\d\}$};
 \draw[arr=opBlueLink] (a)--(b);\draw[arr=opRedTitle] (b)--(c);
 \draw[arr=opBlueLink] (c)--(d);}
\node at (3.7,-2.05) {Common endpoints $\{5,7\}$};
\end{scope}
\end{tikzpicture}
\caption{A three-step obstruction in $H_{2b}$. Every individual
color relation is rectangular. The two walks have overlapping but
different sets of endpoints.}\label{fig:tesar}
\end{figure}

Consider the target $H_{2b}$ from Tesa\v{r}'s classification of
two blue four-cycles with a red perfect matching~\cite{tesar-thesis}.
One red edge joins adjacent vertices of the first cycle, one joins
opposite vertices of the second, and two join the cycles
(\cref{fig:tesar}). All vertices have the same colored degrees,
so they remain in one class. The matching is a bijection and the
two squares are complete bipartite, so each color separately passes
the rectangle test.

After a blue, a red and a blue step, vertex $1$ can reach $2,4,5,7$
and vertex $2$ can reach $1,3,5,7$. The two sets share $5$ and $7$
but differ at $4$. By \cref{cor:walks}, $\Cover{H_{2b}}$ is
$\NP$-complete. This argument uses only the placement of the matching
relative to the two bipartitions.

\paragraph{A tractable arrangement.}
What changes if the matching joins opposite vertices in \emph{both}
squares? Consider $H_{2a}$ in \cref{fig:square-bits}. Keep the bottom
diagonal, and in the top square replace the matching edge $14$ by
$13$. The two edges between squares now join $2$ to $6$ and $4$ to
$8$. We recover the positive case of Tesa\v{r}'s classification
directly by labeling the vertices with three bits.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[font=\small]
\foreach \p in {0,1}{
 \begin{scope}[xshift={7.1cm*\p}]
 \foreach \i/\x/\y/\a in {1/1.26/2.42/000,2/1.26/.68/010,
 3/-1.26/.68/001,4/-1.26/2.42/011,5/1.26/-.68/100,6/1.26/-2.42/110,
 7/-1.26/-2.42/101,8/-1.26/-.68/111}
  \node[v=opGray,minimum size=8.7mm] (v\i) at (\x,\y)
   {\ifnum\p=0 $\i$\else $\a$\fi};
 \draw[opBlueLink,very thick] (v1)--(v2)--(v3)--(v4)--(v1)
                            (v5)--(v6)--(v7)--(v8)--(v5);
 \draw[opRedTitle,very thick] (v1)--(v3) (v5)--(v7)
 (v2) to[out=-32,in=32] (v6) (v4) to[out=-148,in=148] (v8);
 \ifnum\p=1
 \node[anchor=west] at (2.12,1.55) {$a=0$};
 \node[anchor=west] at (2.12,-1.55) {$a=1$};
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{Two labelings of $H_{2a}$. In the bit labeling $abc$, blue
edges keep $a$ and change $b$. Red edges flip $c$ on the diagonals
and $a$ between squares.}\label{fig:square-bits}
\end{figure}

Write a state as $(a,b,c)$. The bit $a$ chooses the square, $b$
chooses a side of its bipartition, and $c$ distinguishes opposite
vertices on that side. The two blue neighbors of $(a,b,c)$ are
$(a,1-b,0)$ and $(a,1-b,1)$. The red neighbor is
\[
  (a,b,c)\longmapsto (a\oplus b,\ b,\ c\oplus 1\oplus b).
\]
Indeed, when $b=0$ the matching flips the last bit inside one square.
When $b=1$ it switches squares and keeps the last bit.

First check that all input edges are undirected and red or blue,
that vertex colors agree with the target and that each vertex has
two blue darts and one red dart. Attach three Boolean variables $a_u,b_u,c_u$ to each vertex $u$.
Use the displayed affine equations on each red edge. At each $u$
whose blue darts lead to $v,w$, require
\[
 a_v=a_w=a_u,\qquad b_v=b_w=1-b_u,\qquad c_v\oplus c_w=1.
\]
These equations say exactly that the two blue darts reach the two
different blue neighbors of the chosen image. As the target is simple,
the vertex images determine the edge images. We obtain a covering
projection precisely when this linear system over $\Z_2$ is consistent.

The contrast with $H_{2b}$ is instructive. In $H_{2a}$ the bit $b$
alone tells us whether a red edge switches squares. The two blue
neighbors of any start have the same $b$ and thus agree on this
decision. In $H_{2b}$ the blue neighbors $2,4$ of vertex $1$ make
different decisions. The last blue step then exposes the overlapping
sets of \cref{fig:tesar}.

\subsection{A cycle with a loop at each vertex}

Let $H_n$ consist of an undirected red cycle of length $n$ and a blue
undirected loop at every vertex (\cref{fig:red}). A cycle of length one is a loop and
a cycle of length two is a pair of parallel edges. Every vertex has
two darts of each color, so there is just one refinement class.

\begin{proposition}\label{prop:cycle}
The problem $\Cover{H_n}$ is polynomial-time solvable for
$n\in\{1,2,4\}$ and $\NP$-complete for every other $n$.
\end{proposition}
\begin{proof}
Number the vertices by $\Z_n$. For $n\ge3$ the sets of red neighbors
of $0$ and $2$ are
\[
 \{-1,1\}\qquad\text{and}\qquad\{1,3\}
 \quad\text{in }\Z_n.
\]
They intersect, and equality requires $-1=3$ modulo $n$. Thus
\cref{cor:walks} proves hardness except for $n=4$.

For the other direction first check that the input has the required
colors, undirected edges and degree two in each color. Both colors
then form unions of cycles. Images on a blue cycle must be constant,
and any constant image works by traversing the target loop consistently.
For $n=1$ the same holds in red. For $n=2$ introduce a bit at each
vertex, require equality on blue edges and opposite bits on red edges.
Every red cycle then has even length, and its edges can be sent
alternately to the two parallel edges.

For $n=4$ write a vertex as $(a,b)\in\Z_2^2$ representing $a+2b$.
Red neighbors have opposite first bit, and both choices of second
bit occur. Put a pair $(a_u,b_u)$ at every input vertex $u$. Equate
both bits across every blue edge. For every red edge $uv$ and every
vertex $u$ whose two red darts lead to $v,w$, respectively, impose
\[
 a_u+a_v=1,\qquad b_v+b_w=1\qquad\text{over }\Z_2.
\]
The two red neighbors of $u$ now map bijectively to the two red
neighbors of its image. Conversely a covering projection satisfies
all these equations. This is a linear system over $\Z_2$.
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \n/\xx in {3/0,4/5,5/10}{
 \begin{scope}[xshift={\xx cm}]
 \pgfmathtruncatemacro{\last}{\n-1}
 \foreach \i in {0,...,\last}{
 \pgfmathsetmacro{\a}{90-360*\i/\n}
 \coordinate (x\i) at (\a:1.04);
 \draw[opBlueLink,thick] (x\i) .. controls +({\a+32}:.98) and +({\a-32}:.98) .. (x\i);}
 \draw[opRedTitle,very thick] (x0) \foreach \i in {1,...,\last}{--(x\i)} --cycle;
 \foreach \i in {0,...,\last}\node[v=opPurple] at (x\i) {$\i$};
 \node at (0,-2.36) {\ifnum\n=4 $\PP$\else $\NP$-complete\fi};
 \end{scope}}
\end{tikzpicture}
\caption{Red cycles with blue loops. Vertices $0$ and $2$ share the
red neighbor $1$. Their other red neighbors coincide only in the
middle example.}\label{fig:red}
\end{figure}

The hardness argument tolerates other edge types. In any reduced
target, a component of a single undirected internal dart type that
is a simple cycle of length three or at least five gives the same
obstruction. The vertices must still lie in one refinement class.
Adding edges that distinguish them can invalidate the argument.

\subsection{The lower bound for recognition}

Let $\rec$ ask whether a given connected target lies on the positive
branch. We reduce from discreteness of stable color refinement on
vertex-colored simple graphs. This problem is $\PP$-hard by Arvind
et al.~\cite[Theorem~22]{color}. The idea is to turn a class of size
at least two into a class of size at least four. A single hub (\cref{fig:hub}) then
witnesses the local hardness condition.

\begin{proof}[Proof of \cref{thm:target}]
Pruning, suppression and refinement all take polynomial time. We test the
local hardness condition by counting darts and distinct neighbors
of each type at each vertex. Together with
\cref{cor:cover} this proves the upper bound.

For hardness let $X$ be a vertex-colored simple graph on $n\ge3$
vertices. Take two copies $L,R$ of $X$, a hub $s$, and one new vertex
$t_{uv}$ for every pair $(u,v)\in V(X)^2$. Join $t_{uv}$ to $u_L$,
$v_R$ and $s$. Give the copy vertices tags recording their side and
original color. Use two further distinct tags for the hub and the
tuple vertices. Call this tagged graph $J$.

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[font=\small]
\node[v=opPurple] (s) at (0,0) {$s$};
\foreach \i/\x/\y in {0/-2.7/1.6,1/2.7/-1.6}{
 \node[v=opRed,minimum size=8mm] (l\i) at (\x,\y) {$u_{\i}$};
 \node[v=opGreen,minimum size=8mm] (r\i) at (-\x,\y) {$v_{\i}$};}
\foreach \i/\j/\x/\y in {0/0/0/1.6,0/1/-2.7/0,1/0/2.7/0,1/1/0/-1.6}{
 \node[v=opBlue,minimum size=8mm] (t\i\j) at (\x,\y) {$t_{\i\j}$};
 \draw[opGray,thick] (l\i)--(t\i\j)--(r\j);
 \draw[opPurpleTitle,thick] (s)--(t\i\j);}
\end{tikzpicture}
\caption{Two vertices of a stable class on each side give four tuple
vertices in the same class. The hub has four incidences into this
cell, with just one back at each tuple vertex. Only the displayed
pairs and their incidences are shown.}\label{fig:hub}
\end{figure}

To remove the tags, attach to each vertex a private pendant path
whose length encodes its tag. Use distinct positive lengths at most
$2n+2$, indexing each original color by its first occurrence. Output
the resulting uncolored graph. It is connected and simple. Every
vertex of $J$ has degree at least three before attaching paths.
Consequently reduction removes exactly the pendant paths and
recovers $J$ with its tags as vertex colors. The construction uses
only logarithmic space, since copy indices, pairs, first occurrences
and path positions can be enumerated with a constant number of
logarithmic counters. Smaller inputs can be decided directly and
mapped to fixed yes or no instances.

If the stable partition of $X$ is discrete, so is that of $J$.
Indeed its restriction to either tagged copy is equitable for that
copy and refines the original coloring. The two copy neighbors then
distinguish each tuple vertex and the hub is alone. Between singleton
classes of a simple graph all nonempty relations are matchings.
Thus the target is positive by the bijective case of~\cite[Section~8]{cover}.
Equivalently, on each sort a common equality-pattern selector
commutes with all bijections.

If $X$ has a stable class $S$ of size at least two, take the following
equitable partition of $J$. On each side use the stable classes of
$X$, keep $s$ alone, and group the tuples into the product cells
$A\times B$ of stable classes. Each $u_L$ with $u\in A$ has exactly
$|B|$ neighbors in the corresponding tuple cell, and each $v_R$ with
$v\in B$ has $|A|$. The three classes of neighbors of a tuple are
determined by its cell. This proves equitability. Stable refinement
therefore keeps the $|S|^2$ vertices of $S\times S$ together.
At the hub, at least four darts of the same type lead to distinct
vertices of this class. Thus the local hardness condition holds
and the output is negative. This completes the logspace reduction.
\end{proof}

\section{Conclusions and open problems}\label{sec:conclusions}

A single pair of siblings can witness two different obstructions. When a pinned functional template has no $3$-edge
polymorphism, one double fiber already supports all signed Boolean
clauses of length three. On the tractable branch, if local consistency
fails, one double fiber supports addition modulo two. In both cases
the two Boolean values come from a single map, although the gadgets
that distinguish them may use the entire template.

\paragraph{Eliminating mixed fibers.}
Can every connected positive functional template without unary
predicates be represented, up to pp-equivalence, by a connected
$\{1,2\}$-functional template without unary predicates
(\cref{conj:uniform})? A positive answer would realize all these
problems by residual graph targets. Even the case of one terminal
mixed map remains open when the observations in
\cref{thm:terminal-bits} fail to distinguish its two fiber sizes.

\Needspace{6\baselineskip}
\paragraph{Recognizing tractability.}
Our proof of $\PP$-hardness for graph targets uses a vertex satisfying
the local hardness condition. Is recognition still $\PP$-complete
when the target is promised to be residual? What is the complexity
of recognizing a $3$-edge polymorphism directly from functional map
tables under logspace reductions?

\paragraph{Majority and Maltsev operations.}
We can search for either operation in polynomial time.
\Cref{sym} shows that without unary predicates other than pins,
a symmetric majority implies a Maltsev operation. Yet even a
connected template without unary predicates can admit a $3$-edge
operation and neither of these two operations
(\cref{prop:separation}). Can we characterize each case directly
from the maps and their fibers?

\paragraph{Walks with prescribed returns.}
The example in \cref{prop:walk-counterexample} also gives a residual
target for which the walk test misses hardness. In the colored
realization of~\cite[Section~8]{cover}, each dart type follows a map
or its reverse, or acts as the identity. Parallel copies of a
bijection do not change the endpoint distribution. Thus every dart
word passes the test, yet covering this target is $\NP$-complete.
Can we obtain a complete test by allowing a walk to revisit specified
earlier vertices?

\paragraph{Local exchanges and larger fibers.}
The dichotomy needs only a pp-defined exchange on each double fiber,
whereas uniform lifting in \cref{lem:lifts} uses one simultaneous
exchange. Can we extend the recognition algorithm to partial maps
when the local exchange gadgets are supplied? For a uniformly three-to-one map, a permutation cycling each
fiber would again allow uniform backward steps. Which parts of the decomposition survive when a
single forward step can merge three rows?

\paragraph{Affine relaxations.}
For the full coset language of a finite $2$-group, commutativity
determines whether $\operatorname{Singl}(\mathrm{BLP}+\mathrm{AIP})$
succeeds (\cref{cor:coset-singleton}). Can we characterize the
connected $\{1,2\}$-functional templates on the tractable branch
for which this algorithm succeeds? In particular, when it fails,
must the template pp-construct the pinned dihedral example of
\cref{thm:dihedral}?

\Needspace{8\baselineskip}


\small

\begin{thebibliography}{10}

\bibitem{abello-coverings}
James Abello, Michael~R. Fellows, and John~C. Stillwell.
\newblock On the complexity and combinatorics of covering finite complexes.
\newblock {\em Australasian Journal of Combinatorics}, 4:103--112, 1991.
\newblock \href{https://ajc.maths.uq.edu.au/pdf/4/ocr-ajc-v4-p103.pdf}{PDF}.

\bibitem{aichinger-mayr-mckenzie}
Erhard Aichinger, Peter Mayr, and Ralph McKenzie.
\newblock On the number of finite algebraic structures.
\newblock {\em Journal of the European Mathematical Society}, 16(8):1673--1686,
  2014.
\newblock \href{https://doi.org/10.4171/JEMS/472}{DOI}.

\bibitem{color}
V.~Arvind, Johannes K{\"o}bler, Gaurav Rattan, and Oleg Verbitsky.
\newblock Graph isomorphism, color refinement, and compactness.
\newblock {\em Computational Complexity}, 26:627--685, 2017.
\newblock \href{https://arxiv.org/abs/1502.01255}{arXiv version}.

\bibitem{barto-hadek-zhuk}
Libor Barto, Maximilian Hadek, and Dmitriy Zhuk.
\newblock Toward a uniform algorithm and uniform reduction for constraint
  problems, 2026.
\newblock \href{https://arxiv.org/abs/2604.06335}{arXiv:2604.06335}.

\bibitem{bk-width}
Libor Barto and Marcin Kozik.
\newblock Constraint satisfaction problems solvable by local consistency
  methods.
\newblock {\em Journal of the ACM}, 61(1):3:1--3:19, 2014.

\bibitem{barto-oprsal-pinsker}
Libor Barto, Jakub Opr{\v{s}}al, and Michael Pinsker.
\newblock The wonderland of reflections.
\newblock {\em Israel Journal of Mathematics}, 223(1):363--398, 2018.
\newblock \href{https://arxiv.org/pdf/1510.04521}{PDF}.

\bibitem{edge}
Joel Berman, Pawe{\l} Idziak, Petar Markovi{\'c}, Ralph McKenzie, Matthew
  Valeriote, and Ross Willard.
\newblock Varieties with few subalgebras of powers.
\newblock {\em Transactions of the American Mathematical Society},
  362:1445--1473, 2010.
\newblock \href{https://homepages.math.uic.edu/~berman/fewsbp.pdf}{PDF}.

\bibitem{bodirsky-weiss}
Manuel Bodirsky and Armin Wei{\ss}.
\newblock The complexity of finding coset-generating polymorphisms and the
  promise metaproblem.
\newblock In {\em 53rd International Colloquium on Automata, Languages, and
  Programming (ICALP 2026)}, volume 374 of {\em LIPIcs}, pages 169:1--169:18,
  2026.
\newblock \href{https://doi.org/10.4230/LIPIcs.ICALP.2026.169}{DOI}.

\bibitem{bok-dichotomies}
Jan Bok.
\newblock The graph covering problem: Two complexity dichotomies and the role
  of semi-edges, 2026.
\newblock \href{https://arxiv.org/abs/2612.10646v2}{arXiv:2612.10646v2}.

\bibitem{bulatov-dalmau}
Andrei Bulatov and V{\'i}ctor Dalmau.
\newblock A simple algorithm for {Mal'tsev} constraints.
\newblock {\em SIAM Journal on Computing}, 36(1):16--27, 2006.
\newblock \href{https://doi.org/10.1137/050628957}{DOI}.

\bibitem{bjk-algebras}
Andrei Bulatov, Peter Jeavons, and Andrei Krokhin.
\newblock Classifying the complexity of constraints using finite algebras.
\newblock {\em SIAM Journal on Computing}, 34(3):720--742, 2005.
\newblock \href{https://doi.org/10.1137/S0097539700376676}{DOI}.

\bibitem{bulatov}
Andrei~A. Bulatov.
\newblock A dichotomy theorem for nonuniform {CSPs}.
\newblock In {\em 58th Annual IEEE Symposium on Foundations of Computer Science
  (FOCS)}, pages 319--330, 2017.

\bibitem{candela-nilspaces}
Pablo Candela.
\newblock Notes on nilspaces: algebraic aspects.
\newblock {\em Discrete Analysis}, 2017(15):1--59, 2017.
\newblock \href{https://arxiv.org/abs/1601.03693}{arXiv version}.

\bibitem{carbonnel-conservative}
Cl{\'e}ment Carbonnel.
\newblock The dichotomy for conservative constraint satisfaction is
  polynomially decidable.
\newblock In {\em Principles and Practice of Constraint Programming (CP 2016)},
  volume 9892 of {\em Lecture Notes in Computer Science}, pages 130--146, 2016.
\newblock \href{https://doi.org/10.1007/978-3-319-44953-1_9}{DOI}.

\bibitem{meta}
Hubie Chen and Benoit Larose.
\newblock Asking the metaquestions in constraint tractability, 2016.
\newblock \href{https://arxiv.org/abs/1604.00932}{arXiv:1604.00932}.

\bibitem{david-functional}
Philippe David.
\newblock Using pivot consistency to decompose and solve functional {CSPs}.
\newblock {\em Journal of Artificial Intelligence Research}, 2:447--474, 1995.
\newblock \href{https://arxiv.org/pdf/cs/9505101}{PDF}.

\bibitem{delic-syed}
Dejan Deli{\'c} and Ali Syed.
\newblock Complexity of deciding existence of {Maltsev} polymorphisms of finite
  relational structures, 2026.
\newblock \href{https://arxiv.org/abs/2611.14379}{arXiv:2611.14379}.

\bibitem{feder-groups}
Tom{\'a}s Feder.
\newblock Constraint satisfaction on finite groups with near subgroups.
\newblock Technical Report TR05-005, Electronic Colloquium on Computational
  Complexity, 2005.
\newblock \href{https://eccc.weizmann.ac.il/report/2005/005/}{Report}.

\bibitem{few}
Pawe{\l} Idziak, Petar Markovi{\'c}, Ralph McKenzie, Matthew Valeriote, and
  Ross Willard.
\newblock Tractability and learnability arising from algebras with few
  subpowers.
\newblock {\em SIAM Journal on Computing}, 39:3023--3037, 2010.
\newblock \href{https://doi.org/10.1137/090775646}{DOI}.

\bibitem{kazda}
Alexandr Kazda and Dmitriy Zhuk.
\newblock Existence of cube terms in finite algebras.
\newblock {\em Algebra Universalis}, 82, 2021.
\newblock \href{https://arxiv.org/abs/1901.04975}{arXiv version}.

\bibitem{cover}
Pavel Klavík, Kamila Klavíková, and Jan Kratochvíl.
\newblock Dichotomy for complexity of graph covering testing, 2026.
\newblock \href{https://arxiv.org/abs/2612.43083}{arXiv:2612.43083}.

\bibitem{lichter-pago}
Moritz Lichter and Benedikt Pago.
\newblock Limitations of affine integer relaxations for solving constraint
  satisfaction problems.
\newblock In {\em 52nd International Colloquium on Automata, Languages, and
  Programming (ICALP 2025)}, volume 334 of {\em LIPIcs}, pages 166:1--166:17,
  2025.
\newblock \href{https://doi.org/10.4230/LIPIcs.ICALP.2025.166}{DOI}.

\bibitem{mm-wnu}
Mikl{\'o}s Mar{\'o}ti and Ralph McKenzie.
\newblock Existence theorems for weakly symmetric operations.
\newblock {\em Algebra Universalis}, 59:463--489, 2008.

\bibitem{rossi-petrie-dhar}
Francesca Rossi, Charles Petrie, and Vasant Dhar.
\newblock On the equivalence of constraint satisfaction problems.
\newblock In {\em Proceedings of the 9th European Conference on Artificial
  Intelligence (ECAI 1990)}, pages 550--556. Pitman, 1990.

\bibitem{samaras-stergiou}
Nikolaos Samaras and Kostas Stergiou.
\newblock Binary encodings of non-binary constraint satisfaction problems:
  Algorithms and experimental results.
\newblock {\em Journal of Artificial Intelligence Research}, 24:641--684, 2005.
\newblock \href{https://arxiv.org/pdf/1109.5714}{PDF}.

\bibitem{schaefer}
Thomas~J. Schaefer.
\newblock The complexity of satisfiability problems.
\newblock In {\em Proceedings of the Tenth Annual ACM Symposium on Theory of
  Computing}, pages 216--226, 1978.

\bibitem{tesar-thesis}
Marek Tesa{\v r}.
\newblock U{\v z}it{\'i} line{\'a}rn{\'i} algebry v kombinatorice.
\newblock Master's thesis, Charles University, Prague, 2007.
\newblock In Slovak, \url{https://dspace.cuni.cz/handle/20.500.11956/13260}.

\bibitem{witsenhausen}
H.~S. Witsenhausen.
\newblock On sequences of pairs of dependent random variables.
\newblock {\em SIAM Journal on Applied Mathematics}, 28(1):100--113, 1975.
\newblock \href{https://doi.org/10.1137/0128010}{DOI}.

\bibitem{zhuk}
Dmitriy Zhuk.
\newblock A proof of the {CSP} dichotomy conjecture.
\newblock {\em Journal of the ACM}, 67(5):30:1--30:78, 2020.

\bibitem{zhuk-blocker}
Dmitriy Zhuk.
\newblock Strong subalgebras and the constraint satisfaction problem.
\newblock \href{https://arxiv.org/abs/2005.00593}{arXiv:2005.00593}, 2020.

\bibitem{zhuk-singleton}
Dmitriy Zhuk.
\newblock Singleton algorithms for the {Constraint Satisfaction Problem}, 2026.
\newblock \href{https://arxiv.org/abs/2509.18434v3}{arXiv:2509.18434}.

\bibitem{zhuk-universal}
Dmitriy Zhuk.
\newblock Universal algorithms for the {Constraint Satisfaction Problem}, 2026.
\newblock \href{https://arxiv.org/abs/2612.39321}{arXiv:2612.39321}.

\end{thebibliography}
\end{document}